\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,longtable,array,enumitem}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={The endolength Brauer--Thrall theorem},pdfauthor={Qiyue Tang},pdfsubject={Representation theory of Artin algebras},pdfkeywords={Artin algebra, Brauer--Thrall, endolength}}
\setlist{itemsep=3pt,topsep=5pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Ext}{Ext}

\DeclareMathOperator{\add}{add}
\DeclareMathOperator{\Add}{Add}
\DeclareMathOperator{\Filt}{Filt}

\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\soc}{soc}
\DeclareMathOperator{\ann}{ann}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Mat}{Mat}

\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\modu}{mod}

\DeclareMathOperator{\proj}{proj}

\DeclareMathOperator{\Conn}{Conn}
\DeclareMathOperator{\GL}{GL}
\newcommand{\op}{\mathrm{op}}
\newcommand{\NF}{\mathrm{(NF)}}
\newcommand{\Nprop}{\mathrm{(N)}}

\title{The endolength Brauer--Thrall theorem}
\author{Qiyue Tang}
\date{December 3, 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove Ringel's endolength Brauer--Thrall conjecture for arbitrary Artin
algebras. We also prove the classical second Brauer--Thrall conjecture
for finite-dimensional algebras over every infinite field, including
imperfect fields. More generally,
for an algebra of infinite representation type finite over a local
Artinian central base with infinite residue field $k$, we obtain exactly
$|k|$ isomorphism classes of finite indecomposable modules at each of
infinitely many pairs of fixed endolength and composition length, with
both lengths strictly increasing.
\end{abstract}
\begingroup
\renewcommand{\thefootnote}{}
\endgroup

\section{Introduction}\label{sec:introduction}

An Artin algebra is an algebra which is finite as a module over a
commutative Artinian ring acting centrally. A finite module means a
finitely generated module. Such a module has finite composition length.
An Artin algebra has finite representation type if it has only finitely
many isomorphism classes of finite indecomposable modules.
For a nonzero $A$-module $M$, its endolength is
\[
 \operatorname{endol}_A(M)=\ell_{\End_A(M)}(M),
\]
where $\End_A(M)$ acts on the left by evaluation and $\ell_R$ denotes
composition length over a ring $R$. Endolength may be finite even when
ordinary composition length is infinite. An indecomposable module with
this property is called generic.

The Brauer--Thrall conjectures describe how infinite representation type
appears in the lengths of indecomposable modules. Jans's paper
\cite{Jans1957} contains the early written formulation. The first
conjecture asks for indecomposables of arbitrarily large length. Roiter
proved the corresponding unboundedness theorem for finite-dimensional
algebras in 1968 \cite{Roiter1968}. Auslander extended the theorem
to Artinian rings by categorical methods; see \cite{Auslander1974}
and the treatment of Artin algebras in \cite{ARS1995}.
The second conjecture asks for infinitely many indecomposables of each
of infinitely many dimensions. This requires an infinite ground field:
over a finite field, only finitely many matrices of any prescribed size
are available for an algebra action.

There are two parts to the second conjecture. One must first find an
infinite family of a fixed length, and then obtain such families at
unboundedly many lengths. Smal\o\ proved the second step for Artin
algebras in 1980 \cite[Theorem~3.2]{Smalo1980}. More precisely, an infinite
cardinal number of pairwise nonisomorphic indecomposables at one
composition length yields the same cardinal number at infinitely many
composition lengths. Thus the existence of a first fixed-length family
is the decisive issue in the ordinary-length formulation.

For finite-dimensional algebras over algebraically closed fields,
Bautista established strong unboundedness in characteristic different
from two \cite{Bautista1985}. Bongartz's work supplied the remaining
characteristic-two step \cite{Bongartz1985}. These proofs are closely
connected with the multiplicative-basis method and the reduction of
matrix problems. The extension from algebraically closed to arbitrary
fields has a different difficulty: the division algebras attached to
simple objects and the bimodules between them need not split. In
positive characteristic, purely inseparable scalar actions also remain
after passage to a separable closure.

Endolength gives a formulation which includes finite fields.
Crawley--Boevey developed the theory of modules of finite length over
their endomorphism rings and related generic modules to infinite
families of finite modules \cite{CrawleyBoevey1992}. For an algebra finite
over a commutative Artinian local ring, his Theorem~9.6 equates the
existence of a generic module with the existence of infinitely many
finite indecomposables of one fixed endolength. With infinite residue
field, this is also equivalent to an infinite family at one fixed
ordinary length. The full endomorphism ring is essential in this
statement: scalar extension can change it even when the underlying
vector-space dimensions are controlled.

Ringel formulated the endolength version for arbitrary Artin algebras
in \cite[\S3.3]{Ringel2009}: infinite representation type should give
infinitely many finite indecomposables of each of infinitely many
endolengths. He also recorded the implication from generic existence
to this strong conclusion for finite-dimensional algebras over a field.
The formulation concerns the endolengths of finite modules; a generic
module supplies the first family through Crawley--Boevey's theorem.

The differential tensor algebra approach gives further control of
endomorphism rings during reduction. Can Cabrera, De-Vicente Moo and
P\'erez Terrazas proved strong unboundedness in central endolength for
constructible almost admissible differential tensor algebras over perfect fields
\cite[Corollary~4.2]{CDP2014}. Bautista, P\'erez and Salmer\'on subsequently
constructed endolength-controlling representation embeddings from
bounded principal ideal domains \cite{BPS2025}. Their published
Theorem~1.6 proves the endolength Brauer--Thrall assertion for
finite-dimensional algebras over perfect fields, including finite
fields. The assertion for nonperfect fields is left open there.

We prove the following theorem.

\begin{theorem}\label{thm:EBTII-main}
Let $A$ be an Artin algebra of infinite representation type. There are
strictly increasing positive integers $d_1<d_2<\cdots$ such that, for
every $i$, infinitely many pairwise nonisomorphic finite indecomposable
$A$-modules have endolength $d_i$.
\end{theorem}

For an infinite residue field, the families have the largest possible
cardinality, and ordinary length can be fixed at the same time.

\begin{theorem}\label{thm:BTII-main}
Let $(O,\mathfrak m,k)$ be a commutative Artinian local ring with
infinite residue field, and let $A$ be a finite central $O$-algebra of
infinite representation type. There are strictly increasing sequences
of positive integers $(d_i)$ and $(n_i)$ such that, for every $i$, the
set of isomorphism classes of finite indecomposable $A$-modules $M$
satisfying
\[
 \operatorname{endol}_A(M)=d_i,\qquad \ell_O(M)=n_i
\]
has cardinality $|k|$. The same assertion holds with $\ell_A(M)$ in
place of $\ell_O(M)$.
\end{theorem}

Taking $O=k$ gives the dimension form of the second Brauer--Thrall
theorem over every infinite field. The first theorem also applies to
algebras over finite fields and to mixed-characteristic Artin algebras.
The weak endolength assertions follow from a finite-type criterion.

\begin{theorem}\label{thm:ED-main}
For an Artin algebra $A$, the following conditions are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $A$ has finite representation type.
\item For every positive integer $d$, only finitely many isomorphism
classes of finite indecomposable $A$-modules have endolength at most $d$.
\item The endolengths of the finite indecomposable $A$-modules are bounded.
\item $A$ has no generic module.
\end{enumerate}
\end{theorem}

Here condition~\textup{(ii)} is equivalently finiteness at each exact
endolength; it is often called $e$-discreteness. In particular, infinite
representation type gives a fixed endolength with infinitely many
types, gives unbounded endolength, and gives a generic module.

The first step is a finite-length criterion over a separably closed
residue field.

\begin{theorem}\label{thm:N-finite}
Let $O$ be a commutative Artinian local ring with separably closed
residue field, and let $A$ be a finite central $O$-algebra. Suppose that,
for every integer $n\geq0$, there are only finitely many isomorphism
classes of indecomposable $A$-modules $M$ with $\ell_O(M)\leq n$.
Then $A$ has finite representation type.
\end{theorem}

We denote this bounded-length finiteness condition by $\Nprop$.
Krull--Schmidt makes it equivalent to finiteness of all module
isomorphism classes at each bounded $O$-length. Its proof occupies
Sections~\ref{sec:preliminaries}--\ref{sec:global}. The local analysis
begins with complete subspace categories. Orbit inequalities bound
their coefficient spaces. In the matched case, an integral flow
argument normalizes the multiplication constants and yields a
connection category. The quadratic and cubic cases are treated by
explicit interval decompositions and lifts of all rectangular maps.
A torsion-class argument then passes from these finite subspace
categories to the module category.

Section~\ref{sec:descent} removes the restriction on the residue field.
The key estimate bounds endolength after restriction from a finite
\'etale extension independently of its degree. Consequently,
$e$-discreteness ascends to bounded-length finiteness over the strict
henselization, where Theorem~\ref{thm:N-finite} applies. A finite additive
generator then descends by faithful flatness.

Section~\ref{sec:endolength-amplification} amplifies the resulting
infinite endolength layer. A finite sequence of lift-category reductions
is chosen from that layer. At the terminal category, powers of maximal
ideals in an order, or powers of irreducible polynomials in a strict-wild
embedding, give families with endolength between two fixed positive
multiples of an arbitrary integer $n$. The fixed reduction sequence
returns these families with the same linear bounds. Over an infinite
residue field it also preserves a uniform linear bound on ordinary
length and produces $|k|$ distinct types. These constructions prove
Theorems~\ref{thm:EBTII-main} and~\ref{thm:BTII-main}.

\section{Preliminaries}\label{sec:preliminaries}

Rings have an identity. Modules are unital left modules unless specified otherwise. For a ring $R$, its Jacobson radical is denoted by $J(R)$. For an object $X$ of an additive category, $\add X$ denotes the full subcategory of direct summands of finite direct sums of $X$; $\Add X$ allows arbitrary direct sums. An additive category is called finite if it equals $\add X$ for some object $X$. The finite categories used below are linear over a commutative Artin ring, have finite-length morphism modules and have split idempotents. Here Hom-finite means finite length of the morphism modules over the indicated commutative Artin base. They are Krull--Schmidt categories. Indeed, each endomorphism ring is Artinian, its identity is a sum of primitive orthogonal idempotents, and their images have local endomorphism rings. Comparing two decompositions and using that a sum of nonunits of a local ring is a nonunit proves uniqueness. A basic additive generator is a direct sum of one representative of each indecomposable isomorphism class.

The radical $\rad_{\mathcal C}(X,Y)$ of such a category consists of the maps $f:X\to Y$ for which $1_X-gf$ is invertible for every $g:Y\to X$. Between nonisomorphic indecomposables every map is radical; on an indecomposable $X$ it is $J(\End X)$. An ideal $\mathcal I$ in an additive category is nilpotent if some integer $q\geq1$ makes every $q$-fold composite of its maps zero. For a full additive subcategory $\mathcal B$, write $[\mathcal B]$ for the ideal of maps factoring through objects of $\mathcal B$.

\begin{lemma}\label{lem:nilpotent-comparison}
Let $F:\mathcal C\to\mathcal D$ be a full, essentially surjective additive functor between Hom-finite categories with split idempotents. Suppose that $\ker F$ is nilpotent. Then $F$ reflects isomorphisms, induces a bijection on indecomposable isomorphism classes, and induces an isomorphism of the residue division rings of corresponding indecomposables.
\end{lemma}
\begin{proof}
If $F(f)$ has inverse $F(g)$, fullness supplies $g$ and gives $gf=1+a$, $fg=1+b$ with $a,b\in\ker F$. The sums $1-a+a^2-\cdots$ and $1-b+b^2-\cdots$ are finite inverses of $1+a$ and $1+b$. Thus $f$ has a left and a right inverse, which agree.

For every $X$, the map $\End_{\mathcal C}(X)\to\End_{\mathcal D}(FX)$ is surjective with nilpotent kernel $I_X$. Idempotents lift across such a kernel. Here is an explicit lifting procedure. If $e^2-e=\delta\in I_X$, then $(2e-1)^2=1+4\delta$ is invertible and all these elements commute. Replacing $e$ by
\[
 e-(2e-1)^{-1}\delta
\]
replaces its error by $\delta^2(1+4\delta)^{-1}$. Repeated correction ends because $I_X$ is nilpotent. Lift an orthogonal system successively in the complementary corners. Hence a direct-sum decomposition of $FX$ lifts to one of $X$, and nonzero summands remain nonzero because their identity cannot belong to a nilpotent ideal. This proves preservation and reflection of indecomposability. Essential surjectivity and reflection of isomorphisms give the asserted bijection. Finally $I_X\subseteq J(\End X)$, and the radical of an Artinian quotient by a nilpotent ideal is the image of the radical. Taking the semisimple quotients proves the last assertion.
\end{proof}

\begin{lemma}\label{lem:finite-object-ideal}
Let $C$ be an object of a Hom-finite Krull--Schmidt category, and suppose $J(\End C)^q=0$ for an integer $q\geq1$. On the full subcategory of objects with no nonzero summand in $\add C$, the ideal $[\add C]$ has exponent at most $q+1$.
\end{lemma}
\begin{proof}
Replace $C$ by a basic additive generator. Its endomorphism ring is a corner of the original ring, and its radical still has $q$th power zero. A composite of $q+1$ maps through $\add C$ has a factorization
\[
 X_0\longrightarrow C^{n_1}\longrightarrow X_1
 \longrightarrow C^{n_2}\longrightarrow\cdots
 \longrightarrow X_q\longrightarrow C^{n_{q+1}}
 \longrightarrow X_{q+1}.
\]
Each of the $q$ internal matrices $C^{n_i}\to X_i\to C^{n_{i+1}}$ is a rectangular matrix over $J(\End C)$. To see this entrywise, entries between different indecomposable summands of $C$ are radical. If an entry $C_j\to X_i\to C_j$ were a unit in the local ring $\End C_j$, it would exhibit $C_j$ as a summand of $X_i$. This is excluded by the definition of the subcategory. The product of the $q$ matrices is zero, proving the statement for arbitrary multiplicities.
\end{proof}

In particular, if a full, essentially surjective comparison has kernel $[\add C]$, first split off the actual summands in $\add C$ and apply Lemmas~\ref{lem:finite-object-ideal} and~\ref{lem:nilpotent-comparison} to the remaining objects. A finite list of objects in the target then returns a finite list in the source, together with the finitely many indecomposable summands of $C$.

\begin{lemma}\label{lem:division-fields}
Let $O$ be commutative local Artin with separably closed residue field $k$. Every division algebra which is finite over $O$ is a finite purely inseparable field extension of $k$.
\end{lemma}
\begin{proof}
The image of the maximal ideal of $O$ is a nilpotent central ideal, hence zero in a division algebra $L$. Its center $Z$ is a finite field extension of $k$. Every finite algebraic extension of a separably closed field is purely inseparable, so $Z/k$ is purely inseparable and $Z$ is separably closed. A finite-dimensional central division algebra over $Z$ has a finite separable splitting field \cite[Tag~0752]{StacksProject}; such a field is $Z$ itself. Therefore $L=Z$.
\end{proof}

When $L/k$ and $D/k$ are finite purely inseparable fields, regard them as subfields of a fixed algebraic closure and write $F=LD$ for their compositum. The multiplication map $L\otimes_k D\to F$ is surjective with nilpotent kernel. In positive characteristic choose $p^N$ such that $L^{p^N}$ and $D^{p^N}$ are contained in $k$. For $z=\sum_i a_i\otimes b_i$ in the kernel, the Frobenius identity gives
\[
 z^{p^N}=\sum_i a_i^{p^N}\otimes b_i^{p^N}
        =\left(\sum_i a_ib_i\right)^{p^N}(1\otimes1)=0.
\]
The kernel is a finitely generated nil ideal of the finite-dimensional commutative algebra $L\otimes_kD$, hence is nilpotent: if its generators have nilpotence exponents $n_1,\ldots,n_r$, every product of more than $\sum_i(n_i-1)$ generators is zero. In characteristic zero both extensions are trivial. Thus $L\otimes_k D$ is local and its unique simple module is $F$. These statements also apply to $L\otimes_k L$, whose simple module has the standard left and right $L$-actions.

\begin{lemma}\label{lem:orbit-dimension}
Let $k$ be an infinite field, let an algebraic group $G$ act algebraically on a $k$-variety $Z$, and let $\Omega\subseteq Z$ be a locally closed subvariety isomorphic over $k$ to a nonempty open subset of a finite-dimensional $k$-space $W$. Suppose that $\Omega(k)$ is contained in finitely many $G(k)$-orbits and that the stabilizer of a representative of each of these orbits has dimension at least one. Then
\[
 \dim_k W\leq\dim G-1.
\]
The same conclusion holds when the actual equivalence relation has finitely many classes and equivalence implies membership in the displayed $G(k)$-orbit.
\end{lemma}
\begin{proof}
After extending to an algebraic closure, each orbit map has fibers of dimension at least one; its image closure in $Z$ has dimension at most $\dim G-1$. The $k$-points of a nonempty open subset of affine space are Zariski dense because $k$ is infinite: a polynomial vanishing on all of $k^n$ is zero, by induction on $n$. Consequently $\Omega(k)$ is dense in $\Omega$. If $\dim W>\dim G-1$, the intersections of the finitely many orbit closures with $\Omega$ are closed subsets of dimension smaller than $\dim\Omega=\dim_k W$. Their union cannot contain the dense set $\Omega(k)$, a contradiction. For the second statement, choose one point from each actual equivalence class. Their finitely many $G(k)$-orbits contain $\Omega(k)$, so the first statement applies.
\end{proof}

We use this lemma for unit groups of finite-dimensional algebras. Such a group is the open set on which the determinant of left multiplication is nonzero, so its dimension is the dimension of the algebra. For a finite extension $D/k$, the group $\GL_n(D)$, viewed over $k$ by restriction of scalars, has dimension $n^2[D:k]$. The common central subgroup $k^\times$ acts trivially on the matrix and subspace parameters considered below. Grassmannians and flag varieties are used through their affine cells, with dimensions multiplied by the degree of the coefficient field over $k$.

Let $O$ be a commutative local Artin ring and $A$ a finite central $O$-algebra. Finite $O$-modules admit the exact Matlis duality
\[
 D_O(-)=\Hom_O(-,E_O),
\]
where $E_O$ is the finite injective envelope of the residue field of the local Artin ring $O$. This is an exact duality on finite modules, and $M\to D_OD_OM$ is an isomorphism. Exactness follows from injectivity; biduality holds for the simple module and then for every finite module by induction through a composition series. The Nakayama functor on finite projective left $A$-modules is
\[
 \nu P=D_O\Hom_A(P,A).
\]
It gives finite injective left $A$-modules and, for every finite left $A$-module $Y$, natural isomorphisms
\begin{equation}\label{eq:nakayama-duality}
 \Hom_A(Y,\nu P)\simeq D_O\Hom_A(P,Y).
\end{equation}
These isomorphisms follow first for $P=A$, then for finite sums and their direct summands. In particular, $\nu A$ is an injective cogenerator of $\modu A$.

\section{Constant and twisted connections}\label{sec:connections}

\subsection{Projective connections and the local finiteness condition}

Let $K$ be a field, $R$ a finite-dimensional $K$-algebra, $M$ a
finite $K$-central $R$--$R$-bimodule, and $d:R\to M$ a
$K$-linear derivation. A right $d$-connection is a finite projective
right $R$-module $P$ with a $K$-linear map
\[
 \nabla:P\longrightarrow P\otimes_R M,
 \qquad \nabla(pr)=\nabla(p)r+p\otimes d(r).
\]
Its morphisms are all $R$-linear maps $F:P\to P'$ for which
$\nabla'F=(F\otimes1)\nabla$. Write $\Conn(R,M,d)$ for this
category. On a free column module write $\nabla=d^{(n)}-T$, with
$T\in\Mat_n(M)$, where $d^{(n)}$ acts entrywise. The condition on
$F\in\Mat_{m\times n}(R)$ is
\begin{equation}\label{conn:horizontal}
 d(F)+FT-T'F=0.
\end{equation}
We say that this category satisfies $\NF$ if each fixed underlying
projective module supports only finitely many isomorphism classes of
connections. Thus $\NF$ is a condition on objects and their full
horizontal isomorphisms.

Every projective admits a connection: on $P=eR^n$ use
$p\mapsto e\,d^{(n)}(p)$. Differences of connections are
$R$-linear maps to $P\otimes_RM$. Giving a projective complement
any connection makes $P$ a horizontal summand of a free
connection. Conversely a horizontal idempotent splits its
connection. These facts identify $\Conn(R,M,d)$ with the
idempotent completion of its free matrix category.

For a complete orthogonal set of idempotents $e_1,\ldots,e_s$ in
$R$, put
\[
 a=\sum_jd(e_j)e_j,\qquad d'(r)=d(r)+ra-ar.
\]
Differentiating $e_ie_j=0$ and $e_i^2=e_i$ gives
$ae_i-e_ia=d(e_i)$; hence $d'(e_i)=0$. The change
\begin{equation}\label{conn:origin}
 (d,T)\longmapsto(d',T-aI)
\end{equation}
leaves \eqref{conn:horizontal} unchanged. When $d(e_i)=0$, all
connections on $\bigoplus_i(e_iR)^{n_i}$ and all maps between
two such modules are exactly the corresponding corner matrices.

\begin{lemma}[The local necessary condition]\label{conn:local-NF}
Let $K$ be infinite, let $A$ be a finite-dimensional local
$K$-algebra, and suppose that $F=A/J(A)$ is a finite purely
inseparable field extension of $K$. For any finite $K$-central
$A$-bimodule $M$ and derivation $d:A\to M$, finiteness of the
rank-one connections implies
\[
 d(J(A))=M.
\]
\end{lemma}
\begin{proof}
Induct on $\dim_KM$. The case $M=0$ is immediate.
Choose a simple bimodule quotient
$L=M/M_1$. Put $J=J(A)$. The subbimodule $JL$ is either zero or
$L$; the latter contradicts the nilpotence of $J$. Thus
$JL=LJ=0$. The multiplication map $F\otimes_KF\to F$ has
nilpotent kernel: in characteristic $p$, its kernel is generated
by finitely many commuting elements $a\otimes1-1\otimes a$, each
killed by a sufficiently large $p$-power. Its quotient is a field.
Consequently the only simple $F$--$F$-bimodule central over $K$
is the standard $F$, and we identify $L$ with it. In characteristic
zero the assertion is immediate because $F=K$.

For $j\in J$ and $a\in A$, the projected derivation satisfies
\[
 d_L(aj)=a\,d_L(j),\qquad d_L(ja)=d_L(j)a.
\]
Hence $d_L(J)$ is either zero or $L$. If it is zero, $d_L$
descends to a $K$-linear derivation $\eta:F\to F$. Choose
$u\in M$ mapping to $1\in F$ and use the rank-one frames
$T_b=bu$, $b\in K$. An isomorphism $T_b\to T_c$ is a unit $f$
such that
\[
 d(f)+fT_b-T_cf=0,\qquad
 \eta(\bar f)=(c-b)\bar f,\qquad \bar f\ne0.
\]
The fixed finite-dimensional $K$-linear operator $\eta$ has only
finitely many eigenvalues in $K$. Thus each isomorphism class
contains only finitely many labels $b$, contrary to the infinitude
of $K$ and rank-one finiteness. Therefore $d_L(J)=L$.

Set $A_1=\ker d_L$. For any $a\in A$ subtract $j\in J$ with
$d_L(j)=d_L(a)$; thus $A_1\to F$ is onto. Its kernel is the
nilpotent ideal $A_1\cap J$. An element with nonzero residue has
an inverse in $A$, and
$d_L(a^{-1})=-a^{-1}d_L(a)a^{-1}=0$. Hence $A_1$ is local and
\begin{equation}\label{conn:smaller-radical}
 J(A_1)=A_1\cap J.
\end{equation}
For $T\in\Mat_n(M)$, choose
$H\in\Mat_n(J)$ with $d_L(H)=-\bar T$. Then $F_T=1+H$ is a
unit and
\begin{equation}\label{conn:quotient-gauge}
 T_1=(d(F_T)+F_TT)F_T^{-1}\in\Mat_n(M_1),
\end{equation}
because $J$ kills $L$ on both sides. Between two $M_1$-frames,
the projection of \eqref{conn:horizontal} to $L$ says exactly
that each entry of $F$ belongs to $A_1$. The category of these
frames is therefore the full free connection category for
$(A_1,M_1,d|_{A_1})$, with the same free ranks. In particular
its rank-one finiteness is inherited. Induction gives
$d(J(A_1))=M_1$. To lift $m\in M$, first lift its image in $L$
using $J$, and then lift the difference using $J(A_1)\subseteq J$.
This proves $d(J)=M$.
\end{proof}

\begin{lemma}[Matrix absorption]\label{conn:absorption}
For a finite-dimensional algebra $R$, a finite bimodule $M$, and a
derivation $d:R\to M$ satisfying $d(J(R))=M$, every
$T\in\Mat_n(M)$ admits
\begin{equation}\label{conn:absorbing-gauge}
 g\in1+\Mat_n(J(R)),\qquad d(g)=Tg.
\end{equation}
Consequently $\Conn(R,M,d)$ is equivalent to $\proj(\ker d)$.
Here $\proj R$ denotes the category of finite projective right
$R$-modules.
\end{lemma}
\begin{proof}
Induct on $\dim_KM$. The case $M=0$ is immediate.
For a simple quotient $L=M/M_1$, again
$JL=LJ=0$, where $J=J(R)$. Since $d_L(J)=L$, the algebra
$R_1=\ker d_L$ maps onto $R/J$, has
$J(R_1)=R_1\cap J$, and satisfies $d(J(R_1))=M_1$.
The last equality follows by choosing, for $m\in M_1$,
$j\in J$ with $d(j)=m$: then $d_L(j)=0$.
Choose $F=1+H$ as in \eqref{conn:quotient-gauge}; put
$T_1=(d(F)+FT)F^{-1}\in\Mat_n(M_1)$. Induction supplies
$g_1\in1+\Mat_n(J(R_1))$ with $d(g_1)=T_1g_1$. For
$g=F^{-1}g_1$, multiplication in the indicated order gives
\[
 \begin{aligned}
 d(g)&=-F^{-1}d(F)F^{-1}g_1+F^{-1}d(g_1)\\
 &=-F^{-1}d(F)F^{-1}g_1+
   F^{-1}(d(F)+FT)F^{-1}g_1=Tg.
 \end{aligned}
\]
This proves \eqref{conn:absorbing-gauge}. It identifies every free
connection with a zero frame. All rectangular maps between zero
frames are exactly matrices over $\ker d$. Splitting the
horizontal idempotents proves the assertion for all projectives.
\end{proof}

\begin{lemma}[A faithful central target]\label{conn:faithful-target}
Let $A$ be a finite-dimensional local algebra over $K$ whose residue
division ring is commutative. Suppose that a nonzero finite bimodule
$W=\sum_i\omega_iA$ is generated by elements satisfying
$a\omega_i=\omega_i a$ for all $a\in A$, and is faithful on the
left. No derivation $d:A\to W$ satisfies $d(J(A))=W$.
\end{lemma}
\begin{proof}
Suppose otherwise, and choose a counterexample with
$\dim_KA$ minimal. Central generation gives $IW=WI$ for every
two-sided ideal $I$. Suppose that
$0\ne I\subseteq J(A)$ and $d(I)\subseteq IW$. Set
\[
 B=\{a\in A:Ia=0\},\qquad K_1=\{w\in W:Iw=0\}.
\]
The ideal $B$ is nonzero, since $I$ is nilpotent, and proper,
since $I\ne0$; hence $B\subseteq J(A)$. Since
$(IW)B=I(WB)=I(BW)=0$, differentiating $ib=0$ gives
$d(B)\subseteq K_1$. Also $BW+WB\subseteq K_1$. Thus $d$
induces a derivation $A/B\to W/K_1$. If $aW\subseteq K_1$,
then $IaW=0$, so faithfulness gives $Ia=0$, or $a\in B$.
The quotient target is consequently faithful; it is nonzero,
since $W=K_1$ would imply $IW=0$ and then $I=0$.
Its central generators are the images of the $\omega_i$, and
the quotient derivation maps the radical onto it. This is a
smaller counterexample. There is therefore no such nonzero $I$.

Let $Q$ be the commutator ideal of $A$. The residue ring is
commutative, so $Q\subseteq J(A)$. Writing elements of $W$ as
sums $\omega_i a_i$ gives
$d([a,b])=[d(a),b]+[a,d(b)]\in QW$. Applying Leibniz to
$x[a,b]y$ then gives $d(Q)\subseteq QW$. Thus $Q=0$ by the
preceding paragraph. The ring $A$ is commutative and $W$ is
symmetric.

Choose $0\ne w_0$ in the $J(A)$-socle of $W$ and choose
$b_0\in J(A)$ with $d(b_0)=w_0$. If $b_r\ne0$ and
$d(b_r)=w_r$ is a nonzero socle element, then
\[
 d(b_rJ(A))=b_r d(J(A))=b_rW.
\]
Faithfulness makes $b_rW$ nonzero. As a nonzero finite module it
contains a nonzero socle element $w_{r+1}$, which lifts to
$b_{r+1}\in b_rJ(A)$. This constructs nonzero elements in
$b_0J(A)^r$ for all $r$, contradicting radical nilpotence.
\end{proof}

\subsection{Constant central targets and complete stable categories}

Fix fields
\begin{equation}\label{conn:twisted-data}
 k_0\subseteq k\subseteq D,
 \qquad k_0\text{ algebraically closed},\qquad
 [D:k]<\infty,\quad D/k\text{ purely inseparable}.
\end{equation}
For a field extension $K/k_0$ and a $k_0$-space $H_0$, write
$H_K=H_0\otimes_{k_0}K$.
Let $B_0$ be a finite-dimensional $k_0$-algebra, $M_0$ a finite
$k_0$-central bimodule, $\beta:B_0\to M_0$ a $k_0$-linear derivation, and
$\omega_1,\ldots,\omega_t\in M_0$ central bimodule elements.
Given arbitrary $k$-derivations $\delta_i:D\to D$, put
\[
 \theta=\beta_D+\sum_i\omega_i\delta_i,
 \qquad\mathcal C_K=\Conn(B_K,M_K,\beta_K),
 \qquad\mathcal T_D=\Conn(B_D,M_D,\theta).
\]
The coefficient derivations act in a constant basis. Centrality of
$\omega_i$ makes $\theta$ a derivation. The twisted connection
category $\mathcal T_D$ is $k$-linear; its connections are
$k$-linear maps with the displayed Leibniz rule.

We denote scalar extension from $k_0$ or $k$ to $D$ by $G$,
using the connection
\begin{equation}\label{conn:scalar-extension}
 \nabla_G(y\otimes a)=\nabla_Y(y)\otimes a+
       \sum_i(y\otimes\omega_i)\otimes\delta_i(a).
\end{equation}
The Leibniz rule follows by expanding both derivations on
$(yb)\otimes ac$. 

\begin{proposition}[The central-target criterion]\label{conn:central-NF}
Let $R_0$ be a finite-dimensional $k_0$-algebra,
$N_0=\sum_i\Omega_iR_0$ a finite centrally generated bimodule,
and $d:R_0\to N_0$ a $k_0$-linear derivation. If
\[
 \Conn(R_D,N_D,d_D+\sum_i\Omega_i\delta_i)
\]
satisfies $\NF$, then $d(J(R_0))=N_0$.
\end{proposition}
\begin{proof}
Induct on $\dim_{k_0}R_0$. The case $N_0=0$ is immediate.
Write $\theta=d_D+\sum_i\Omega_i\delta_i$.
Let $I=\ann_{R_0}N_0$; the left and right annihilators agree,
because $N_0$ is centrally generated.

First suppose $I=0$. Faithfulness is preserved by extension of
fields. Normalize $d$ on a complete set of primitive idempotents
using \eqref{conn:origin}. These constant idempotents remain
primitive over $D$, since $R_0/J(R_0)$ is split semisimple.
The change of origin also transports the twisted derivation and
does not change projective shapes. For a primitive $e$, the
algebra $eR_De$ is local with residue field $D$. Its target
$eN_De$ is centrally generated and faithful: if $x\in eR_De$
kills it, then $x\Omega_i=x(e\Omega_i e)=0$ for all $i$, hence
$xN_D=0$ and $x=0$. The target is nonzero by the same argument.
All rank-one connections on this corner are connections on the
fixed original projective $eR_D$, and their full corner maps
are the original horizontal maps. Lemma~\ref{conn:local-NF},
applied over $k$, makes the corner derivation surjective
on its radical. Lemma~\ref{conn:faithful-target} excludes this.
The case $I=0$ is impossible.

Suppose next that $0\ne I\subseteq J(R_0)$. Differentiating
$ri$ and $ir$ shows that $d(I)$ is a subbimodule. The quotient
data are
\begin{equation}\label{conn:annihilator-data}
 \bar R_0=R_0/I,\qquad \bar N_0=N_0/d(I).
\end{equation}
Let $\bar d$ be the derivation induced by $d$.
For $h\in I_D$, coefficient derivations preserve $I_D$ and
$\Omega_iI_D=0$; therefore
\[
 \theta(h)=d_D(h),\qquad hT=T'h=0.
\]
Any lift $F$ of a quotient horizontal rectangle has error in
$d(I)_D$. Choose an $I_D$-valued rectangle $h$ whose derivative
is the negative error. Then $F+h$ is horizontal. The kernel
consists of $I_D$-valued horizontal maps, and a fixed power of
this ideal is zero at all rectangular multiplicities.

For a fixed quotient projective $\bar P$, choose one projective
lift $P$. Every connection on $\bar P$ lifts to this same $P$:
choose one connection on $P$ and lift its difference from the
prescribed quotient connection through the surjection of target
bimodules, using projectivity. The rectangle correction also
works in projective corners, since
\[
 d(e'he)=e'd(h)e\qquad(h\in I_D);
\]
the two other Leibniz terms contain $IN_0=N_0I=0$.
Thus each fixed quotient shape is the image of one fixed lift
shape and inherits $\NF$. Induction yields
$\bar d(J(R_0)/I)=N_0/d(I)$. As $d(I)\subseteq d(J(R_0))$,
we obtain $d(J(R_0))=N_0$.

Finally suppose $I\not\subseteq J(R_0)$. An ideal of an Artinian
ring not contained in its radical contains a nonzero idempotent;
choose $e\in I$ and set $f=1-e$. Since $eN_0=N_0e=0$,
$d(e)=d(e)e+ed(e)=0$, and
\[
 N_0=fN_0f,\qquad d(frf)=fd(r)f.
\]
Every projective $fR_0f$-module $Q$ maps to the projective
$R_0$-module $Q\otimes_{fR_0f}fR_0$. Its connection targets
and all horizontal maps are precisely the corresponding corners.
The underlying image module is fixed when $Q$ is fixed, so $\NF$
passes to this corner. Induction on its smaller dimension gives
\[
 N_0=d(J(fR_0f))=d(fJ(R_0)f)\subseteq d(J(R_0)).
\]
These three cases prove the assertion.
\end{proof}

\begin{lemma}[A full stable central category]\label{conn:stable}
Assume that $\mathcal T_D$ satisfies $\NF$. For every finite
constant object $C=(P,\nabla_C)\in\mathcal C_{k_0}$ there are
a finite-dimensional $k_0$-algebra $R$, a centrally generated
$R$-bimodule $N=\sum_i\Omega_iR$, and a derivation
$d_C:R\to N$ such that
\[
 \ker d_C=\End_{\mathcal C_{k_0}}(C),\qquad d_C(J(R))=N.
\]
The induced twisted connection category embeds fully into
$\mathcal T_D$ on all projectives and all rectangular maps,
and satisfies $\NF$.
\end{lemma}
\begin{proof}
Start with the complete underlying endomorphism algebra and
target bimodule
\[
 A=\End_{B_0}(P),\qquad
 W=\Hom_{B_0}(P,P\otimes_{B_0}M_0),\qquad
 d_C(F)=\nabla_CF-(F\otimes1)\nabla_C.
\]
Here $W$ has its usual composition actions of $A$; Leibniz for
$\nabla_C$ shows that $d_C(F)$ is $B_0$-linear and that $d_C$
is a derivation. Its kernel is the full constant endomorphism
ring $S_0$. Define
$\Omega_i(p)=p\otimes\omega_i$. Centrality gives the naturality
identity
\[
 (F\otimes1)\Omega_i=\Omega_iF\qquad(F\in A).
\]

Define decreasing finite-dimensional algebras by
\begin{equation}\label{conn:stable-sequence}
 R^{(0)}=A,\qquad N^{(a)}=\sum_i\Omega_iR^{(a)},\qquad
 R^{(a+1)}=\{r\in R^{(a)}:d_C(r)\in N^{(a)}\}.
\end{equation}
Leibniz and naturality show that every $R^{(a+1)}$ is a unital
subalgebra containing $S_0$, and that $N^{(a)}$ is a centrally
generated $R^{(a)}$-bimodule. Let $R$ be the stable term and
$N=\sum_i\Omega_iR$. Then $d_C(R)\subseteq N$ and
$\ker(d_C|_R)=S_0$.

Send a free stable frame $T$ to the frame on $GC^n$ obtained by
subtracting $T$ from its connection. For any original horizontal
rectangle between two such objects, the full equation is
\begin{equation}\label{conn:stable-rectangles}
 d_C(F)+\sum_i\Omega_i\delta_i(F)+FT-T'F=0.
\end{equation}
Initially its entries lie in $A_D$. If they lie in $R^{(a)}_D$,
coefficient derivations preserve this constant space and all the
last three terms lie in $N^{(a)}_D$. Hence
$d_C(F)\in N^{(a)}_D$. Preimages of subspaces under a finite
linear map commute with field extension, so every entry lies in
$R^{(a+1)}_D$. Iteration proves that all original rectangular
maps are exactly the horizontal maps of the stable data.

For projectives this embedding has a direct tensor description.
The module $P_D$ is an $R_D$--$B_D$-bimodule. Send a projective
$Q$ to $Q\otimes_{R_D}P_D$; combine its connection with the
connection of $GC$ and evaluate each element of
$N_D\subseteq\Hom_{B_D}(P_D,P_D\otimes M_D)$ on $P_D$.
The balancing equality is precisely
\[
 \nabla_{GC}(rp)=(r\otimes1)\nabla_{GC}(p)
       +\bigl(d_C+\sum_i\Omega_i\delta_i\bigr)(r)(p).
\]
Adding a projective complement with a connection realizes every
such object as a horizontal summand of a free stable connection.
The fullness just proved for free rectangles restricts to the
horizontal idempotent corners, so it proves fullness for
all projectives. For fixed $Q$, the underlying image
$Q\otimes_{R_D}P_D$ is fixed, independently of its connection.
Full faithfulness therefore transfers $\NF$. The
central-target criterion gives $d_C(J(R))=N$.
\end{proof}

\begin{proposition}[Twisted endomorphism rings]
\label{conn:reflection}\label{conn:generator-algebra}
Assume $\mathcal T_D$ satisfies $\NF$, and choose any finite
$C\in\mathcal C_{k_0}$. Put
\[
 S_0=\End_{\mathcal C_{k_0}}(C),\qquad
 S=S_0\otimes_{k_0}k,\qquad
 E=\End_{\mathcal T_D}(GC),\qquad n=[D:k].
\]
The scalar-extension functor identifies $S$ with a subalgebra of $E$.
There is a right $S$-module isomorphism $E_S\cong S^n$, and
the quotient map induces
\begin{equation}\label{conn:entire-radical}
 J(E)=EJ(S),\qquad
 E/J(E)\cong(S_0/J(S_0))\otimes_{k_0}D.
\end{equation}
In particular scalar extension preserves each constant
indecomposable, reflects their isomorphism classes, and gives
each of them residue field exactly $D$.
\end{proposition}
\begin{proof}
Use the stable $(R,N,d_C)$ of Lemma~\ref{conn:stable}, and put
$J=J(R)$. Since $d_C(J)=N$, subtracting an element of $J$
with the same derivative as $r\in R$ gives
\begin{equation}\label{conn:constant-stable-radical}
 S_0\twoheadrightarrow R/J,
 \qquad J(S_0)=S_0\cap J,
 \qquad S_0/J(S_0)\cong R/J.
\end{equation}
The kernel is nilpotent and the quotient is semisimple, proving
the radical equality. These finite $k_0$-algebras have split
semisimple quotients, so their radicals commute with every field
extension occurring here.

Choose a $k$-basis of $D$ and let $\Xi_i$ be the matrix of
$\delta_i$. The full rectangular assertion in
Lemma~\ref{conn:stable} identifies the entire endomorphism ring as
\[
 E=\ker\bigl(d_C+\sum_i\Omega_i\delta_i:R_D\to N_D\bigr).
\]
Identify $R_D$ with coefficient columns $R_k^n$ and put
$U=\sum_i\Omega_i\Xi_i\in\Mat_n(N_k)$.
Lemma~\ref{conn:absorption} gives
\begin{equation}\label{conn:coefficient-gauge}
 g\in1+\Mat_n(J_k),\qquad d_C(g)=-Ug.
\end{equation}
For every coefficient column $x$,
\[
 (d_C^{(n)}+U)(gx)
 =d_C(g)x+g\,d_C^{(n)}(x)+Ugx
 =g\,d_C^{(n)}(x).
\]
Hence $T_g:x\mapsto gx$ is a bijection $S^n\to E$. Right
multiplication by $s\in S$ is coefficientwise, whence
\begin{equation}\label{conn:right-s-gauge}
 T_g(xs)=T_g(x)s.
\end{equation}
Both $g$ and $g^{-1}$ preserve $J_k^n$ and induce the
identity modulo it. By \eqref{conn:constant-stable-radical},
the map $E\to(R/J)_D$ is onto, with kernel
\[
 E\cap J_D=T_g(J(S)^n)=EJ(S).
\]
This kernel is nilpotent, being contained in $J_D$, and its
quotient is a split semisimple $D$-algebra. It is therefore
$J(E)$, proving \eqref{conn:entire-radical}.

If $C=C_1\oplus\cdots\oplus C_r$ is a sum of pairwise
nonisomorphic indecomposables, its constant semisimple quotient
is $k_0^r$. The quotient just constructed is $D^r$, and the
original summand projections map to its coordinate idempotents.
Each extended summand has local endomorphism ring with residue
$D$, and different summands cannot become isomorphic: an
isomorphism would make their idempotents equivalent in $D^r$.
Apply this argument to each singleton and each pair to obtain
the assertion for an arbitrary collection of constant objects.
\end{proof}

\subsection{The first family for a constant raw-map category}

\begin{lemma}\label{conn:ordinary-dichotomy}\label{conn:raw-first-family}
Let $k_0$ be algebraically closed, let $\mathcal P$ be an
idempotent-complete additive $k_0$-category with an additive
generator and finite-dimensional morphism spaces, and let
$F:\mathcal P\to\modu k_0$ be additive and $k_0$-linear.
Consider all maps $u:U\to F(P)$, with $P\in\mathcal P$ and $U$ a
finite-dimensional $k_0$-space, and all pairs
$(s:U\to U',f:P\to P')$ satisfying $F(f)u=u's$.
If this raw-map category has infinitely many indecomposables,
then some fixed source dimension and fixed isomorphism class of the
lower object $P$ support infinitely many of them.
\end{lemma}
\begin{proof}
Choose a basic generator $G$ of $\mathcal P$ and put
$A=\End_{\mathcal P}(G)^{\op}$, $N=F(G)$, with the right
$A$-action induced by $F$. The functor
$\Hom_{\mathcal P}(G,-)$ identifies $\mathcal P$ with finite left
projective $A$-modules, and evaluation gives the natural isomorphism
$F(P)\cong N\otimes_AP$. It is an isomorphism for $P=G$,
then for finite sums and their idempotent summands, and it
intertwines every lower map. Define the finite-dimensional basic algebra
\[
 B=\begin{pmatrix}A&0\\N&k_0\end{pmatrix}.
\]
A left $B$-module is a triple $(P,V,\varphi)$ with
$\varphi:N\otimes_AP\to V$. Its projectives include
\[
 Q(P)=(P,N\otimes_AP,1),\qquad S=(0,k_0,0).
\]
A map $(f,h)$ between triples satisfies
$h\varphi=\varphi'(1_N\otimes f)$. Applying this equation to
the four source--target choices gives the complete Hom spaces
\[
 \begin{aligned}
 \Hom_B(Q(P),Q(P'))&=\Hom_A(P,P'),\\
 \Hom_B(S\otimes U,Q(P))&=\Hom_{k_0}(U,N\otimes_AP),\\
 \Hom_B(S\otimes U,S\otimes U')&=\Hom_{k_0}(U,U'),\\
 \Hom_B(Q(P),S\otimes U')&=0.
 \end{aligned}
\]
In the first equality $h=1_N\otimes f$ is forced; in the
second the top map is zero and the bottom map is arbitrary;
in the third only the bottom map remains; in the fourth the
condition is $h1=0$. Moreover
\[
 J(B)=\begin{pmatrix}J(A)&0\\N&0\end{pmatrix}.
\]
Thus every map $S\otimes U\to Q(P)$ is a radical morphism
between projectives, and all its ordinary commuting squares
are exactly the original raw-map morphisms.

We use the full Drozd equivalence between the module category
of the Drozd ditalgebra of a finite-dimensional basic algebra
and its category of radical arrows between projectives
\cite[\S19.8]{BSZ2009}; see also \cite[proof of Lemma~5.3, pp.~51--53]{BPS2011}.
Keep the source copy of $S$ and the target copies of all
$Q(P_i)$, where the $P_i$ are the primitive $A$-projectives,
and delete the other vertices in one idempotent deletion.
Explicitly, if $e_s$ is the new source idempotent and $e_1,\ldots,e_r$
are the old target idempotents, retain
\[
 e=e_s^{(1)}+\sum_{i=1}^r e_i^{(2)},
\]
where the first copy records the domain of a radical arrow and the
second copy records its codomain.
The retained full category is precisely the raw-map category
above. This is one of the constructible ditalgebras of
\cite[Definition~4.1]{CDP2014}; the base field is algebraically
closed and hence satisfies its perfect-field hypothesis.
Corollary~4.2 of that paper says that infinite representation
type implies strong unboundedness of central endolength.

For a retained finite-dimensional indecomposable $Z$, its
ordinary endomorphism algebra is local and its residue field
is $k_0$. Every simple module over that endomorphism algebra
therefore has $k_0$-dimension one. Its action on the retained
vertex space $eZ$, through the degree-zero
part of a morphism, has length equal to its total dimension. The central factor
in the definition of central endolength is one, since the
residue division algebra is $k_0$. Consequently
\[
 c\text{-}\operatorname{endol}(Z)
   =\dim_{k_0}U+\sum_i m_i,
 \qquad P=\bigoplus_iP_i^{m_i}.
\]
The published conclusion supplies infinitely many
indecomposables at some common value of this integer. There
are finitely many tuples of nonnegative integers with that
sum, so one exact raw shape contains infinitely many.
The retained vertices include pure sources, pure targets, and
all zero values of $F$. An idempotent square splits its source
and its target and is still supported on these vertices;
therefore the argument includes every projective summand.
\end{proof}

\subsection{Restriction and additive generators}

\begin{lemma}\label{conn:generator-base-change}
If $\mathcal C_{k_0}=\add C_0$ for a finite object $C_0$, then
$\mathcal C_k=\add C_k$, where
$C_k=C_0\otimes_{k_0}k$.
\end{lemma}
\begin{proof}
For each fixed constant projective shape, connection matrices
form an affine space and the underlying projective
automorphisms form the open unit group of a finite-dimensional
endomorphism algebra. Because $C_0$ has finitely many
indecomposable summands and every nonzero summand consumes a
positive total projective multiplicity, only finitely many
direct sums of those summands have the specified shape.
Their orbits are constructible and cover all $k_0$-points of
the affine space. A nonempty constructible complement over
the algebraically closed field $k_0$ would have a $k_0$-point.
Thus the complement is empty, and these orbits cover after
extension to any algebraically closed overfield.

Take $Y\in\mathcal C_k$ and an algebraic closure
$\Omega$ of $k$. Every underlying projective shape over
$k$ comes from $k_0$, because the semisimple quotient of
$B_0$ is split. The preceding paragraph gives
$Y_\Omega\in\add(C_k)_\Omega$. Horizontal Hom spaces
are kernels of finite linear maps and commute with field
extension. Consider the composition map
\[
 \Hom_{\mathcal C_k}(C_k,Y)\otimes_k\Hom_{\mathcal C_k}(Y,C_k)
       \longrightarrow\End_{\mathcal C_k}(Y),\qquad
       h\otimes g\longmapsto hg.
\]
After extension to $\Omega$, its image contains $1_Y$.
Faithful flatness therefore puts $1_Y$ in its original image.
Writing $1_Y=\sum_jh_jg_j$ gives a split inclusion of $Y$
into a finite sum of $C_k$, as required.
\end{proof}

Restriction of scalars defines
$\Psi:\mathcal T_D\to\mathcal C_k$: the underlying
$B_k$-module is projective, since $B_D$ is finite free
over $B_k$, and the targets identify by
\[
 \operatorname{Res}(P\otimes_{B_D}M_D)
  \longrightarrow\operatorname{Res}(P)\otimes_{B_k}M_k,
 \qquad p\otimes(m\otimes a)\longmapsto pa\otimes m.
\]
The restriction of $\theta$ to $B_k$ is $\beta_k$.

\begin{lemma}[The full restriction adjunction]\label{conn:adjunction}
The functors above satisfy $G\dashv\Psi$, with natural
bijections on the complete horizontal Hom spaces
\begin{equation}\label{conn:full-adjunction}
 \Hom_{\mathcal T_D}(GY,X)
     \cong\Hom_{\mathcal C_k}(Y,\Psi X).
\end{equation}
Moreover $\Psi$ reflects isomorphisms. If $L_a$ denotes regular
multiplication by $a\in D$ in a $k$-basis and $\Xi_i$
is the matrix of $\delta_i$, extend this notation coefficientwise
to $B_D$- and $M_D$-valued matrices in constant bases; $\beta$ acts
entrywise. The restriction frame is
\begin{equation}\label{conn:psi-sign}
 \Psi(T)=L_T-\sum_i\omega_i\Xi_i.
\end{equation}
\end{lemma}
\begin{proof}
For a $B_k$-linear $h:Y\to\Psi X$, its unique
$B_D$-linear extension is $h_D(y\otimes a)=h(y)a$.
Applying the Leibniz rule for $\nabla_X$ to $h(y)a$ and using
\eqref{conn:scalar-extension} shows that $h_D$ is horizontal
if and only if $h$ is horizontal. This proves the natural
bijections, for arbitrary projective sources and targets.

In coefficient matrices the elementary identity
\begin{equation}\label{conn:coefficient-commutator}
 [\Xi_i,L_a]=L_{\delta_i(a)}
\end{equation}
is the Leibniz rule on an arbitrary element of $D$.
The underlying restricted connection is
$\beta+\sum_i\omega_i\Xi_i-L_T$, which proves
\eqref{conn:psi-sign}. For every rectangular $F$, expansion in
the displayed order gives
\[
 \begin{aligned}
 &\beta(L_F)+L_F\Psi(T)-\Psi(T')L_F\\
 &\quad=L_{\beta(F)+FT-T'F}
       +\sum_i\omega_i(\Xi_iL_F-L_F\Xi_i)\\
 &\quad=L_{\theta(F)+FT-T'F}.
 \end{aligned}
\]
Thus the formula verifies the full horizontal equation, with
the same sign as the intrinsic adjunction. If $\Psi F$ is an
isomorphism, its underlying inverse is automatically
$D$-linear because $F$ is. Differentiating $F^{-1}F=1$ in
the horizontal equation shows that this inverse is horizontal.
Hence $\Psi$ reflects isomorphisms.
\end{proof}

\begin{lemma}[Relative projectivity]\label{conn:relative-projectivity}
Let $S\subseteq E$ be finite-dimensional algebras with
$J(E)=EJ(S)$. A finite right $E$-module which is projective
over $S$ is projective over $E$.
\end{lemma}
\begin{proof}
Take a finite projective cover $P\twoheadrightarrow V$ over
$E$, with kernel $K\subseteq PJ(E)=PJ(S)$. The surjection
splits over $S$ because $V_S$ is projective. For an $S$-linear
retraction $\rho:P\to K$ one has
\[
 K=\rho(K)\subseteq\rho(PJ(S))=KJ(S).
\]
The reverse inclusion is automatic. Iteration and nilpotence
give $K=0$, proving that $V$ is projective over $E$.
\end{proof}

\begin{theorem}[Return from constants]\label{thm:twisted-connections}
For the data \eqref{conn:twisted-data}, assume that
$\mathcal T_D$ satisfies $\NF$. Suppose, in addition, that
if $\mathcal C_{k_0}$ has infinitely many indecomposables,
then some one underlying projective shape contains infinitely
many of them. This additional property holds in particular
when $\mathcal C_{k_0}$ is equivalent to a category in
Lemma~\ref{conn:raw-first-family} by an equivalence preserving
the specified shapes.
Then $\mathcal C_{k_0}$ has a finite basic generator $C_0$. Put
$C_k=C_0\otimes_{k_0}k$. We have
\begin{equation}\label{conn:complete-generator}
 \mathcal C_k=\add C_k,
 \qquad\mathcal T_D=\add(GC_k).
\end{equation}
The extended indecomposable summands of $C_0$ are pairwise
nonisomorphic and are all the indecomposables of
$\mathcal T_D$. Each has ordinary endomorphism residue field
$D$, with its given central $k$-structure.
\end{theorem}
\begin{proof}
If $\mathcal C_{k_0}$ were infinite, the additional property
would give infinitely many nonisomorphic indecomposables of a
single projective shape. Proposition~\ref{conn:reflection},
applied separately to singletons and pairs, extends them to
distinct indecomposables of the same $B_D$-projective shape.
This contradicts $\NF$. Choose its finite basic generator
$C_0$. Lemma~\ref{conn:generator-base-change} proves the
first equality in \eqref{conn:complete-generator}.

Put $A=GC_k$, $S=\End_{\mathcal C_k}(C_k)$, and
$E=\End_{\mathcal T_D}(A)$. For $X\in\mathcal T_D$, let
$V=\Hom_{\mathcal T_D}(A,X)$, a right $E$-module by precomposition.
The full adjunction identifies its restriction to $S$ with
\[
 V_S\cong\Hom_{\mathcal C_k}(C_k,\Psi X).
\]
The right side is projective, since
$\Psi X\in\add C_k$. Proposition~\ref{conn:reflection}
gives $J(E)=EJ(S)$, so Lemma~\ref{conn:relative-projectivity}
makes $V_E$ projective.

Choose an idempotent representing $V$ as a summand of $E^m$.
It is a horizontal idempotent on $A^m$ and splits
to an object $Q\in\add A$ with
$\Hom_{\mathcal T_D}(A,Q)\cong V$. Evaluating this module isomorphism on
the standard maps into $A^m$, then restricting to its
idempotent summand, constructs $q:Q\to X$ such
that $\Hom_{\mathcal T_D}(A,q)$ is the prescribed isomorphism. The
adjunction makes $\Hom_{\mathcal C_k}(C_k,\Psi q)$ an isomorphism.
Both objects of $\Psi q$ lie in $\add C_k$, where the
representable functor is fully faithful; hence $\Psi q$ is
invertible. Conservativity of $\Psi$ makes $q$ invertible.
This proves the second equality of
\eqref{conn:complete-generator} for every twisted object.
Finally Proposition~\ref{conn:reflection} gives the asserted
indecomposability, distinctness, and residue fields.
\end{proof}

% Source: parts/04_matched.tex
\section{Subspaces and matched residue fields}\label{sec:subspaces}

Throughout this section, $O$ is a commutative Artin local ring with
separably closed residue field $k$, and $D/k$ is a finite purely
inseparable field extension. Write $d=[D:k]$.
A finite $O$-linear coefficient category
means an idempotent-complete additive category $\mathcal C$ with an
additive generator and with all morphism modules of finite $O$-length.
Choose representatives $X_1,\ldots,X_s$ of its indecomposable objects.
Let
\[
 V:\mathcal C\longrightarrow\modu D
\]
be an additive $O$-linear functor, where the values are finite right
$D$-spaces and the central $O$-action on them factors through $k$.

\begin{definition}\label{def:match:categories}
The subspace category $\mathcal S(\mathcal C,V)$ has objects $(X,L)$,
where $X\in\mathcal C$ and $L\subseteq V(X)$ is a right $D$-subspace.  Its
morphisms $(X,L)\to(X',L')$ are all $f\in\Hom_{\mathcal C}(X,X')$ such
that $V(f)L\subseteq L'$; composition is composition in $\mathcal C$.
The raw-frame category $\mathcal F(\mathcal C,V)$ has objects
\[
 (U,u,X),\qquad u:U\longrightarrow V(X),
\]
with $U$ a finite right $D$-space and $u$ any $D$-linear map.  A morphism
$(U,u,X)\to(U',u',X')$ is a pair $(s,f)$ satisfying
\begin{equation}\label{eq:match:frame-square}
 V(f)u=u's,
 \qquad s\in\Hom_D(U,U'),\quad f\in\Hom_{\mathcal C}(X,X').
\end{equation}
Its composition is $(s',f')(s,f)=(s's,f'f)$.
The shape of a frame is $(c;n_1,\ldots,n_s)$, where
$c=\dim_DU$ and $X\cong\bigoplus_iX_i^{n_i}$.  For a subspace use
$c=\dim_DL$.  Finiteness at a fixed shape always concerns isomorphisms
over the given fields.
\end{definition}

The monic frames form a category equivalent to
$\mathcal S(\mathcal C,V)$: a morphism on their sources is uniquely
determined by its lower map.  For an arbitrary frame, a $D$-linear
complement to $\ker u$ gives an actual decomposition
\begin{equation}\label{eq:match:source-splitting}
 (U,u,X)\cong(\ker u,0,0)\oplus(U/\ker u,\overline u,X).
\end{equation}
The displayed isomorphism uses the chosen complement. Thus
the only additional indecomposable in the raw-frame convention is
$(D,0,0)$, whose endomorphism ring is $D$.  Both categories are
idempotent complete: an idempotent pair splits $U$ and $X$, and
\eqref{eq:match:frame-square} makes $u$ respect the two splittings.

\begin{theorem}[The subspace theorem]\label{thm:subspaces}
Let $\mathcal C,V,D$ be as above. Suppose that, for every tuple
$(c;n_1,\ldots,n_s)$ of nonnegative integers, the
raw-frame category $\mathcal F(\mathcal C,V)$ has only finitely
many isomorphism classes of that shape. Then both
$\mathcal F(\mathcal C,V)$ and $\mathcal S(\mathcal C,V)$ have
only finitely many indecomposable isomorphism classes.
\end{theorem}

We call the hypothesis of this theorem $\NF$. Its proof is
completed in Section~\ref{sec:mixed}. This section proves the
capacity bounds and the case of matched residue fields.

\begin{lemma}\label{lem:match:fixed-shape}
The condition $\NF$ is equivalent to finiteness of the subspace
isomorphism classes for every fixed lower object and subspace
dimension.
\end{lemma}
\begin{proof}
The monic full subcategory is equivalent to the subspace category.
For a raw frame of source dimension $c$, the decomposition
\eqref{eq:match:source-splitting} has kernel dimension between
zero and $c$, and its remaining subspace has dimension
$c-\dim_D\ker u$. At a fixed lower multiplicity vector there
are finitely many such dimensions. The pure source is a direct
sum of copies of $(D,0,0)$. Thus finiteness in the monic category
implies finiteness of all raw isomorphism classes of the specified
shape, and the reverse implication follows by restriction.
\end{proof}

\subsection{Action quotients and capacity}

Call $X_i$ live if $V(X_i)\ne0$.  If $Z$ is a direct sum of the other
coefficient objects, then every frame with target $X\oplus Z$ has the
actual direct summand $(0,0,Z)$.  There are only finitely many such
indecomposable pure targets; their endomorphism rings and residue
fields remain their original ones.  We may therefore first work on
the full additive subcategory of live coefficient objects.

For its basic generator $G$, let
\[
 E=\End_{\mathcal C}(G),\qquad
 I=\ker\bigl(E\longrightarrow\End_DV(G)\bigr),\qquad
 \Gamma=E/I.
\]
The image $\Gamma$ is a finite-dimensional $k$-algebra, even
when $O$ has no coefficient-field section.  Indeed the central
maximal ideal of $O$ acts by zero on the fibre.  In a live primitive
corner, an element of $I$ cannot be a unit.  Its diagonal component
therefore belongs to the local radical; all components between
different indecomposable types already belong to $J(E)$.  Hence
$I\subseteq J(E)$, and $I^q=0$ for a fixed $q$.

Replace each lower Hom by its complete image on the fibre.  The
functor on raw frames is full: an arbitrary lift of an effective
lower map still satisfies \eqref{eq:match:frame-square}.  On each
endomorphism ring its kernel $\mathcal I(U,u,X)$ consists precisely
of the pairs $(0,f)$ with entries of $f$ in $I$.  The same exponent $q$ kills this
kernel at every multiplicity, since each entry of a $q$-fold matrix
product is a sum of $q$-fold products in $I$.  The full ordinary endomorphism maps are surjective, with
\begin{equation}\label{eq:match:nilpotent-comparison}
 \End_{\rm eff}(U,u,X)
   \cong\End_{\rm original}(U,u,X)/\mathcal I(U,u,X),
 \qquad \mathcal I(U,u,X)^q=0.
\end{equation}
Units lift, so the functor reflects isomorphisms and
indecomposability, and preserves primitive residue division rings.
The effective additive category includes all idempotent summands:
idempotents lift through the same nilpotent ideal.

Assume $\NF$ for the rest of this section. The action quotient
preserves this condition at each original shape.

For the matrix groups used below, the orbit-dimension argument
takes the following form.  Suppose all $k$-points of an affine cell of dimension
$N$ define objects of one shape, and actual isomorphism implies an
orbit relation under a group of dimension $g$.  Suppose also that
the common scalar $k^\times$ acts trivially on the parameters.
Then fixed-shape finiteness forces $N<g$.  To see the one-dimensional
loss without a smoothness assumption, cover the group by the finitely
many open sets where one chosen $k$-coordinate is nonzero, and
multiply the entire group tuple by its reciprocal.  This leaves its
action unchanged and sets that coordinate to one.  Each orbit is
therefore contained in a finite union of rational images of dimension
at most $g-1$.  Finitely many such orbit closures cannot contain all
points of an affine $N$-cell when $N\geq g$, since $k$ is
infinite. This is the conclusion of
Lemma~\ref{lem:orbit-dimension}.

\begin{lemma}[Layer and repeated-grade capacity]\label{lem:match:capacity}
Let $X$ be a live indecomposable coefficient object, put
$W=V(X)$ and
$R=\im(\End_{\mathcal C}(X)\to\End_DW)$,
and let $L=R/J(R)$. Embed $L,D$ in a common algebraic
closure of $k$. Put
\[
 F=LD,\qquad l=[L:k],\quad
 f=[F:k],\qquad
 v=\frac{f^2}{ld}=[F:L][F:D].
\]
If a nonzero layer $J(R)^iW/J(R)^{i+1}W$, with $i\geq0$, has composition length $m$
as an $L$--$D$ bimodule, then $m^2v<4$.  If $W$ has $t$ composition
factors as an $R$--$D$ bimodule, then $tv<4$.
Consequently every nonzero $R$-radical layer is the simple bimodule
$F$.  If $L\ne D$, then $W=F$, $R=L$, and $v$ is either $2$ or $3$.
If $L=D$, then $W$ is uniserial as a left $R$-module and
$\dim_DW\leq3$.
\end{lemma}
\begin{proof}
The fields $L,D$ are finite purely inseparable extensions of
$k$ by Lemma~\ref{lem:division-fields}.  The multiplication map
$L\otimes_k D\to F$ has nilpotent kernel: in positive
characteristic choose a common $p$-power carrying both fields into
$k$, and apply that power to an element of the kernel.  Its
quotient is the field $F$, so the tensor algebra is local with unique
simple module $F$.  In characteristic zero the fields equal
$k$.  Thus the layer
$W_i=J(R)^iW/J(R)^{i+1}W$ has $k$-dimension $mf$.

At lower multiplicity $n$, fix a $D$-linear section of $W_i$ into
$J(R)^iW$ and lift every raw map $A:D^c\to W_i^n$.  An actual
isomorphism preserves the $R$-radical filtration and gives the
necessary equation
\[
 P_{W_i}A=A'Q,
 \qquad P\in\operatorname{GL}_n(L),\quad
 Q\in\operatorname{GL}_c(D),
\]
where $P_{W_i}$ is the actual $L$-action, including any initially
nonsplit bimodule structure.  The parameter dimension is $mfnc$;
the group dimension is $ln^2+dc^2$.  Common $k$-scalars act
trivially.  Hence
\begin{equation}\label{eq:match:layer-capacity}
 ln^2+dc^2-mfnc\geq1.
\end{equation}
Take $c=mfn/(2d)$ after multiplying $n$ to clear denominators.  The
left side becomes $ln^2(1-m^2v/4)$, proving $m^2v<4$.  Since
$v\geq1$, the positive integer $m$ is one.

For the second assertion choose an $R$--$D$ composition flag of $W$.
Such a flag exists because $R\otimes_k D$ is Artinian.  Its
simple factors are $F$; on every copied grade of $W^n$ an actual
lower map induces the same matrix $P\in\Mat_n(L)$.  The action on a
simple grade is unique because the field extensions are purely
inseparable.  In each of $t$ selected grades choose independently a
$D$-subspace of dimension $c=fn/(2d)$, and lift their direct sum by
fixed $D$-linear sections of the flag.  Intersecting this subspace
with the flag recovers the chosen associated-graded subspaces:
the last nonzero grade of a vector cannot be cancelled by vectors
from earlier sections.  Thus actual isomorphism forces the tuple
of subspaces to be carried to the other tuple by the single head
$P\in\operatorname{GL}_n(L)$.
Each Grassmannian cell has dimension $dc(fn/d-c)$ over $k$.
The necessary dimension inequality is therefore
\begin{equation}\label{eq:match:grade-capacity}
 \frac{tf^2n^2}{4d}<ln^2,
 \qquad\text{or equivalently}\qquad tv<4.
\end{equation}
These are rational choices of dimensions made integral by scaling;
no extension of the field of isomorphism is being made.

If $L\ne D$, then $v\geq2$, so $t=1$.  The radical of $R$ kills
this simple bimodule, and faithfulness gives $J(R)=0$.  Hence
$R=L$ and $W=F$.  The integer $v$ is a power of the characteristic,
and $1<v<4$ leaves only $2$ and $3$; one of $L,D$ is then contained
in the other.

If $L=D$, each $R$-radical layer has right $D$-dimension one.  Its
left residue action is a $k$-embedding $D\to D$, hence is the
identity.  It is thus simple even as a left $R$-module.  For any
nonzero left $R$-submodule $H\subseteq W$, whether or not it is
$D$-stable, choose $i$ with $H\subseteq J(R)^iW$ but
$H\nsubseteq J(R)^{i+1}W$.  Simplicity gives
$J(R)^iW=H+J(R)^{i+1}W$.  The quotient by $H$ equals its product
with $J(R)$ and is zero by nilpotence.  Thus $H=J(R)^iW$.
Finally \eqref{eq:match:grade-capacity}, with $v=1$, gives $t\leq3$.
\end{proof}

\begin{lemma}[Zero-cross capacity]\label{lem:match:zero-cross}
Suppose two selected fibre coordinates belonging to different
coefficient types have own residue fields $L_1,L_2$, dimensions
$f_i$ over $k$, and all actual
coefficients between them vanish in both directions.  Each may be
a grade of an invariant flag, provided the diagonal action on that
grade is the indicated residue action.  Set
$l_i=[L_i:k]$ and $v_i=f_i^2/(l_i d)$.  Then
\begin{equation}\label{eq:match:zero-cross}
 v_1+v_2<4.
\end{equation}
\end{lemma}
\begin{proof}
Write $W_i$ for the selected right $D$-space or flag quotient, so that
$\dim_k W_i=f_i$, with its indicated $L_i$-action.
Choose right $D$-linear sections for the flag quotients.
Take every raw map from $D^c$ to $W_1^a\oplus W_2^b$, setting all
other input coordinates to zero. On these two rows an actual
isomorphism supplies heads in
$\operatorname{GL}_a(L_1)$ and $\operatorname{GL}_b(L_2)$ and a
source matrix in $\operatorname{GL}_c(D)$.  The selected cross terms
are zero; exterior rows can only impose further conditions.  The
parameter and group dimensions are respectively
$c(f_1a+f_2b)$ and $l_1a^2+l_2b^2+dc^2$.  Hence
\[
 l_1a^2+l_2b^2+dc^2-c(f_1a+f_2b)\geq1.
\]
At $a=f_1c/(2l_1)$ and $b=f_2c/(2l_2)$, with denominators cleared,
the left side is $dc^2(1-(v_1+v_2)/4)$, which proves the claim.
\end{proof}

\subsection{Matched endomorphism actions and rectangular images}

For the remainder of this section every live coefficient object has
residue field $D$, identified as a $k$-field.  This identification
has no choice: a purely inseparable field admits at most one
$k$-embedding into another field.  Give each fibre an ordered
right $D$-basis adapted to its uniserial radical flag, with the top
first.  A basis position will be called a grade.  A coefficient
object with one, two, or three grades will be called a singleton,
double, or triple, respectively.
For a live indecomposable $X$, put $r_X=\dim_DV(X)$ and
$R_X=\im(\End_{\mathcal C}(X)\to\End_DV(X))$.
For a fixed $X$, write $W=V(X)$, $R=R_X$, and $r=r_X$.
We write $I_r$ for the identity matrix and $E_{ij}$ for the matrix units.

\begin{lemma}\label{lem:match:own}
The radical contains an actual regular nilpotent operator on each
fibre of dimension greater than one. In a cyclic basis for that
operator, the complete own action rings are exactly
\begin{align*}
 r=1:&\quad D,\\
 r=2:&\quad DI_2\oplus DE_{21},\\
 r=3:&\quad DI_3\oplus DE_{21}\oplus DE_{32}\oplus DE_{31},
\end{align*}
or, in the remaining length-three case,
\begin{equation}\label{eq:match:derivative-corner}
 \left\{aI_3+b(E_{21}+E_{32})+cE_{31}
                    -\delta(a)E_{32}:a,b,c\in D\right\},
\end{equation}
where $\delta:D\to D$ is a $k$-derivation.  In the last case
every amplified rectangular own map is exactly
\begin{equation}\label{eq:match:rectangular-own}
 R(A,B,C)=
 \begin{pmatrix}A&0&0\\ B&A&0\\ C&B-\delta(A)&A\end{pmatrix},
\end{equation}
where $A,B,C$ are arbitrary $D$-matrices of the same rectangular
size and $\delta$ acts entrywise.
A triple whose action has the form
\eqref{eq:match:derivative-corner} will be called tied.
\end{lemma}
\begin{proof}
Every matrix is lower triangular with a common diagonal entry
$a\in D$, and the radical is strictly lower triangular.
In length two the adjacent coefficient on the radical is nonzero.
In length three, $J(R)^2W\ne0$: a product of two strict lower
triangular matrices has $(3,1)$ entry equal to the first factor's
$(3,2)$ entry times the second factor's $(2,1)$ entry. Hence both
adjacent coefficient maps $J(R)\to D$ are nonzero. Their kernels
are proper $k$-linear subspaces and cannot cover $J(R)$. Choose
an actual $N\in J(R)$ outside them. Then $N^2\ne0$, $N^3=0$,
and a cyclic right $D$-basis $(v,Nv,N^2v)$ puts $N$ in the form
$E_{21}+E_{32}$. The analogous cyclic basis in dimension two
puts its chosen nonzero radical operator in the form $E_{21}$.

In length two its nonzero $(2,1)$ coordinate is multiplied by $a$ when we
multiply by any actual lift of $a$.  Hence the radical is $DE_{21}$.
Subtracting this actual radical part from a lift gives $aI_2$.

In length three, $J(R)^2W\ne0$, so $J(R)^2\ne0$.  It is supported
at $(3,1)$, and multiplication by arbitrary actual residue lifts
gives $J(R)^2=DE_{31}$.  The image of $J(R)$ in its two adjacent
coordinates $(2,1),(3,2)$ is a $D$-subspace: for an actual lift $r_a$
and $j\in J(R)$,
\[
 (r_aj)_{21}=a j_{21},\qquad (r_aj)_{32}=a j_{32}.
\]
Both coordinate projections are nonzero.  If this image has
dimension two, the radical is the entire strict lower triangle,
and subtraction gives all scalar diagonals.

In the remaining case the actual $N$ constructed above spans the
adjacent image. The radical is then
$DN\oplus DE_{31}$.  For an arbitrary lift
$aI_3+uE_{21}+vE_{32}+wE_{31}$, subtract the actual element
$uN+wE_{31}$.  The result
\[
 \sigma(a)=aI_3+\eta(a)E_{32}
\]
is the unique lift with zero strict first column.  Uniqueness proves
additivity.  Since $E_{32}^2=0$, multiplication proves
$\eta(ab)=a\eta(b)+\eta(a)b$.  For $a\in k$, the scalar matrix
already lies in $R$, so $\eta(a)=0$.  Taking $\delta=-\eta$ gives
\eqref{eq:match:derivative-corner}. This gives a coefficient-field
section $\sigma:D\to R$. It need not be central, since
$[\sigma(a),N]=-\delta(a)E_{31}$.

The full rectangular Hom is obtained by putting arbitrary elements
of the own ring in each multiplicity entry, which gives
\eqref{eq:match:rectangular-own}.  Its complete multiplication is
\begin{equation}\label{eq:match:own-product}
 R(A,B,C)R(X,Y,Z)
 =R\bigl(AX,BX+AY,CX+(B-\delta(A))Y+AZ\bigr).
\end{equation}
Indeed the $(3,2)$ block of the left side is
$(B-\delta(A))X+A(Y-\delta(X))$; the prescribed block on the
right is $BX+AY-\delta(AX)$.  These are equal by
$\delta(AX)=\delta(A)X+A\delta(X)$.  The $(2,1)$ and $(3,1)$
blocks are respectively $BX+AY$ and
$CX+(B-\delta(A))Y+AZ$, and the diagonal is $AX$.
\end{proof}

For distinct coefficient objects $X,Y$, write
$B_{YX}=\im\Hom_{\mathcal C}(X,Y)\subseteq\Mat_{r_Y\times r_X}(D)$.
A position $(i,j)$ is supported if $b_{ij}\ne0$ for some
$b\in B_{YX}$. A supported position $(i,j)$
dominates $(u,v)$ if $i\leq u$ and $j\geq v$.  A step is a supported
position not strictly dominated by another supported position.  Let
$S(B_{YX})$ be the sum of the individual $D$-coordinate lines
strictly dominated by a step.

\begin{lemma}[Two separating families]\label{lem:match:separating-families}
Let $X,Y$ be distinct triples. Either of the following configurations
contradicts $\NF$:
\begin{enumerate}
\item $B_{XY}=0$ and every element of $B_{YX}$ has zero $(1,3)$
entry;
\item $B_{YX}$ is lower triangular with diagonal image
$D(\alpha_1,\alpha_2,\alpha_3)$, where every $\alpha_i\ne0$,
and $B_{XY}$ is strictly lower triangular.
\end{enumerate}
\end{lemma}
\begin{proof}
For the first case take lower object $X^2\oplus Y^2$ and source
$D^6$, partitioned into blocks of dimensions $1,1,2,1,1$.
Let $e_1,e_2$ be the standard columns of $D^2$.
Write $v=(1,1)^t$ and $w_\lambda=(1,\lambda)^t$ for $\lambda\in D$,
and use the frame
\begin{equation}\label{eq:match:paired-family}
 \begin{array}{c|ccccc}
 x_1&e_1&0&0&0&0\\
 x_2&0&e_2&0&0&0\\
 x_3&0&0&I_2&0&0\\
 y_1&0&0&I_2&0&0\\
 y_2&0&0&0&v&0\\
 y_3&0&0&0&0&w_\lambda
 \end{array}.
\end{equation}
Every frame is injective. Denote its six displayed row matrices
by $X_1,X_2,X_3,Y_1,Y_2,Y_3(\lambda)$. For $\lambda,\mu\in D$,
a lower isomorphism from the $\lambda$-frame to the $\mu$-frame
has own heads $P,Q\in\GL_2(D)$, own lower blocks
$A_{21},A_{31},A_{32}$ and $C_{21},C_{31},C_{32}$, and
forward cross blocks $K_{ij}$ with $K_{13}=0$. If an own corner
is tied, its actual condition remains
$A_{32}=A_{21}-\delta_X(P)$ or
$C_{32}=C_{21}-\delta_Y(Q)$, where $\delta_X,\delta_Y$ are
the derivations in \eqref{eq:match:derivative-corner}. With the entire source matrix
$H=(H_{ij})$ in the indicated block sizes, all six row equations
are
\[
 \begin{aligned}
 PX_1&=X_1H,\\
 A_{21}X_1+PX_2&=X_2H,\\
 A_{31}X_1+A_{32}X_2+PX_3&=X_3H,\\
 K_{11}X_1+K_{12}X_2+QY_1&=Y_1H,\\
 K_{21}X_1+K_{22}X_2+K_{23}X_3+C_{21}Y_1+QY_2&=Y_2H,\\
 K_{31}X_1+K_{32}X_2+K_{33}X_3+C_{31}Y_1+C_{32}Y_2
          +QY_3(\lambda)&=Y_3(\mu)H.
 \end{aligned}
\]
The first row in source column $1$ gives
$Pe_1=e_1H_{11}$; the second row in column $2$ gives
$Pe_2=e_2H_{22}$. Thus $P$ is diagonal. Rows $x_3,y_1$ in
the middle column give $P=H_{33}=Q$. Row $y_2$ in column $4$
gives $Qv=vH_{44}$, so $P=Q=aI_2$ with $a\ne0$. Row $y_3$
in column $5$ gives $a(1,\lambda)^t=(1,\mu)^tH_{55}$,
hence $H_{55}=a$ and $\lambda=\mu$. The remaining terms in the
displayed equations vanish in these columns.
The infinite labels $\lambda\in D$ contradict $\NF$.

For the second case use lower object $X\oplus Y$, source $D^3$,
and
\[
 L_\lambda=\operatorname{diag}(0,1,\lambda),\qquad
 f_\lambda=\binom{I_3}{L_\lambda}.
\]
Write an arbitrary full lower isomorphism and source matrix as
$\left(\begin{smallmatrix}A&G\\B&C\end{smallmatrix}\right)$
and $H$. The complete equations are
\[
 A+GL_\lambda=H,\qquad B+CL_\lambda=L_\mu H.
\]
The diagonal entries of $A,C$ are constant scalars $a,c$;
those of $B$ are $t\alpha_1,t\alpha_2,t\alpha_3$; and $G$
has zero diagonal. Comparing the three diagonal entries gives
\[
 t\alpha_1=0,\qquad t\alpha_2+c=a,\qquad
 t\alpha_3+c\lambda=\mu a.
\]
Thus $t=0$, $c=a$, and $\lambda=\mu$, since $a\ne0$ for
an actual lower isomorphism. This is again a fixed-shape
infinite family.
\end{proof}

\begin{lemma}[Linearity of the complete cross images]
\label{lem:match:cross-linearity}
Every $B_{YX}$ with $X\ne Y$ is a $D$-linear subspace.
\end{lemma}
\begin{proof}
If either own ring contains all scalar matrices $aI$, actual
multiplication at that end proves the assertion. It remains
to treat two tied triples with nonzero derivations $\delta$
at the source and $\eta$ at the target. Put $B=B_{YX}$ and
\[
 S=\{b\in B:Db\subseteq B\},\qquad
 \sigma_\eta(a)=aI-\eta(a)E_{32}.
\]
The space $S$ is $D$-linear and stable under the actual own
actions. For $s\in S$,
$\sigma_\eta(a)s-as=-\eta(a)E_{32}s\in S$.
Choose $a$ with $\eta(a)\ne0$; thus $E_{32}S\subseteq S$,
and $E_{21}S\subseteq S$ follows from stability under
$N=E_{21}+E_{32}$. The corresponding right identities give
$SE_{21},SE_{32}\subseteq S$; products also give the operations
by $E_{31}$.

If $b\in B$ has first row zero, then
$(\sigma_\eta(a)+\eta(a)N)b=ab$ for every $a$, so $b\in S$.
If its third column is zero, then $b\sigma_\delta(a)=ab$ and
again $b\in S$. Consequently
\begin{equation}\label{eq:match:scalar-closed-shifts}
 NB\subseteq S,\qquad BN\subseteq S.
\end{equation}

Suppose first that $p=b_{13}\ne0$ for some $b\in B$.
Set $s=Nb$ and $t=bN$. The following extractions all take
place in $S$:
\[
 \begin{aligned}
 E_{31}&=p^{-1}E_{32}sE_{31},&
 E_{32}&=p^{-1}E_{32}sE_{32},\\
 E_{33}&=p^{-1}(E_{32}s-b_{11}E_{31}-b_{12}E_{32}),\\
 E_{21}&=p^{-1}(sE_{31}-b_{23}E_{31}),&
 E_{22}&=p^{-1}(sE_{32}-b_{23}E_{32}),\\
 E_{23}&=p^{-1}(s-b_{11}E_{21}-b_{12}E_{22}
                -b_{21}E_{31}-b_{22}E_{32}-b_{23}E_{33}).
 \end{aligned}
\]
Set $z=t-b_{22}E_{21}-b_{23}E_{22}-b_{32}E_{31}-b_{33}E_{32}$.
Then
$E_{11}=p^{-1}zE_{21}$ and
$E_{12}=p^{-1}(z-b_{12}E_{11})$ also belong to $S$.
In particular $E_{32}b\in S$, so
$ab=\sigma_\eta(a)b+\eta(a)E_{32}b\in B$ for all $a$.
Hence $b\in S$. Subtract its other eight coordinates to obtain
$E_{13}\in S$. In this case $B=S=\Mat_3(D)$.

We may therefore assume $b_{13}=0$ for all $b\in B$.
If $b_{12}=p\ne0$ and $b_{23}=0$, the matrices $s=Nb,t=bN$
give
\[
 \begin{aligned}
 E_{31}&=p^{-1}E_{32}sE_{21},\\
 E_{32}&=p^{-1}(E_{32}s-b_{11}E_{31}),\\
 E_{21}&=p^{-1}(sE_{21}-b_{22}E_{31}),\\
 E_{22}&=p^{-1}(s-b_{11}E_{21}-b_{21}E_{31}-b_{22}E_{32}),\\
 E_{11}&=p^{-1}(t-b_{22}E_{21}-b_{32}E_{31}-b_{33}E_{32}).
 \end{aligned}
\]
If every $g\in B$ has $g_{23}=0$, then $E_{32}g$ uses only
$E_{31},E_{32}$ and belongs to $S$. If some $g_{23}\ne0$,
expanding $Ng$ and subtracting the already obtained terms
gives $E_{33}\in S$; again $E_{32}g\in S$ for every $g$.
In either case $ag=\sigma_\eta(a)g+\eta(a)E_{32}g$ proves
$B=S$. If instead $b_{12}=0,b_{23}=p\ne0$, the explicit
extractions are
\[
 \begin{aligned}
 E_{31}&=p^{-1}E_{32}tE_{21},&
 E_{21}&=p^{-1}(tE_{21}-b_{33}E_{31}),\\
 E_{32}&=p^{-1}(E_{32}t-b_{22}E_{31}),\\
 E_{22}&=p^{-1}(t-b_{22}E_{21}-b_{32}E_{31}-b_{33}E_{32}),\\
 E_{33}&=p^{-1}(s-b_{11}E_{21}-b_{21}E_{31}-b_{22}E_{32}).
 \end{aligned}
\]
The full bottom row is now available in $S$, giving $B=S$
by the same displayed scalar identity.

The image $W$ of $B$ in coordinates $(12),(23)$ is a
$D$-subspace, since actual multiplication by $\sigma_\eta(a)$
multiplies both coordinates by $a$. If $B\ne S$ and $W\ne0$,
the preceding two cases show that neither coordinate projection
has a nonzero kernel. Thus
$W=D(\alpha,\beta)$ with $\alpha\beta\ne0$.
Take $\phi\in B$ with those two entries. Choose
$c\in k^\times$ with $\beta+c\alpha\ne0$. The actual map
\[
 \psi=\phi N+cN\phi
\]
is lower triangular with diagonal
$(\alpha,\beta+c\alpha,c\beta)$ and is invertible as a
$D$-matrix. For any reverse map $g\in B_{XY}$,
$g\psi\in J(R_X)$ is strictly lower triangular, so $g$ is
strictly lower triangular. The diagonal entries of $g\phi$
then force $g_{21}=g_{32}=0$. Therefore $B_{XY}\subseteq DE_{31}$.
If nonzero, this cross image contains $DE_{31}$ by actual residue
multiplication. But
\[
 E_{31}\phi=\phi_{11}E_{31}+\alpha E_{32}
\]
would put $E_{32}$ into the tied source radical
$DN+DE_{31}$. Thus $B_{XY}=0$, and the first family of
Lemma~\ref{lem:match:separating-families} contradicts $\NF$.

It remains that $W=0$, so every $b\in B$ is lower triangular.
Its diagonal image $H\subseteq D^3$ is $D$-linear by actual
residue multiplication. Every $b$ with a zero diagonal
coordinate belongs to $S$. Here are the required extractions.
If $b_{22}\ne0$ and either $b_{11}=0$ or $b_{33}=0$, put
\[
 \Delta=b_{11}b_{33}-b_{22}^2\ne0,
 \qquad E_{31}=b_{22}^{-1}(Nb)E_{21},
\]
and $s_0=Nb-b_{21}E_{31}$, $t_0=bN-b_{32}E_{31}$. Then
\[
 E_{21}=\Delta^{-1}(b_{33}s_0-b_{22}t_0),\qquad
 E_{32}=\Delta^{-1}(-b_{22}s_0+b_{11}t_0)
\]
belong to $S$. They give $E_{32}b\in S$ and then $b\in S$.
If $b_{22}=0$, one has $E_{32}b=b_{21}E_{31}$.
When $b_{11}\ne0$ or $b_{33}\ne0$, extract $E_{31}$ from,
respectively, $E_{32}Nb=b_{11}E_{31}$ or
$(bN)E_{21}=b_{33}E_{31}$. When all diagonal entries are zero,
the first row is zero and \eqref{eq:match:scalar-closed-shifts}
already supplies scalar closure.

If $\dim_DH\ge2$, choose two independent coordinate
functionals on $H$. Their kernels sum to $H$, and every
actual lift of an element of either kernel has a zero
diagonal coordinate and belongs to $S$. Thus $S$ has full
diagonal image $H$. Subtracting such a lift from any $b\in B$
leaves a strictly lower triangular matrix, again in $S$.
The cases $H=0$ and a one-dimensional $H$ with a zero
coordinate give the same conclusion. The sole remaining
possibility is $H=D(\alpha_1,\alpha_2,\alpha_3)$ with every
$\alpha_i\ne0$. A lift $\phi$ of this diagonal is invertible
as a lower triangular matrix. Since $g\phi$ is an own radical
map for every reverse $g$, all reverse maps are strictly
lower triangular. The second separating family contradicts
$\NF$. This exhausts the possibilities and proves $B=S$.
\end{proof}

Call a matrix unit belonging to a coefficient image a prime.
A two-coordinate direction is nonprime when neither of its two
individual coordinate lines belongs to that image.

\begin{lemma}[Strict saturation and the thin list]
\label{lem:match:saturation}
For distinct $X,Y$, every coordinate line strictly dominated
by a support step belongs to $B_{YX}$. The whole cross image
has a $D$-basis of individual matrix units and matrices with
two nonzero entries in distinct, increasing rows and columns.
The only cross images having more than one nonprime
two-coordinate direction occur between distinct triples and have the form
\[
 B_{YX}=DE_{21}\oplus DE_{31}\oplus DE_{32}\oplus H,
\]
where $H$ is a full-support plane in the three diagonal coordinates,
containing no coordinate axis. This diagonal plane has exactly three
nonprime two-coordinate directions, any two of which form a basis of $H$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:match:cross-linearity} the cross image is already
$D$-linear. For $m=r_Y,n=r_X\le3$, identify its coordinates by
\[
 E_{ij}\longleftrightarrow x^{i-1}y^{n-j},\qquad
 A_{m,n}=D[x,y]/(x^m,y^n).
\]
Actual left and right multiplication by the regular shifts
is multiplication by $x,y$. Thus the cross image corresponds to
an ideal $I$ of $A_{m,n}$. Let $K$ be the monomial ideal
generated by the monomials occurring in elements of $I$. Its minimal monomial generators are the support steps.
We prove $(x,y)K\subseteq I$. There are at most three steps;
over the infinite field $D$, some element of $I$ has all its
step coefficients nonzero.

For one step $g=x^ay^b$, write such an element as $gu$, with $u$
a unit in $A_{m-a,n-b}$. Its finite
geometric-series inverse gives $g=u^{-1}gu\in I$, so $I=K$.

For two steps $x^ay^b,x^cy^d$ with $a<c,b>d$, factor out
$g=x^ay^d$ and work in $A_{H,L}$, where $H=m-a$, $L=n-d$.
The ideal $I'=\{q:gq\in I\}$ lies in $(x^h,y^\ell)$,
where $h=c-a$, $\ell=b-d$ belong to $\{1,2\}$. Choose
$f\in I'$ with both head coefficients nonzero. The four
possibilities are as follows.
\begin{enumerate}
\item If $(h,\ell)=(1,2)$, write $f=xU+\beta y^2$ with
$U$ a unit. Modulo $I'$,
$x=-\beta y^2U^{-1}$, so $xy=x^2=0$. This gives the strict
cone. For $(2,1)$ write $f=\alpha x^2+yV$, with $V$ a unit;
then $y=-\alpha x^2V^{-1}$ in the quotient gives $xy=y^2=0$.
\item If $(h,\ell)=(2,2)$, then $H=L=3$, and
\[
 f=\alpha x^2+\beta y^2+\gamma x^2y+\delta xy^2+
        \varepsilon x^2y^2,\qquad\alpha\beta\ne0.
\]
Here $xf=xy^2(\beta+\delta x)$ and
$yf=x^2y(\alpha+\gamma y)$. The factors in parentheses
are units, so $xy^2,x^2y$ and their multiples belong to $I'$.
\item If $(h,\ell)=(1,1)$, write $f=xU+yV$ with $U,V$
units. In the quotient, $x=yu$ for a unit $u$.
If either side length is two, this forces
$x^2=xy=y^2=0$, giving the required strict cone.
\end{enumerate}
Only $H=L=3$, $h=\ell=1$ remains. Here $g=1$, so $I'=I$.
Its steps are the
matrix coordinates $(12),(23)$. The same relation gives
$(x,y)^3\subseteq I$, so the actual cross image contains
\[
 DE_{21}+DE_{31}+DE_{32}.
\]
Choose $\phi$ with $\phi_{12}=\alpha\ne0$,
$\phi_{23}=\beta\ne0$. The triangular invertible combination
$\psi=\phi N+cN\phi$ used above shows that the reverse
cross image is contained in $DE_{31}$. If it were zero, the first
separating family would contradict $\NF$. It is therefore
$DE_{31}$. The actual return products
\[
 E_{31}\phi=\phi_{11}E_{31}+\alpha E_{32},\qquad
 \phi E_{31}=\beta E_{21}+\phi_{33}E_{31}
\]
put the individual adjacent units in the source and target
own radicals, respectively. Their regular shifts put the
other adjacent unit in each own radical. These corners
therefore have full triangular radicals. Now the actual
products
\[
 \begin{aligned}
 E_{21}\phi&=\phi_{11}E_{21}+\alpha E_{22},\\
 E_{32}\phi&=\phi_{21}E_{31}+\phi_{22}E_{32}+\beta E_{33},\\
 \phi E_{21}&=\alpha E_{11}+\phi_{22}E_{21}+\phi_{32}E_{31}
 \end{aligned}
\]
give $E_{22},E_{33},E_{11}$ after subtracting already present
strict lower terms. This completes the exceptional strict cone.

With three steps the rectangle is $3\times3$ and
$K=(x^2,xy,y^2)$. Let $H_2$ be the image of $I$ in the
quadratic head space. Every coordinate functional is nonzero
on $H_2$. If its dimension were one, the diagonal image
would be a line with three nonzero coordinates; its
triangular invertible lift makes every reverse map strictly
lower triangular, and the second separating family excludes
it. Thus $\dim_DH_2\ge2$.
The images $xH_2+yH_2$ span both cubic coordinates. Otherwise
some $(r,s)\ne(0,0)$ would give, for every $(a,b,c)\in H_2$,
\[
 rb+sc=0,\qquad ra+sb=0.
\]
The two coefficient rows have a nonzero minor $r^2$ or
$s^2$, so their common kernel has dimension one, a
contradiction. There are consequently elements
$x^2y+\alpha x^2y^2$ and $xy^2+\beta x^2y^2$ in $I$.
Multiplication by $y$ of the first gives $x^2y^2$; subtracting
the tails gives both cubic monomials. Thus
$(x,y)K\subseteq I$ in this last case as well.

After subtraction of the independent strict-cone lines, the
cross image is a full-support subspace of its at most three step
coordinates. One step gives a prime line. Two steps give
either two prime lines or one full-support tied line.
For three steps the dimension is at least two. Dimension
three gives three primes. A plane containing an axis is
that prime plus a tied line on the other coordinates.
A plane containing no axis has equation
\[
 \alpha z_1+\beta z_2+\gamma z_3=0,
 \qquad\alpha\beta\gamma\ne0.
\]
Its three intersections with the coordinate planes are its
three two-coordinate directions, any two spanning it.
Step positions form an increasing partial injection in row
and column order. This proves the asserted complete list.
\end{proof}

A matrix spanning one of the nonprime two-coordinate directions
will be called a thin double.
Normalize the coefficient at its first, smaller row and column to
one.  The own tied direction $E_{21}+E_{32}$ is included in this
terminology.  All own radicals and cross images are now $D$-linear,
although a ring in \eqref{eq:match:derivative-corner} need not be.
Let $J$ be their sum.  It is the actual radical of $\Gamma$, with
$J^{q_J}=0$ for a fixed exponent $q_J$.

At arbitrary multiplicities the complete cross Hom is
$\Mat_{m\times n}(B_{YX})$.  If $b_1,\ldots,b_t$ is the basis just
constructed, every element is uniquely
\begin{equation}\label{eq:match:full-cross-rectangle}
 \sum_{a=1}^t C_a\otimes b_a,
 \qquad C_a\in\Mat_{m\times n}(D),
\end{equation}
with the $C_a$ independent.  The own rectangles are exactly
\eqref{eq:match:rectangular-own} or their explicitly listed scalar
forms.  All products are ordinary block-matrix products.

\subsection{Support restrictions obtained from actual subspaces}

Put $p<q$ if an element of $J$ has a nonzero coefficient from grade
$p$ to grade $q$.  This is a strict partial order.  Indeed each prime
or thin double is an order-preserving partial injection on the
ordered grade bases.  A prescribed composable coordinate path in
such matrices has exactly one surviving contribution in the
product, so it is nonzero.  This proves transitivity.  A support
cycle would similarly produce an actual radical product with a
nonzero own diagonal entry, which is impossible.  The own shifts
give the chain of grades within each coefficient object.  Write
$p\parallel q$ for incomparable grades; this means that both actual
coefficient directions are zero.

Write $\operatorname{Gr}_D(c,n)$ for the Grassmannian of
$c$-dimensional $D$-subspaces of $D^n$.

\begin{lemma}[Necessary head equations]\label{lem:match:head-markers}
Give coefficient object $X_i$ multiplicity $n_i$.  For each source
block choose a subspace of a sum of grade spaces, using at most one
grade of each coefficient object and pairwise incomparable grades
within that block.  Suppose different source blocks use disjoint
grades.  Then every actual isomorphism of the resulting frames
carries all these subspaces to their counterparts by the tuple of
residue heads $P_i\in\operatorname{GL}_{n_i}(D)$.
Consequently all triple grades are mutually comparable, and there
is no two- or three-cycle of incomparabilities in which each
coefficient object has distinct grades at its two incidences.
\end{lemma}
\begin{proof}
Let $f_a$ be an injective matrix presenting the subspace in source
block $a$, and write $H$ for an arbitrary full source isomorphism.
Read \eqref{eq:match:frame-square} on input block $a$ and its
support rows.  The cross terms from this input vanish by
incomparability; no other source block occupies those rows.  Hence
\begin{equation}\label{eq:match:marker-equation}
 \left(\bigoplus_iP_i\right)f_a=f'_aH_{aa}.
\end{equation}
The left side is injective, so $H_{aa}$ is invertible.  Thus the
assertion is a necessary consequence of every actual isomorphism,
including one that mixes the source summands.

If a grade of one triple were incomparable with a grade of another,
give both triples multiplicity $2n$.  Use a
$\operatorname{Gr}_D(2n,4n)$ cell on this pair and four independent
$\operatorname{Gr}_D(n,2n)$ cells on their other grades.  The
parameter dimension is
\[
 (4+1+1+1+1)dn^2=8dn^2,
\]
equal to the head-group dimension $d((2n)^2+(2n)^2)$.  The common
scalar stabilizer contradicts fixed-shape finiteness.  The own
chains were already ordered, so all triple grades form a total
order.

For an incomparability cycle of length $h=2$ or $3$, give every
coefficient object on it multiplicity $n$, and put a
$\operatorname{Gr}_D(n,2n)$ cell on each edge.  At the two incidences
of each object the grades are distinct, so the source supports are
disjoint.  Both parameter and group dimensions are $hdn^2$.
Equation~\eqref{eq:match:marker-equation} and the scalar stabilizer
again contradict fixed-shape finiteness.
\end{proof}

\begin{lemma}[The global double restriction]
\label{lem:match:global-double}
For every triple $A$,
\begin{equation}\label{eq:match:H4}
 \#\{a\text{ a grade of }A:
       \text{some grade of some double is incomparable with }a\}
 \leq1.
\end{equation}
\end{lemma}
\begin{proof}
Suppose distinct grades of $A$ have the two forbidden incidences.
First let the doubles be distinct, say $B,C$.  Take multiplicities
$A^{4n},B^{2n},C^{2n}$.  The following five independent cells have
disjoint grade supports:
\begin{center}
\begin{tabular}{lc}
\toprule
Cell&Dimension over $k$, divided by $dn^2$\\
\midrule
$\operatorname{Gr}_D(2n,4n)$ at the unused $A$ grade&4\\
$\operatorname{Gr}_D(3n,6n)$ at the first incomparable pair&9\\
$\operatorname{Gr}_D(3n,6n)$ at the second incomparable pair&9\\
$\operatorname{Gr}_D(n,2n)$ at the unused $B$ grade&1\\
$\operatorname{Gr}_D(n,2n)$ at the unused $C$ grade&1\\
\bottomrule
\end{tabular}
\end{center}
On each paired cell require that the projection to $D^{4n}$ be
injective and the projection to $D^{2n}$ be surjective.  These
conditions define a nonempty open set: take a $3n$-dimensional
subspace of $D^{4n}$ and the graph of a surjection from it to
$D^{2n}$.  They do not change its dimension.  The total parameter
dimension is $24dn^2$, equal to
$d((4n)^2+(2n)^2+(2n)^2)$.  Lemma~\ref{lem:match:head-markers} and
the scalar stabilizer exclude this case.

If the two incidences use the two different grades of a single
double, they are the forbidden two-cycle.  It remains to treat a
single double $B$ and the same grade $b$ used twice.  Order the
incomparable $A$ grades as $a_i<a_j$; let $a_k$ be the remaining
grade and $c$ the other grade of $B$.  Give $A$ multiplicity $4n$,
and give $B$ multiplicity $4n$ with a fixed vector-space
decomposition $D^{4n}=B^{(1)}\oplus B^{(2)}$, each summand of
dimension $2n$. Its full residue head is
\[
 P_B=\begin{pmatrix}U&V\\ W&Z\end{pmatrix}
       \in\operatorname{GL}_{4n}(D).
\]
Choose the following source blocks; $A_0,E_1,E_2$ are inclusion
matrices, $A_2,A_3$ are injective, and $B_1,C_1$ are surjective.
Write $\iota_1,\iota_2$ for the chosen summand inclusions.
\begin{center}
\begin{tabular}{cccl}
\toprule
Block&Source dimension&$A$ entries&$B$ entries\\
\midrule
1&$2n$&$a_k:A_0$&zero\\
2&$3n$&$a_i:A_2$&$b:\iota_1B_1$\\
3&$3n$&$a_j:A_3$&$b:\iota_2C_1$\\
4&$n$&zero&$c:\iota_1E_1$\\
5&$n$&zero&$c:\iota_2E_2$\\
\bottomrule
\end{tabular}
\end{center}
The two paired cells and the three marks again have dimensions
$(9,9,4,1,1)dn^2$.  The combined frame is monic: the first three
blocks have injective projections to distinct $A$ grades, and the
last two use complementary summands at $c$.

The only zero coefficients used below are
\[
 a_j\longrightarrow a_i=0,
 \qquad a_i\leftrightarrow b=0,
 \qquad a_j\leftrightarrow b=0.
\]
The three possible pairs of grades satisfy these conditions:
\begin{center}
\begin{tabular}{ccc}
\toprule
$(i,j)$&Repeated grade&Reason for the first zero coefficient\\
\midrule
$(1,2)$&either grade of $B$&the own lower-triangular flag\\
$(1,3)$&either grade of $B$&the own lower-triangular flag\\
$(2,3)$&either grade of $B$&the own lower-triangular flag\\
\bottomrule
\end{tabular}
\end{center}
Let $P_A\in\GL_{4n}(D)$ be the head at $A$, and use primes
for the matrices of the target frame. For an arbitrary isomorphism,
let $H=(H_{rs})$ be its entire
source matrix.  The indicated input columns and output rows of
the full equation give
\begin{align}
 0&=A'_2H_{23},& VC_1&=B'_1H_{23},\label{eq:match:repeat-zero}\\
 P_AA_2&=A'_2H_{22},& UB_1&=B'_1H_{22},\label{eq:match:repeat-pair1}\\
 P_AA_3&=A'_3H_{33},& ZC_1&=C'_1H_{33},\label{eq:match:repeat-pair2}\\
 P_AA_0&=A'_0H_{11}.&&\label{eq:match:repeat-mark}
\end{align}
The first equation uses source 3 at $a_i$; the second uses source 3
at the first projection of $b$.  Injectivity of $A'_2$ gives
$H_{23}=0$, and surjectivity of $C_1$ then gives $V=0$.  Since
$P_B$ is invertible, $U$ and $Z$ are invertible.  The lower block
$W$ remains: for example source 2 at the second projection of $b$
gives $WB_1=C'_1H_{32}$.  Other own tails and cross rectangles give
further equations, none of which change
\eqref{eq:match:repeat-pair1}--\eqref{eq:match:repeat-mark}.

Put $U_r=\im E_r$.  Reading sources 4 and 5 at $c$ gives the whole
subspace equality
\[
 P_B(U_1\oplus U_2)=U'_1\oplus U'_2.
\]
Because $V=0$, first projection gives $UU_1=U'_1$. Since $U$
is invertible, intersection with the second chosen summand gives
\[
 P_B(U_1\oplus U_2)\cap(0\oplus D^{2n})
       =P_B(0\oplus U_2)=0\oplus ZU_2
       =0\oplus U'_2.
\]
Thus $ZU_2=U'_2$. The retained block also satisfies
$WU_1\subseteq U'_2$.
Equations \eqref{eq:match:repeat-pair1} and
\eqref{eq:match:repeat-pair2} also make $H_{22},H_{33}$ invertible.
Thus every actual isomorphism implies an orbit relation for the
five independent cells under the diagonal tuple
\[
 (P_A,U,Z)\in
 \operatorname{GL}_{4n}(D)\times
 \operatorname{GL}_{2n}(D)\times
 \operatorname{GL}_{2n}(D).
\]
This group has dimension $24dn^2$ and the common scalar acts
trivially. This necessary orbit relation gives the same capacity
contradiction. The three cases exhaust any two
incidences, proving \eqref{eq:match:H4}.
\end{proof}

\subsection{Products and synchronized paths}

For coefficient objects $A,B$, write $J(A,B)$ for the radical
morphisms from $A$ to $B$: this is the entire cross image when
$A\ne B$, and the own radical when $A=B$.  A thin direction
$h\in J(A,B)$ is called long if, for at least one fixed coefficient
object $C$, it belongs to the linear product space
\begin{equation}\label{eq:match:fixed-middle}
 J(C,B)J(A,C)
 =\operatorname{span}_D\{gf:f\in J(A,C),\ g\in J(C,B)\}.
\end{equation}
It is short otherwise. The intermediate object $C$ is fixed in
each product space, and both factors are radical. A thin direction is
strong when it is the unique nonprime thin direction in its whole
coefficient space, and weak when it belongs to the three-direction
plane of Lemma~\ref{lem:match:saturation}.

\begin{lemma}[Pure products through a fixed object]
\label{lem:match:thin-products}
If a thin direction belongs to \eqref{eq:match:fixed-middle}, it is,
up to a nonzero scalar, a single product of two thin doubles.  Both
factor coefficient spaces have a unique thin direction, and both
coordinate paths survive.  Recursively, every long thin direction
is an actual product of strong short thin doubles, with two
surviving coordinate paths of equal length.
\end{lemma}
\begin{proof}
A coordinate of a thin double is nonprime: if its individual unit
were available, subtraction would make the other unit available as
well.  Expand both factors in prime/thin bases.  A term contributing
to a nonprime output coordinate cannot have a prime factor or only
one surviving path; either would produce the forbidden individual
unit.  Its factors are therefore thin doubles with both paths
surviving.

Their two middle support sets coincide.  If the first factor space
had three thin directions, replace the chosen direction by the one
retaining one participating coordinate and using the third
coordinate.  The second factor kills that third middle coordinate,
so the product has precisely the forbidden individual output
coordinate.  This is impossible.  Replacing the second factor in
the corresponding way proves that its space also has a unique thin
direction.

Let $F\in J(A,C)$ and $G\in J(C,B)$ span these two unique
directions. For the fixed $C$, all terms that contribute to any nonprime
coordinate are now proportional to the product of these two unique
directions.  The remaining terms lie on available prime lines.
The pure two-coordinate product cannot have one prime coordinate,
because subtracting that coordinate would isolate its nonprime
one.  It therefore has no prime-coordinate component.  The desired
thin double also has no such component, so equality modulo the
prime-coordinate space is the actual equality
\[
 h=cGF,\qquad c\in D^\times.
\]
Normalizing the first coordinate gives an actual two-factor product.

When a factor is long, apply this assertion to that factor and
replace it by two radical factors.  Both of its paths are
subdivided simultaneously.  Each replacement increases the number
of factors in the same nonzero radical product; $J^{q_J}=0$
prevents $q_J$ factors.  The process terminates at short factors.
Every factor space produced in this process has its unique thin
direction, so all terminal factors are strong.  The simultaneous
subdivisions keep the two paths equal in length.
\end{proof}

An occurrence means one labelled coordinate of one selected short
thin double.  Different selected pairs retain different occurrence
labels even when two endpoints happen to coincide.  Each occurrence
has exactly the one designated mate in its selected pair.  In
particular the unselected third direction of a plane supplies no
additional pairing equation.

\begin{lemma}[Reduced choice and synchronized replacement]
\label{lem:match:synchronous}
Choose a thin basis in each three-direction plane so that every
long direction is retained.  Such a choice exists.  Suppose an
occurrence $u\to w$ of a selected short thin double has
$u<v<w$.  Let its designated mate be $\overline u\to\overline w$.
Then the endpoint coefficient objects are distinct triples $A,B$,
the coefficient object containing $v$ differs from both, and the
selected pair is weak.  It is the only selected short pair from
$A$ to $B$.  If $u^*,w^*$ are the remaining third grades of these
triples, there are paths
\begin{equation}\label{eq:match:H3-paths}
 \begin{split}
 P&=(x_0=u,x_1,\ldots,x_m=w),\\
 P^*&=(y_0=u^*,y_1,\ldots,y_m=w^*)
 \end{split}
\end{equation}
such that for every $0\leq i<m$ the two occurrences
$x_i\to x_{i+1}$ and $y_i\to y_{i+1}$ are the designated mates of
one selected strong short pair.  Some $0<j<m$ has $x_j=v$.
\end{lemma}
\begin{proof}
First, without making any choices, take thin or prime matrices with
nonzero coefficients at $u\to v$ and $v\to w$.  Their product is
nonzero at $u\to w$, a nonprime coordinate.  The proof of
Lemma~\ref{lem:match:thin-products} makes both factors thin and
their whole factor spaces unique-direction spaces.  Their product
is a long thin direction.  It cannot be the direct short direction.
The endpoint space consequently has at least two different thin
directions, so it is the three-direction diagonal plane between
distinct triples.  The long direction uses $u\to w$ and the
remaining third coordinate $u^*\to w^*$; the direct mate uses the
other coordinate.  The middle object cannot be either endpoint,
since one factor space would then equal this three-direction
endpoint space and also have a unique thin direction.

The first two factors give two paths through the same middle
object, at grades $v$ and $v^*$.  Recursively factor every long
factor as in Lemma~\ref{lem:match:thin-products}.  Each subdivision
simultaneously replaces the two occurrences of one factor.  Thus
the two paths have equal length at every stage, their grades at
each time belong to the same coefficient object, and their steps
are designated mates of the same factor.  The original $v,v^*$
remain at a common internal time.  Radical nilpotence terminates
the process in strong short factors.  These factors occur in any
thin basis, since their coefficient spaces have only one thin
direction.  This proves the synchronized assertion independently
of the remaining basis choice.

To make that choice, suppose all three directions of a diagonal
plane were long.  Take the first short factors in their
factorizations.  Their source sets are $\{1,2\}$, $\{1,3\}$,
$\{2,3\}$.  Their target coefficient objects are distinct: a
unique-direction space cannot supply two different source sets.
At a shared source grade their two first targets cannot be
comparable.  If one preceded the other, the latter short
occurrence would skip that grade, and the result just proved
would force its coefficient space to have three directions,
contrary to uniqueness.  Equality would identify the target
objects.  The three shared sources therefore give an
incomparability cycle on the three target objects, with distinct
incidence grades at each.  Lemma~\ref{lem:match:head-markers}
excludes it.  At least one direction of every plane is short.
Omit a short direction and retain the other two; this retains all
long directions.  For a selected short occurrence that skips a
grade, the endpoint plane contains the constructed long
direction, so at most one of its two selected directions is short.
All the other assertions were proved by the preceding actual
products.
\end{proof}

\begin{lemma}[Bounds on paired occurrences]\label{lem:match:pair-budget}
Occurrences with a common source have distinct mate sources.
A double grade has at most one outgoing occurrence, and a triple
grade at most two.  At most two selected short pairs begin in a
triple.  All these assertions hold dually for targets and incoming
occurrences.
\end{lemma}
\begin{proof}
Suppose two selected short pairs used the same source set.  If their
target coefficient objects were equal, that source set would
determine the same thin direction by the local list, so the pairs
would not be distinct.  Let their targets be distinct objects
$B,C$.  Compare their targets at one common source grade.  If the
target in $B$ precedes the target in $C$, use the displayed actual
short double into $B$ as the first factor and a prime or thin basis
map with a nonzero coefficient from that grade of $B$ to the grade
of $C$ as the second. Their product is nonzero at the direct
nonprime output coordinate. A prime second factor or a single
surviving path would produce an available individual unit there.
Thus the second factor is thin and both paths survive.
The product has precisely
the original two source grades.  In the endpoint plane that source
set determines the direct selected direction, making it long, a
contradiction.  The reverse comparison gives the reverse
contradiction.  Equality would identify $B,C$.  Applying this
argument at each of the two source grades gives the forbidden
two-cycle of incomparabilities between $B$ and $C$.  Thus mate
sources are distinct.  There is only one possible other grade in
a double and only two in a triple, proving the degree bounds.

If three selected short pairs began at a triple $A$, their source
sets would be exactly $\{1,2\},\{1,3\},\{2,3\}$.  The following
cases exhaust their target coefficient objects.
\begin{center}
\begin{tabular}{@{}p{.45\linewidth}p{.49\linewidth}@{}}
\toprule
Target pattern&Obstruction proved below\\
\midrule
One pair is an own pair&two different exceptional grades in
 \eqref{eq:match:H4}\\
All three have the same external target&at most two directions
 in a thin basis\\
Exactly two have the same external target&an incomparability
 two-cycle\\
Three external targets, with a shared-source comparison&two
 retained long directions displace a short direction\\
Three external targets, without such a comparison&an
 incomparability three-cycle\\
\bottomrule
\end{tabular}
\end{center}

An own pair must be $a_1\to a_2$, $a_2\to a_3$.  Let $x$ be the
target of $a_1$ in the pair with source set $\{1,3\}$.  If
$a_2<x$, that short arrow skips $a_2$ in its source object; if
$x<a_2$, the own short arrow skips $x$ with equal endpoint
objects.  Both are forbidden by
Lemma~\ref{lem:match:synchronous}.  Hence $x\parallel a_2$.
The target $y$ of $a_2$ in the pair with source set $\{2,3\}$
likewise satisfies $y\parallel a_3$.  Their target objects cannot
be triples, since all triple grades are comparable, or singletons,
since they receive a pair.  They are doubles.
Equation~\eqref{eq:match:H4} excludes the two exceptional grades
$a_2,a_3$, whether these doubles or their grades are repeated.

For a source grade indexed by $i$, write $b_i,c_i,d_i$ for its
corresponding target grades in $B,C,D_0$, respectively.
If all three external targets coincide, the selected basis in that
coefficient space would contain three thin directions, whereas
Lemma~\ref{lem:match:saturation} allows at most two.  Suppose
exactly two targets coincide at $B$.  Its image is a three-direction
diagonal plane. Name their source sets $\{r,s\}$ and $\{r,t\}$,
where $\{r,s,t\}=\{1,2,3\}$;
the third pair has source set $\{s,t\}$ and targets $d_s,d_t$ in
another object $D_0$. These labels refer to the original grade indices.  If $b_s<d_s$, the short arrow to
$D_0$ skips $b_s$ and its actual product through $B$ forces the
factor space $A\to B$ to have a unique thin direction.  If
$d_s<b_s$, a selected short arrow to $B$ skips $d_s$, and
Lemma~\ref{lem:match:synchronous} allows only one selected short
pair from $A$ to $B$.  Both contradict the displayed two pairs.
Equality is impossible because $B\ne D_0$.  At the other grade,
the alternatives $b_t<d_t$ and $d_t<b_t$ give, respectively, the
same unique-factor contradiction and the same one-short-pair
contradiction.  Thus $b_s\parallel d_s$ and $b_t\parallel d_t$,
a forbidden two-cycle.

Suppose there are three different external targets and a comparison
at some common source.  Name the pairs
$\{r,s\}\to B$, $\{r,t\}\to C$, and
$\{s,t\}\to D_0$, with $b_r<c_r$.  The product through $B$
gives a long direction in $A\to C$ with source set exactly
$\{r,s\}$: both paths of the displayed first factor survive.
The endpoint image is the three-direction diagonal plane, while
its displayed selected short direction has source set
$\{r,t\}$.  Compare $c_s,d_s$.  If $c_s<d_s$, the product for
the short arrow into $D_0$ through $C$ would make the
three-direction space $A\to C$ a unique-direction factor space.
If $d_s<c_s$, take the displayed double into $D_0$ as first factor.
Its two surviving paths give another long direction in $A\to C$
with source set exactly $\{s,t\}$.  It differs from the already
obtained long direction $\{r,s\}$.  The reduced basis must retain
both, and therefore cannot retain the displayed short direction
$\{r,t\}$.  At grade $t$, $c_t<d_t$ forces uniqueness of the same
factor space, and $d_t<c_t$ produces that same second source set
$\{s,t\}$ and the same reduced-basis contradiction.  Equalities
would identify $C,D_0$.  Thus both corresponding target pairs are
incomparable, a forbidden two-cycle.

Finally, with three distinct external targets and no comparison at
any shared source, the three shared sources give the forbidden
three-cycle directly.  Each target object uses its two distinct
grades in its two incidences.  This proves the outgoing pair
budget.

For the incoming assertions reverse the support order and send
every occurrence $p\to q$ to $q\to p$, reversing the grade order
within each coefficient object. Write $R_\delta(a,b,c)$ for the
scalar case of \eqref{eq:match:rectangular-own}.
If $H$ reverses the three basis positions, then
\[
 H R_\delta(a,b,c)^t H
   =R_{-\delta}(a,b-\delta(a),c).
\]
Thus transposition with reversed basis orders keeps the complete
own-form list, with the derivation replaced by $-\delta$ in a
tied corner. It sends primes to primes and thin doubles to
thin doubles, and exchanges
$J(C,B)J(A,C)$ with the reversed fixed-middle product.  It
preserves strong directions, shortness, the reduced choice, the
nilpotence bound, and the two- and three-cycle prohibitions.
Equation~\eqref{eq:match:H4} is unchanged.  The outgoing proof
just given applies to these reversed combinatorial and product
data and gives the stated incoming bounds.
\end{proof}

The selected occurrences satisfy the following properties:
\begin{description}[leftmargin=2.8em,labelwidth=2.2em]
\item[H0.] All occurrences strictly increase in a finite poset;
the grades of each coefficient object form its ordered chain, and
all triple grades are mutually comparable.
\item[H1.] A pair is $p_1\to q_1$, $p_2\to q_2$ with
$p_1<p_2$, $q_1<q_2$, its sources in one object and its targets in
one object.  The labels and the single designated-mate relation
are retained.
\item[H2.] Each double grade has at most one incoming and one
outgoing occurrence; each triple grade has at most two of each.
At most two pairs begin at a triple and at most two end there.
Common sources have distinct mate sources, and common targets have
distinct mate targets.
\item[H3.] Every selected short occurrence that skips a comparable
grade satisfies the equal-length designated-mate replacement
\eqref{eq:match:H3-paths}.  Its endpoint objects are distinct
triples, its pair is weak, the middle object is different from
both endpoints, and it is their only selected short pair.
\item[H4.] The global restriction \eqref{eq:match:H4} holds across
all doubles together.
\end{description}

\subsection{Integral normalization}

\begin{lemma}[Conserved paired flows over every abelian group]
\label{lem:match:integral-flow}
Let $G_0$ be any abelian group.  Assign a weight in $G_0$ to every
selected short occurrence, give designated mates opposite weights,
and suppose the sum of incoming weights equals the sum of outgoing
weights at every grade.  Then every weight is zero.
\end{lemma}
\begin{proof}
At a double grade a nonzero incoming occurrence forces its
unique outgoing occurrence to exist and have the same weight,
and conversely. A singleton has no paired occurrence. Following
these unique continuations partitions the nonzero occurrences
into elementary paths whose endpoints are triple grades and
whose internal vertices are double grades. They terminate
because every occurrence strictly increases in a finite poset.
Each path has a single nonzero weight, and two paths cannot
share an internal double grade. Write $s(P),t(P),w(P)$ for the
source, target and common weight of an elementary path $P$.

Let $\mathcal T$ be the totally ordered set of all triple
grades. For $v\in\mathcal T$, let $I(v)$ and $O(v)$ be the
sums of the elementary-path weights ending and beginning at
$v$. Conservation gives $I(v)=O(v)$. Sum conservation over
all triple grades strictly earlier than $v$. Paths internal to
this initial segment cancel; the remaining ones either end at
$v$ or strictly cross it. Thus
\begin{equation}\label{eq:match:strict-cut}
 \sum_{P:\ s(P)<v<t(P)}w(P)=-I(v)=-O(v).
\end{equation}
This identity uses only addition and cancellation in $G_0$.

If an elementary path of length at least two strictly crosses
$v$, some internal double grade is incomparable with $v$.
Indeed, otherwise the path has consecutive grades $x<v<y$;
H3 would force $x,y$ to be triples, which is impossible for
an edge on a path whose internal vertices are doubles.
By the full H4, at most one grade in any one triple can be
crossed by any such long path. Consequently, if two grades
of a triple have nonzero outgoing totals, at least one of
them is crossed by a nonzero direct occurrence, by
\eqref{eq:match:strict-cut}.

Assume the flow nonzero. Fix once and for all the earliest
triple grade $c_*$ having a nonzero outgoing occurrence.
The fixed prefix property is
\begin{equation}\label{eq:match:fixed-zero-prefix}
 x\in\mathcal T, x<c_*\quad\Longrightarrow\quad
 \text{every outgoing occurrence at }x\text{ has weight zero}.
\end{equation}
No nonzero elementary path ends at $c_*$, since its source
would be an earlier triple grade. Thus $I(c_*)=0$. Conservation
and H2 force two outgoing weights $n,-n$ with $n\ne0$.
Their mates have different sources in the same triple, and
neither source precedes $c_*$. Hence this triple is
$C=(c_1<c_2<c_3)$ with $c_*=c_1$, and the mate sources are
$c_2,c_3$. The two pairs exhaust its outgoing pair budget.
Each of $c_2,c_3$ has exactly one outgoing occurrence, and
that occurrence has nonzero weight; the exhausted pair budget excludes
any further occurrence even with zero weight.

Some nonzero direct occurrence $\alpha:u\to w$ strictly
crosses $v=c_2$ or $c_3$. Apply the synchronized H3 replacement
\[
 x_0=u\to\cdots\to x_m=w,
 \qquad y_0\to\cdots\to y_m,
 \qquad x_h=v\quad(0<h<m).
\]
The main path at $v$ must use its unique outgoing occurrence.
Its designated mate starts at $c_1$; synchronization gives
$y_h=c_*$. Therefore $y_0<c_*$. The first companion edge
has weight zero by \eqref{eq:match:fixed-zero-prefix}, and
its designated mate, the first main edge, also has weight zero.
The two source grades of the nonzero direct weak pair are
both at least $c_*$. H3 identifies $y_0$ with their remaining
third source grade. We have obtained a triple
$B=(b_1<b_2<b_3)$ with
\begin{equation}\label{eq:match:descending-configuration}
 \begin{gathered}
 b_1<c_*\le b_2<b_3,\\
 \text{a zero strong pair starts at }\{b_1,b_i\},
       \quad i\in\{2,3\},\\
 \text{a nonzero weak pair starts at }\{b_2,b_3\}.
 \end{gathered}
\end{equation}
Call this a witness. Its two pairs are distinct and exhaust
the outgoing pair budget.

Choose a witness whose first grade $b_1$ is earliest in
$\mathcal T$. Let $j$ be the other element of $\{2,3\}$.
Both $b_2,b_3$ have nonzero outgoing totals: each has one
nonzero weak contribution and at most one zero strong
contribution. Thus a nonzero direct occurrence crosses one
of these two grades. It cannot cross $b_j$, whose only
outgoing occurrence is weak, since H3 requires a strong
outgoing edge in its replacement path. It crosses $b_i$.
The replacement there uses the witness's strong occurrence,
whose mate starts at $b_1$. Its synchronized companion
therefore starts at a triple grade $a_*<b_1<c_*$. By the
same fixed prefix \eqref{eq:match:fixed-zero-prefix}, the
first companion edge and its first main mate have weight
zero. The two sources of the new nonzero direct pair are
still at least $c_*$. H3 supplies their third source $a_*$,
so they form another witness with first grade earlier than
$b_1$, a contradiction.

Every weight is therefore zero.
\end{proof}

Let $\mathcal P$ be the finite set of all grades, and let $\mathcal Q$
be the set of selected short pairs.  Define the integer map
\begin{equation}\label{eq:match:integer-map}
 M:\mathbb Z^{\mathcal P}\longrightarrow\mathbb Z^{\mathcal Q},
 \qquad
 M_{j\bullet}=e_{p_1}-e_{q_1}-e_{p_2}+e_{q_2}
\end{equation}
for the pair $j=(p_1\to q_1,p_2\to q_2)$, where $e_p$ is the
standard row vector indexed by grade $p$. In particular an own
short pair has the row $(1,-2,1)$ on its triple.

\begin{corollary}\label{cor:match:integer-right-inverse}
The map $M$ is surjective over $\mathbb Z$.  It has an integer right
inverse $B$, with $MB=I_{\mathcal Q}$.
\end{corollary}
\begin{proof}
Take the abelian group $G_0=\coker M$.  Let $z_j$ be the
image of its $j$th standard generator.  Give the first occurrence
of pair $j$ weight $z_j$ and the second weight $-z_j$.  The equation
that the quotient map kills each column of $M$ says that, at every
grade $v$, the sum of outgoing occurrence weights minus the sum of
incoming occurrence weights is
\[
 \sum_j M_{jv}z_j=0.
\]
For an own pair, the middle grade contributes $-2z_j$, as in its row
$(1,-2,1)$.  Lemma~\ref{lem:match:integral-flow}
gives $z_j=0$ for every $j$, so the cokernel is zero.  For each
standard basis vector of the free target choose an integral
preimage and make it a column of $B$.
\end{proof}

Write selected short double $j$ as
\[
 E_{q_1p_1}+\lambda_jE_{q_2p_2},\qquad\lambda_j\in D^\times.
\]
Under the active diagonal change of grade coordinates
$T=\operatorname{diag}(x_v)$, followed by normalization of its
first coefficient, its second coefficient becomes
\[
 \lambda'_j=\lambda_j\prod_vx_v^{M_{jv}}.
\]
Choose
\begin{equation}\label{eq:match:Laurent-normalization}
 x_v=\prod_{j\in\mathcal Q}\lambda_j^{-B_{vj}}.
\end{equation}
Then every $\lambda'_j$ is one.  These are Laurent monomials with
integral exponents. Every retained long
thin direction is an actual product of normalized strong short
ones by Lemma~\ref{lem:match:thin-products}. For such a product
with two surviving coordinate paths, its integer row is the sum of the rows of its factors:
every intermediate grade occurs once with each sign and cancels.
Thus long directions add no independent integral constraint.
Each surviving coordinate path is a product of ones, so its two
normalized coefficients are also one.  The omitted third direction of a
plane is a constant linear combination and can have coefficient
$-1$.

An own tied direction $N=E_{21}+E_{32}$ may be long.  Its equality
of adjacent coefficients then follows from its actual short
factorization, without adding its row to $M$.  In every tied
corner the change therefore satisfies
\[
 x_2/x_1=x_3/x_2=r\in D^\times.
\]
It sends \eqref{eq:match:derivative-corner} to the same form with
$\delta'=r\delta$.  This remains a $k$-derivation even when
$\delta(r)\ne0$. Ordinary conjugation of the represented action
replaces the functor, using the diagonal block $T_X$ on $V(X)$, by
\[
 V^T(f)=T_YV(f)T_X^{-1},\qquad u\longmapsto T_Xu.
\]
All original pairs $(s,f)$ and their compositions are unchanged.
This is an equivalence preserving the entire ordinary endomorphism
ring.

After this coordinate change the selected radical basis matrices
and primitive identity matrices have entries in the prime field.
The matrices are linearly independent over $D$, so some coordinate
minor is nonzero in the actual characteristic.  Every product is
again a prime-field matrix.  Solving for its unique basis
coefficients with that minor shows that the multiplication
coefficients also belong to the prime field.

\subsection{The constant matrix category and its common nilpotent ideal}

Let $\mathcal I$ index the tied length-three corners, including
those with $\delta_i=0$.  Enlarge each such own action to
\begin{equation}\label{eq:match:widened-corner}
 \widehat R_i=
 \{aI_3+uE_{21}+vE_{32}+wE_{31}:a,u,v,w\in D\},
\end{equation}
and keep every other own action and every entire cross image.
Denote the resulting matrix algebra by $\widehat\Gamma$.
The added adjacent operations on a cross image move each
coefficient strictly down or left.  Strict saturation therefore
keeps every such product inside the original cross image.
In a tied corner, direct multiplication gives
\begin{align}
 &(aI+uE_{21}+vE_{32}+wE_{31})(bN+cE_{31})
       =abN+(ac+vb)E_{31},\label{eq:match:conductor-left}\\
 &(bN+cE_{31})(aI+uE_{21}+vE_{32}+wE_{31})
       =abN+(ac+bu)E_{31}.\label{eq:match:conductor-right}
\end{align}
Products of cross maps returning to an own corner already belonged
to the original radical. These facts show that $\widehat\Gamma$
is a subalgebra of the matrix algebra and that $J$ is its
two-sided ideal.
Its multiplication and exponent $q_J$ are unchanged.

For $i\in\mathcal I$, define the global map, zero on all other
primitive blocks, by
\begin{equation}\label{eq:match:dual-number-map}
 q_i:\widehat\Gamma\longrightarrow D[\varepsilon]/(\varepsilon^2),
 \qquad
 q_i(aI+uE_{21}+vE_{32}+wE_{31})=a+(v-u)\varepsilon.
\end{equation}
It is a unital algebra map. For factors with coordinates
$(a,u,v,w)$ and $(x,u',v',w')$, the difference coefficient of
their product is $(v-u)x+a(v'-u')$; cross return
products have tied adjacent coefficients and map to zero.
Replacing the coordinates by multiplicity matrices
$A,U,V,X,U',V'$ gives, with the order of factors retained,
\[
 (V-U)X+A(V'-U').
\]
Write $q_i=\pi_i+\beta_i\varepsilon$.  Thus $\pi_i$ is the
primitive residue map and $\beta_i$ is a derivation into the
one-dimensional bimodule on which both actions are $\pi_i$.

Together with the residue maps at the unchanged corners, these
maps give
\begin{equation}\label{eq:match:common-ideal}
 \widehat\Gamma/J\cong
 \prod_{i\in\mathcal I}D[\varepsilon]/(\varepsilon^2)
 \times\prod_{i\notin\mathcal I}D.
\end{equation}
The second product runs over the other live corners.
In particular $(J(\widehat\Gamma))^2\subseteq J$ and
$J(\widehat\Gamma)^{2q_J}=0$.  The old radical $J$ is a common
nilpotent ideal; it is generally smaller than
$J(\widehat\Gamma)$. The original effective algebra is
the simultaneous pullback
\begin{equation}\label{eq:match:pullback}
 \Gamma=
 \{f\in\widehat\Gamma:
   \beta_i(f)+\delta_i(\pi_i(f))=0
                      \text{ for all }i\in\mathcal I\}.
\end{equation}
This follows from $v-u=-\delta_i(a)$ in each tied own corner.
It holds entry by entry in every amplified rectangular Hom,
and imposes no relation between distinct cross images.

Choose an algebraic closure $k_0$ of the prime field inside
$k$.  It exists because $k$ is separably closed.  The
normalized radical matrices, the primitive identities, and the
new $E_{32}$ matrices have prime-field entries.  Their
multiplication, proved above to remain inside their span, has
prime-field coefficients by the nonzero-minor argument.
They therefore define a finite-dimensional split basic
$k_0$-algebra $\widehat\Gamma_0$ whose scalar extension to $D$ is
$\widehat\Gamma$.  The grade space and its actual matrix action
give a finite left $\widehat\Gamma_0$-module $F_0$ with
$F_0\otimes_{k_0}D=V(G)$ after the coordinate change.  The maps
$\pi_i,\beta_i,q_i$ have the same $k_0$-models.  For example the
original tied radical has the constant basis $N,E_{31}$ and the
widening adds $E_{32}$. All $\delta_i$ vanish on
$k$, and in particular on $k_0$.

\begin{proposition}[Equivalence with the complete connection category]
\label{prop:match:connections}
There are finite constant data $B_0,M_0,\beta$ over the
algebraically closed field $k_0$, central bimodule elements
$\omega_i\in M_0$, and $k$-derivations $\delta_i$ of $D$
such that the entire effective raw-frame category is equivalent
to the twisted connection category for
\begin{equation}\label{eq:match:twisted-derivation}
 \theta=\beta_D+\sum_{i\in\mathcal I}\omega_i\delta_i.
\end{equation}
The equivalence preserves every rectangular Hom and each whole
ordinary endomorphism ring.
\end{proposition}
\begin{proof}
Set
\[
 B_0=\widehat\Gamma_0\times k_0,
 \qquad M_0=F_0\oplus\bigoplus_{i\in\mathcal I}k_0\omega_i.
\]
The last factor of $B_0$ is the source vertex. Extend $\pi_i$ and
$\beta_i$ to $B_0$ by zero on this factor. On $F_0$ the target
algebra acts on the left and the source field on the right; the
other two actions vanish.  On $k_0\omega_i$ both actions are via
$\pi_i$, and the source vertex acts by zero.  Consequently
$b\omega_i=\omega_i b=\pi_i(b)\omega_i$ for every $b\in B_0$:
these are central elements of the bimodule.  Define the constant
derivation by
\[
 \beta(b)=\sum_i\beta_i(b)\omega_i.
\]
The Leibniz identity follows from the dual-number maps.  Extend
these data to $D$.  Coefficientwise $\delta_i$ in the constant
basis is a derivation; multiplication by $\omega_i$ extracts
$\pi_i$, so its contribution is
$\delta_i(\pi_i(b))\omega_i$.  This proves that
\eqref{eq:match:twisted-derivation} is a derivation.

Use finite right projectives as in Section~\ref{sec:connections}.
Each primitive idempotent of $B_0$ is killed by $\theta$.  A
standard underlying projective therefore has precisely source
dimension $c$ and target multiplicities $n_i$.
Put $F=F_0\otimes_{k_0}D$ and
$P_{\rm tar}=\bigoplus_i(e_i\widehat\Gamma)^{n_i}$, where $e_i$
is the primitive idempotent corresponding to $X_i$. Define
\[
 \mathcal V(P_{\rm tar})
   =P_{\rm tar}\otimes_{\widehat\Gamma}F,\qquad
 \mathcal V(f)=f\otimes1_F.
\]
The total projective is $P_{\rm tar}\oplus D^c$ over
$\widehat\Gamma\times D$. Tensor evaluation identifies
$\mathcal V(P_{\rm tar})$ with the sum of its target grade spaces.
Its arbitrary
connection matrix has exactly the variables
\[
 u:D^c\longrightarrow\mathcal V(P_{\rm tar}),
 \qquad T_i\in\Mat_{n_i}(D)\quad(i\in\mathcal I).
\]
Indeed the $F_0$ component is supported from the source vertex to
the target value, and each $\omega_i$ component is supported at
the residue of its one target vertex.  There are no other
components of $M_0$.  The complete underlying rectangular map is
a pair $(f,s)$ with $f$ any map over $\widehat\Gamma$ and $s$ any
source matrix. Its horizontal equations, obtained from
\eqref{conn:horizontal}, are
\begin{align}
 \mathcal V(f)u&=u's,\label{eq:match:connection-fibre}\\
 \beta_i(f)+\delta_i(\pi_i(f))
   +\pi_i(f)T_i-T'_i\pi_i(f)&=0
            \qquad(i\in\mathcal I).\label{eq:match:connection-head}
\end{align}
Thus the zero slice $T_i=0$ has precisely the original full Hom
condition \eqref{eq:match:pullback} and the original frame square.

It remains to put every object and every rectangular map on this
slice.  In tied corner $i$ put $a_i=E_{32}$.  These actual elements
of $\widehat\Gamma$ satisfy $a_ia_j=0$ for all $i,j$, and
$q_j(a_i)=\delta_{ij}\varepsilon$, where $\delta_{ij}$ is the
Kronecker delta. For $T=(T_i)_{i\in\mathcal I}$, regard $T_i a_i$
as the corresponding diagonal multiplicity block and set
\[
 n(T)=\sum_iT_i a_i,\qquad g_T=1-n(T),\qquad
 g_T^{-1}=1+n(T).
\]
The equality $n(T)^2=0$ holds for arbitrary multiplicity matrices $T_i$.
One has
\[
 \pi_i(g_T)=I_{n_i},
 \qquad \beta_i(g_T)=-T_i,
 \qquad \delta_i(\pi_i(g_T))=0.
\]
Equations \eqref{eq:match:connection-fibre} and
\eqref{eq:match:connection-head} therefore make $(g_T,1)$ an
actual connection isomorphism
\begin{equation}\label{eq:match:zero-slice-gauge}
 (u,T)\longrightarrow(\mathcal V(g_T)u,0).
\end{equation}

For any rectangular horizontal $f:(u,T)\to(u',T')$ put
$f_0=g_{T'}fg_T^{-1}$. Writing $n=n(T)$, $n'=n(T')$ gives
\begin{equation}\label{eq:match:full-gauge-rectangle}
 f_0=(1-n')f(1+n)=f+fn-n'f-n'fn.
\end{equation}
The last term is retained for arbitrary rectangles; $n^2=(n')^2=0$
does not make $n'fn$ zero. Applying the algebra map $q_i$
entrywise gives
\begin{align*}
 q_i(f_0)
 &=\pi_i(f)+
   [\beta_i(f)+\pi_i(f)T_i-T'_i\pi_i(f)]\varepsilon\\
 &=\pi_i(f)-\delta_i(\pi_i(f))\varepsilon.
\end{align*}
Thus $f_0$ is exactly an original pullback morphism.  The fibre
equation becomes
\[
 \mathcal V(f_0)\mathcal V(g_T)u=\mathcal V(g_{T'})u's.
\]
Conversely conjugation by $g_{T'}^{-1}$ and $g_T$ carries every
original rectangular morphism to a unique horizontal one, by the
same displayed equality in reverse.  The source matrix is
unchanged.  In a composition the middle $g$ and $g^{-1}$ cancel,
so these bijections respect the ordinary multiplication of
endomorphisms.

Finally each primitive corner of $\widehat\Gamma$ is local by
\eqref{eq:match:common-ideal}, and its primitive idempotents,
together with the source idempotent, form a complete set.  Every
finite right projective is isomorphic to a sum of these standard
ones.  Their idempotents are $\theta$-constant.  The connection
category and the original frame category both contain the actual
splittings of all horizontal idempotents.  The equivalence on
standard projective shapes just proved therefore includes all
finite projectives and all their connection summands.  In
particular it is full and essentially surjective on the entire
categories, and
\[
 \End_{\rm conn}(u,T)\cong
 \End_{\rm frame}(\mathcal V(g_T)u)
\]
as endomorphism rings.

Perform the same construction over $k_0$, with coefficient
derivations absent. The constant zero-loop algebra is
\[
 \Gamma_0=\{b\in\widehat\Gamma_0:
                 \beta_i(b)=0\text{ for every }i\}.
\]
It has the same complete primitive identities and the constant
radical basis already constructed. The source-free coefficient
category is $\proj\Gamma_0$, with fibre functor
$P\mapsto P\otimes_{\Gamma_0}F_0$. Its entire raw-map category
is the zero-loop slice, and the same gauges $1-\sum_iT_ia_i$
identify it with $\Conn(B_0,M_0,\beta)$. Each source dimension
and each lower primitive multiplicity is unchanged. Thus this
specific constant category satisfies the first-family property
of Lemma~\ref{conn:raw-first-family}.
\end{proof}

\begin{theorem}[The matched case]\label{thm:matched}
Assume the hypotheses of Theorem~\ref{thm:subspaces}, and suppose
that every live indecomposable $X\in\mathcal C$ has
\[
 \End_{\mathcal C}(X)/J(\End_{\mathcal C}(X))\cong_k D.
\]
Then both $\mathcal S(\mathcal C,V)$ and
$\mathcal F(\mathcal C,V)$ have finite representation type.  Every indecomposable raw
frame other than an old zero-fibre pure target has residue field
exactly $D$ as a $k$-field.  The zero-fibre pure targets retain
their original residue fields.  In particular, if every original
lower indecomposable, including every zero-fibre one, has residue
$D$, then every indecomposable in the entire resulting category
has residue $D$.
\end{theorem}
\begin{proof}
The hypothesis $\NF$ supplies all capacity arguments above.
If every fibre is zero, every object is a direct sum of old pure
targets and pure sources, and the assertion follows. Otherwise
split the zero-fibre pure targets and take the complete faithful
action quotient. Its full nilpotent comparison preserves $\NF$,
all ordinary isomorphism classes, and all primitive residues.
The own forms, the full cross images, the support restrictions,
and the integer normalization construct the constant data of
Proposition~\ref{prop:match:connections}.

The equivalence in that proposition preserves projective shapes,
so the complete twisted connection category satisfies $\NF$.
Its constant zero-loop category is the raw-map category of the
finite coefficient category described at the end of that proof.
Lemma~\ref{conn:raw-first-family} supplies its fixed-shape
first-family property. The hypotheses of
Theorem~\ref{thm:twisted-connections} are therefore all satisfied:
the constant field is algebraically closed, the constant data
are finite dimensional, the coefficient derivations are
$k$-linear on the finite purely inseparable extension $D$,
and all projectives and all horizontal maps are retained.
That theorem proves finite type and residue field exactly $D$
for every indecomposable in the effective live raw category.

The full nilpotent comparison returns the same isomorphism
classes and primitive residues to the original live category.
The pure source $(D,0,0)$ has endomorphism ring $D$. The
finitely many old zero-fibre pure targets retain their complete
original endomorphism rings and their original residues.
Adding those objects gives every raw frame by the actual
splittings above. Restricting to monic frames proves the
subspace assertion and the last statement on residue fields.
\end{proof}

% Source: parts/05_mixed.tex
\section{The mixed cases}\label{sec:mixed}

We retain the notation of Section~\ref{sec:subspaces} and assume
$\NF$: there are finitely many ordinary raw-frame isomorphism classes
at every source dimension and lower multiplicity vector.  All
intermediate finiteness assertions below concern these actual shapes.
Initially separate the zero-fibre coefficient objects and take the
whole action quotient.  Its kernel lies in the radical of the fixed
finite coefficient category, so a single power kills all its
rectangular multiplicity matrices.  The comparison on raw frames is
full, and units and idempotents lift by
Lemma~\ref{lem:nilpotent-comparison}.  We restore these kernels and
pure objects when returning to the original category.

A live coefficient object is \emph{matched} if its division residue is
$D$.  Let $\mathcal B$ be their full additive category.  Initially every
primitive of $\mathcal B$ has residue exactly $D$ as a $k$-field.  We use
the own actions of Lemma~\ref{lem:match:own}; in particular, a matched
fibre has at most three $D$-grades, with a common residue scalar on the
diagonal and an actual regular nilpotent radical operator.

\subsection{A terminal result for division own actions}

The first terminal case concerns entire division own actions.

\begin{proposition}[The Schurian terminal case]
\label{prop:mix:schurian}
Assume $k$ is infinite. Let $\mathcal E$ be a finite $O$-linear coefficient category, let
$S/k$ be a finite field extension, and let
$W:\mathcal E\to\modu S$ be $O$-linear, with the central action
factoring through $k$.  Suppose there are finitely many
isomorphism classes of subspaces at each fixed shape.  After splitting
the zero-fibre types, suppose every primitive corner of the whole
effective action algebra is a division ring.  Then
$\mathcal S(\mathcal E,W)$ and $\mathcal F(\mathcal E,W)$ are finite.
\end{proposition}
\begin{proof}
Choose a basic generator $G=\bigoplus_{i=1}^tG_i$ of the active
category and put
\[
 E_0=\End_{\mathcal E}(G),\qquad
 I=\ker(E_0\longrightarrow\End_S W(G)),\qquad
 \Lambda=E_0/I,\qquad V=W(G).
\]
In each active local corner the kernel is proper, and therefore
radical.  All off-diagonal entries between different primitive types
are radical as well.  Thus $I\subseteq J(E_0)$, and $I^r=0$ for a
fixed $r$.  This same exponent kills its rectangular multiplicity
matrices.  The quotient on raw frames is full, since the frame square
depends only on the action on $W$.  Its whole endomorphism kernel is
nilpotent; units and idempotents lift, and different primitive types
do not become isomorphic.  We may work with $\Lambda$, recomputing
all dimensions in this effective algebra.  By assumption its entire
primitive corners are division rings.

Set
\begin{equation}\label{eq:mix:peak-ring}
 A=\Lambda^{\op},\qquad N=\Hom_S(V,S),\qquad
 \Gamma=\begin{pmatrix}A&N\\0&S\end{pmatrix},
 \qquad a^{\op}\phi=\phi\circ a.
\end{equation}
The left $A$-module $N$ is faithful.  Indeed, for $a\ne0$ choose
$v$ with $av\ne0$, and then an $S$-functional $\phi$ with
$\phi(av)\ne0$.  Each primitive component $e_iN$ is nonzero.
Let $e_*$ denote the last idempotent of $\Gamma$.  If a nonzero
element of a right ideal has nonzero $A$-component $a$, multiplication
by a suitable off-diagonal element produces a nonzero element of
$\Gamma e_*$.  An element with zero $A$-component already belongs
to $\Gamma e_*$.  Hence this last column is an essential right
ideal.  As a right module it is a finite direct sum of copies of the
simple projective $e_*\Gamma=S$.  Consequently
\[
 \soc(\Gamma_\Gamma)=\Gamma e_*.
\]
Thus $\Gamma$ is right peak.  Its primitive own corners are division
rings, so it is Schurian; its semisimple quotient has one division
factor for each primitive type, so it is basic.  It is Artinian and
PI because it is finite-dimensional over the central field
$k$.  These verifications apply over the possibly imperfect
field $k$.

For lower multiplicities $n=(n_i)$ and source dimension $m$, the
raw-frame space is the affine $k$-space
\[
 \mathcal X(n,m)=
 \Hom_S\left(S^m,W\left(\bigoplus_iG_i^{n_i}\right)\right).
\]
Source-kernel splitting shows that the fixed-shape hypothesis gives
finitely many rational orbits in this space.  The acting group is the
entire effective automorphism group times $\operatorname{GL}_m(S)$.
It is open in the corresponding endomorphism spaces.  Simultaneous
$k^\times$-scalars act trivially.  Lemma~\ref{lem:orbit-dimension} therefore gives, for every
nonzero nonnegative integral shape,
\begin{equation}\label{eq:mix:dimension-form}
 \dim_k\End_{\mathrm{eff}}\left(\bigoplus_iG_i^{n_i}\right)
 +m^2\dim_k S
 -m\sum_i n_i\dim_k W(G_i)\geq1.
\end{equation}
Equivalently, finitely many orbit
closures cover the dense affine $k$-points, so one orbit map is
dominant; its fibres contain the common scalar group.

Write
\[
 F_i=e_iAe_i,\quad f_i=\dim_k F_i,\quad
 f_*=\dim_k S,\quad
 d_{ij}=\dim_{F_j}(e_iAe_j),\quad
 d_{i*}=\dim_S(e_iN).
\]
The dimensions are right dimensions, so
$d_{ij}f_j=\dim_k(e_iAe_j)$ and
$d_{i*}f_*=\dim_k W(G_i)$.  If $d'_{ij}$ and
$d'_{i*}$ denote the corresponding left $F_i$-dimensions,
then the required symmetrizing equalities are
\[
 d_{ij}f_j=f_i d'_{ij},\qquad d_{i*}f_*=f_i d'_{i*}.
\]
The sum of all ordered block dimensions is unchanged by
passing to $A=\Lambda^{\op}$.  Thus the form in
\eqref{eq:mix:dimension-form} is exactly
\begin{equation}\label{eq:mix:KS-form}
 q(n,m)=\sum_i f_i n_i^2+f_*m^2
       +\sum_{i\ne j}d_{ij}f_j n_i n_j
       -\sum_i d_{i*}f_*n_i m.
\end{equation}
The positive cross sum is over \emph{all ordered pairs} $i\ne j$.
Formula~\eqref{eq:mix:dimension-form}
says that \eqref{eq:mix:KS-form} is weakly positive.  The implication
$(e)\Rightarrow(a)$ of Klemp--Simson's Theorem~A
\cite{KlempSimson1990}, for basic Artinian Schurian right-peak
PI-rings, gives finite socle-projective type for $\Gamma$.  Its
hypotheses are the ring properties verified above.

We give the full return to the frame category.  For an effective
coefficient object $X$, put
\[
 P_X=\Hom(X,G),\qquad p\cdot a^{\op}=a\circ p.
\]
This is a finite right projective $A$-module, and evaluation gives
the natural isomorphism
\begin{equation}\label{eq:mix:dual-evaluation}
 P_X\otimes_A N\xrightarrow{\ \sim\ }\Hom_S(W(X),S),
 \qquad p\otimes\phi\longmapsto\phi\circ W(p).
\end{equation}
It is an isomorphism on $G$, hence on finite sums and actual
summands.  A raw frame $u:U\to W(X)$ dualizes to the right
$\Gamma$-module
\[
 (P_X,U^*,u^*:P_X\otimes_A N\longrightarrow U^*).
\]
These are exactly the prinjective modules, meaning those whose
$A$-component is projective.  Every ordinary square is dualized to
the complete module square.  Thus this is an anti-equivalence, and
the ordinary endomorphism ring is replaced only by its opposite.

Let $(P,Y,g)$ be any prinjective module, and form the adjoint and
its image
\[
 \overline g:P\longrightarrow\Hom_S(N,Y),\qquad
 Z=\im\overline g.
\]
The module $(Z,Y,\mathrm{ev})$ is socle-projective: its adjoint is
injective, so a nonzero submodule with zero peak component cannot
exist.  Let $c:Q\twoheadrightarrow Z$ be a projective cover.
The epimorphism $P\twoheadrightarrow Z$ lifts to $l:P\to Q$.
Since $\im l+\ker c=Q$ and $\ker c$ is superfluous, $l$ is
surjective.  Projectivity of $Q$ splits it, and gives the actual
decomposition
\begin{equation}\label{eq:mix:prinjective-splitting}
 (P,Y,g)\cong
 (Q,Y,\mathrm{ev}\circ(c\otimes1))\oplus(P_0,0,0).
\end{equation}
The first summand is determined, up to isomorphism, by
$(Z,Y,\mathrm{ev})$, because projective covers are unique and
respect direct sums.  A finite socle-projective generator therefore
gives a finite prinjective generator after adjoining the finitely
many pure top projectives $(P_0,0,0)$.

The adjustment to the image is full on all rectangular morphisms.
Indeed a map of the image triples lifts through $P'\twoheadrightarrow
Z'$ by projectivity of $P$, and its peak component is unchanged.
Its kernel consists exactly of maps $(a,0)$ satisfying
$\overline g'a=0$.  Such a map factors through $(P,0,0)$ by
$(1_P,0)$ followed by $(a,0)$; the converse follows from the
triple equation.  On the subcategory without pure top summands this
finite pure-object ideal is uniformly nilpotent by
Lemma~\ref{lem:finite-object-ideal}.  Equivalently, on minimal covers
$a(P)\subseteq P'J(A)$, and any product of $q$ such maps is zero when
$J(A)^q=0$.  Thus the comparison lifts actual decompositions and
retains the ordinary morphisms in its kernel.  The pure peak
$(0,S,0)$ corresponds instead to the pure source of raw frames.
Lifting through the original whole action quotient and restoring the
finite zero-fibre pure targets proves both assertions.
\end{proof}

\subsection{Unmatched fields and independent mixed rectangles}

\begin{lemma}\label{lem:mix:unmatched}
For each unmatched live coefficient object its entire effective
own ring is a field $L$, its fibre is $F=LD$, and precisely one of
the following occurs:
\[
 \begin{array}{c|c|c|c}
 &\text{characteristic}&\text{field relation}&\text{fibre and own ring}\\
 \hline
 \mathrm{UP}&p=2\text{ or }3&D\subset F, [F:D]=p&F_D, F\\
 \mathrm{DOWN}&p=2\text{ or }3&L\subset D, [D:L]=p&D_D, L.
 \end{array}
\]
In every characteristic other than $2$ and $3$ all live objects
are matched.
\end{lemma}
\begin{proof}
With the notation of Lemma~\ref{lem:match:capacity}, put
$v=[F:L][F:D]$.  Since $L\ne D$, $v\geq2$.  The repeated-grade
inequality $tv<4$ forces $t=1$.  The own radical kills the unique
simple bimodule, and faithfulness makes that radical zero.  Thus
the whole own ring is $L$ and the fibre is $F$.  The integer $v$
is a power of the characteristic and satisfies $1<v<4$, so it is
$2$ or $3$.  The two degrees $[F:L]$ and $[F:D]$ are powers of the same
positive characteristic $p$ of the original residue field $k$.
Their prime product therefore makes one of them one.  Accordingly
$F=L$ or $F=D$, giving the displayed alternatives.  In characteristic
zero finite purely inseparable extensions are trivial.  In particular
quadratic and cubic unmatched objects cannot occur together in this
one problem; the characteristic is common to every primitive.
\end{proof}

\begin{lemma}[All mixed rectangles]\label{lem:mix:rectangles}
Let $U$ be unmatched and $B$ matched, with fibre $D^r$ in its
ordered radical basis, $1\leq r\leq3$.  The whole image of
$\Hom(U,B)$ is a terminal sequence of rows, each of which is the
entire $D$-linear space from $V(U)$ to $D$, independently of all
other rows.  The whole image of $\Hom(B,U)$ is an initial sequence
of columns, each the entire space from $D$ to $V(U)$,
independently of all other columns.  Empty sequences are allowed.
The assertions hold as full rectangles at all multiplicities.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:match:own}, the actual own action of $B$
contains $N_r=\sum E_{i+1,i}$ and has actual lifts of every
$a\in D$ whose only additional entries are strictly lower
triangular.  This includes the derivation form
\eqref{eq:match:derivative-corner}.

In the UP case choose a nonzero $D$-functional $\tau:F\to D$.
The pairing $(x,y)\mapsto\tau(xy)$ is nondegenerate: for
$x\ne0$, choose $z$ with $\tau(z)\ne0$ and take $y=x^{-1}z$.
Thus $\Hom_D(F,D)$ is a one-dimensional right $F$-space.
The cross image into $B$ is consequently an $F$-subspace of
$F^r$ invariant under $N_r$.  This cyclic $F[t]$-module is
$F[t]/(t^r)$, whose submodules are the ideals $(t^j)$.
These are exactly the terminal coordinate spaces.  In particular
every retained row can be prescribed independently as any
$D$-functional.  On the reverse image left $F$-multiplication
and right multiplication by $N_r$ give, in the same way, all
independent initial columns.

In the DOWN case the image into $B$ is initially only an
$L$-subspace $H\subseteq D^r$.  Choose its first possible
nonzero position $k$ and a vector with coefficient $\lambda\ne0$
there.  Applying $N_r^{r-k}$ gives $\lambda e_r$.  Actual
residue lifts fill $De_r$.  Suppose that all positions after $j$
have already been filled independently.  The vector
$N_r^{j-k}h$ has leading term $\lambda e_j$; subtract its later
coordinates to obtain that term alone.  An actual lift of $a$
then gives $a\lambda e_j$ plus later terms, which can again be
subtracted.  This fills $De_j$.  Descending induction gives the
entire terminal space.  For the reverse image the row-vector
calculation with right multiplication by $N_r$ moves the leading
position to the left.  Starting at the leftmost position and
subtracting the already filled earlier terms gives the entire
initial space.  The possible derivation term is among those
removable strict terms.  Putting these actual maps independently
in each multiplicity entry proves every asserted rectangle.
\end{proof}

We record a useful nonvanishing argument.  If $H_{ji}$ is a
nonzero complete image between unmatched objects, then
\begin{equation}\label{eq:mix:span-kernel}
 \sum_{h\in H_{ji}}\im h=V(U_j),\qquad
 \bigcap_{h\in H_{ji}}\ker h=0.
\end{equation}
The sum and intersection are respectively nonzero and proper
subbimodules of the simple endpoint bimodules.  Therefore two
composable nonzero images have a nonzero product space.  The
argument applies successively to those product spaces, which
retain the endpoint field actions.

For later use, the nonzero unmatched cross images form a total order in
either of the two possible characteristics.  Their pairwise valuation
sum is $4$ or $6$, so Lemma~\ref{lem:match:zero-cross} supplies at least
one direction.  Successive use of \eqref{eq:mix:span-kernel} shows
that every composable sequence of nonzero cross images has nonzero product
space.  A cycle would give a nonzero radical product in an unmatched
own division corner.  Thus there is exactly one direction between
each pair, and nonzero products make this relation transitive.

\begin{proposition}[The cubic case]\label{prop:mix:cubic}
Theorem~\ref{thm:subspaces} holds in characteristic $3$.
\end{proposition}
\begin{proof}
Write the unmatched objects in the order just obtained as
$U_1,\ldots,U_s$.  Fix a matched grade $q$.  Its valuation is $1$,
whereas an unmatched fibre has valuation $3$.  If both mixed
coefficient directions vanished, put arbitrary frames into this
grade and the unmatched fibre and zero into the other matched rows.
Every ordinary isomorphism would satisfy the two-head equations of
Lemma~\ref{lem:match:zero-cross}; the omitted output rows can only
add equations.  The valuation sum $4$ excludes this possibility.

Both directions cannot be nonzero either.  The independent
rectangles of Lemma~\ref{lem:mix:rectangles} would then contain
$x\mapsto e_q\phi(x)$ and $e_q\mapsto v$, zero on all other matched
grades, with $\phi\ne0$ and $v\ne0$.  Their product is the nonzero
map $x\mapsto v\phi(x)$ in the unmatched own corner, although it
factors through the different matched primitive and is radical.
This contradicts the division own ring.

The incoming unmatched sites form an initial segment: if $U_j\to q$
and $i<j$, choose a nonzero map $U_i\to U_j$ and a functional in the
full space of maps $U_j\to q$ nonzero on its image.  Their composite is a
nonzero coefficient $U_i\to q$.  Similarly, choosing a vector
outside the kernel of a nonzero $U_i\to U_j$ shows that the outgoing
sites form a final segment.  Hence a unique threshold $t(q)$ satisfies
\[
 U_i\longrightarrow q\quad(i\leq t(q)),\qquad
 q\longrightarrow U_i\quad(i>t(q)).
\]
Order the rows by placing the grades of threshold zero first, then
$U_1$, then the grades of threshold one, then $U_2$, and so on.  Each
unmatched row is its whole amplified fibre; each matched row is its
whole grade multiplicity space.  The order within a set of equal
threshold is arbitrary.  Every forward pair from different groups
has the full independent $D$-rectangle.  This construction imposes
no order on maps between matched carriers or on maps within either
group.

Split the source kernel of a raw frame.  For the resulting monic
frame, write its rows as $f_i:U\to V_i$, and choose
\[
 K_0=U,\qquad K_i=\bigcap_{h\leq i}\ker f_h,
 \qquad K_{i-1}=L_i\oplus K_i.
\]
Then $U=\bigoplus_iL_i$, $f_i|_{L_i}$ is injective, and
$f_i(L_h)=0$ for $h>i$.  Put all matched whole carriers in one group
and all unmatched whole carriers in the other.

Process target rows $j$ increasingly.  In row $j$, process earlier
rows $i$ from the other group in decreasing order.  Extend the
current map $f_j|_{L_i}$ along the injection $f_i|_{L_i}$ to a
$D$-map $A_{ji}:V_i\to V_j$ and use the actual mixed rectangle to
replace
\begin{equation}\label{eq:mix:cubic-row}
 f_j\longmapsto f_j-A_{ji}f_i.
\end{equation}
The lift is supported on the chosen grade and whole unmatched
fibre.  With their whole-summand projections and inclusions it is
$h=e_{\rm target}he_{\rm source}$, where the two idempotents are
orthogonal.  Thus $h^2=0$ in the actual coefficient algebra and
$(1-h)^{-1}=1+h$.

A processed row $i$ is zero on source summands of the other group
and on every later $L_h$; its restriction to $L_i$ stays injective
because earlier rows vanish there.  In the decreasing pass for
$j$, subtracting row $i$ affects only $L_h$ with $h\leq i$ in the
group of $i$.  It changes neither the source summands of the group
of $j$ nor a previously cleared $L_h$ with $h>i$.  Any affected
smaller index is processed later in that pass.  These two invariants
prove that the final frame is an actual direct sum of a matched
frame and an unmatched frame.  The target projections are sums of
whole coefficient-object identities, so no grade projection is
needed as a morphism.

The matched part is finite by Theorem~\ref{thm:matched}.  In the
unmatched part all whole effective own corners are division rings,
and its $\NF$ is inherited by taking zero multiplicities for the
matched types.  Proposition~\ref{prop:mix:schurian} makes this part
finite.  These two finite lists exhaust all objects by the actual
decomposition, with all cross morphisms still present.  There are
finitely many basic rows and ordered row pairs; multiplicities only
change their matrix sizes.  Restoring the source kernel and the
initial whole action kernel completes the proof.
\end{proof}

\subsection{Subfunctors, minimal covers, and changes of variables}

We give the categorical comparisons needed for the quadratic case.
Let $\mathcal A$ and $\mathcal C$ be finite additive $O$-linear
categories, and let $H:\mathcal C\times\mathcal A\to\modu O$ be
covariant and $O$-linear in each variable. For $X\in\mathcal C$, put
$H_X=H(X,-)$. Write $\mathcal S_{\mathcal C}(H)$ for the category
of pairs $(X,Z)$ with $Z\subseteq H_X$ a subfunctor. Its morphisms
are all $f:X\to X'$ such that the natural transformation $H(f,-)$
sends $Z$ into $Z'$.
A fixed shape records the lower multiplicities
and, when necessary, the finitely many evaluation dimensions.
At fixed lower multiplicities those dimensions are bounded.

\begin{lemma}[Image transposition]\label{lem:mix:image}
Let $\mathcal A,\mathcal B$ be finite additive Karoubian Hom-finite
$O$-linear categories and let
$R:\mathcal A\times\mathcal B\to\modu O$ be covariant and $O$-linear
in each variable, with respect to the $O$-module structures on its
values. The two image presentations of an element of
$R(a,b)$ give full comparisons with the ordinary subfunctor
categories, one of them with reversed arrows.  Their exact kernels
are the two respective finite pure-object ideals.  After removal of
the corresponding pure summands each kernel is uniformly nilpotent,
independently of multiplicities.  The comparisons transport $\NF$ and
finite representation type in both directions and return actual
objects with all their ordinary morphisms.
\end{lemma}
\begin{proof}
Use the common element category $\mathcal E(R)$.  Its objects are
$(a,b,r)$, $r\in R(a,b)$, and its complete morphism equation is
\begin{equation}\label{eq:mix:element-square}
 (f,g):(a,b,r)\longrightarrow(a',b',r'),\quad
 f:a\to a',\quad g:b'\to b,\qquad
 R(f,1)r=R(1,g)r'.
\end{equation}
Composition is $(f'f,gg')$.  Splitting an idempotent pair on $a,b$
splits $r$ into its two diagonal blocks by this equation.  Hence
$\mathcal E(R)$ is Karoubian and Hom-finite, and therefore
Krull--Schmidt.

Yoneda gives the presentations
\[
 \alpha_r^{\mathcal B}:\mathcal B(b,-)\longrightarrow R(a,-),
 \qquad
 \alpha_r^{\mathcal A}:\mathcal A(a,-)\longrightarrow R(-,b).
\]
At $x\in\mathcal B$, the first map sends $h:b\to x$ to
$R(1_a,h)r$. At $y\in\mathcal A$, the second sends $h:a\to y$
to $R(h,1_b)r$. Both maps are $O$-linear by the hypothesis on $R$.
Let $\mathcal I_{\mathcal B}(R)$ have objects $(a,Q)$ with
$Q\subseteq R(a,-)$, and morphisms all ambient $f:a\to a'$ preserving
$Q$.  Define $\mathcal I_{\mathcal A}(R)$ in the other variable in
the same way.  Taking images gives
\[
 I_{\mathcal B}:\mathcal E(R)\longrightarrow\mathcal I_{\mathcal B}(R),
 \qquad
 I_{\mathcal A}:\mathcal E(R)\longrightarrow
                          \mathcal I_{\mathcal A}(R)^{\op},
\]
retaining respectively $f$ and the reversed $g$.
These image categories use ambient endpoint maps, so their
morphisms are not arbitrary abstract maps of subfunctors.

Every finite subfunctor has a finite representable presentation:
evaluate at a finite additive generator, choose generators there,
and apply Yoneda.  Thus both comparisons are dense.  Given a map
$f$ of first images, compose the source representable with its
induced image map and lift through the epimorphism from the target
representable.  Projectivity supplies the lift, and Yoneda
identifies it with $g:b'\to b$ satisfying
\eqref{eq:mix:element-square}.  The other presentation gives the
same argument with the variables interchanged.  Both comparisons
are therefore full on all rectangular Hom sets.

The first kernel is exactly the ideal generated by the
$\mathcal B$-pure objects $(0,b,0)$.  If $f=0$, then
$R(1,g)r'=0$, and the map factors literally as
\[
 (a,b,r)\xrightarrow{(0,1_b)}(0,b,0)
                 \xrightarrow{(0,g)}(a',b',r').
\]
Conversely every such factorization has $f=0$.  The second kernel
is generated by the $\mathcal A$-pure objects $(a,0,0)$: if $g=0$,
then $R(f,1)r=0$ and the factorization is
\[
 (a,b,r)\xrightarrow{(f,0)}(a',0,0)
                 \xrightarrow{(1_{a'},0)}(a',b',r').
\]
In particular the two kernels have different pure endpoints.

For either finite pure list, let $C$ be the sum of its primitive
representatives and choose $q$ with $J(\End C)^q=0$.  On the full
subcategory with no $\add C$ summand, a composite of $q+1$ maps
factoring through $\add C$ has $q$ internal matrices with entries
$C_i\to X\to C_j$.  Off-type entries are radical.  A same-type
entry outside the radical would be a unit in $\End C_i$, splitting
$C_i$ off $X$.  This is impossible in that subcategory.  All internal
matrices are thus radical matrices, and their product is zero.
Consequently the exponent $q+1$ works at every multiplicity.
The pure identities themselves are retained separately.  Fullness
and Lemma~\ref{lem:nilpotent-comparison} now lift units,
isomorphisms and complete orthogonal idempotent systems, and
identify the original central structures on division residues.

Removing the $\mathcal B$-pure summands and then the
$\mathcal A$-pure summands gives one common full core.  To see this
also on the image side, lift the projector of a zero-subfunctor
summand through the first pure-free comparison.  Its lift has the
same image as an actual $\mathcal A$-pure object, so is isomorphic
to it by isomorphism reflection.  The argument with the variables
interchanged is identical.  Thus either image category is recovered
from the common core by adjoining its own finite pure list.  Cross
Hom spaces with these lists remain the original ones.

Here is the fixed-shape assertion.  For a fixed $b$, choose a finite
generator $A_0$ of $\mathcal A$ and put
\begin{equation}\label{eq:mix:cover-shape}
 N=\ell_O R(A_0,b),\qquad a=A_0^N.
\end{equation}
The $O$-module $Q(A_0)$ has length at most $N$, so it has at
most $N$ generators over $O$. The action of $o\,1_{A_0}$ on
$Q(A_0)$ is multiplication by $o$ for every $o\in O$. The Yoneda
maps associated to these generators induce a map from the direct
sum of their representables to $Q$ that is surjective at $A_0$.
It is surjective at every finite direct sum of copies of $A_0$ by
additivity, and at each summand by naturality for the projection
onto that summand.
Padding the list of generators with zeros gives a presentation
\begin{equation}\label{eq:mix:transpose-shape}
 \mathcal A(A_0^N,-)\twoheadrightarrow Q
\end{equation}
with this same $a$ for every $Q$.  Suppose the first image category
is finite at this fixed $a$.  After deleting $\mathcal B$-pure
summands, each image isotype determines a unique common object
isotype by the full nilpotent comparison.  The deleted pure part
is a summand of the fixed $b$, so its multiplicities have only
finitely many possibilities.  There are therefore finitely many
common objects and second images at the fixed $b$.  Interchanging
the variables proves the converse.  The bounded evaluation
dimensions at a fixed lower object contribute only finitely many
possible dimension tuples.

An arbitrary projective presentation is its
minimal projective cover plus a zero map.  If $P\twoheadrightarrow Q$
and $P_{\min}\twoheadrightarrow Q$ is the cover, projectivity lifts
the first map to $P\to P_{\min}$.  Its image plus the superfluous
cover kernel is $P_{\min}$, so it is surjective and splits.  The
complement maps to zero.  This gives actual representatives for the
pure-free comparisons.
A finite indecomposable list in either image category consequently
lifts to a finite list in the common core, and adjoining the two
finite pure lists gives the other category.  All returned
endomorphism rings are the original rings given by
\eqref{eq:mix:element-square}.
\end{proof}

\begin{lemma}[The exact restriction interval]
\label{lem:mix:restriction}
Suppose first that $H_X$ is covariant on $\mathcal A$, and fix
a full additive subcategory $\mathcal A_0$.  For a subfunctor
$L\subseteq H_X|_{\mathcal A_0}$ define
\begin{align}
 T_L(a)&=\sum_{b\in\mathcal A_0,\,\alpha:b\to a}
                       H_X(\alpha)L(b),\label{eq:mix:trace}\\
 Q_L(a)&=\bigcap_{b\in\mathcal A_0,\,\beta:a\to b}
                       H_X(\beta)^{-1}L(b).
                       \label{eq:mix:cotrace}
\end{align}
The sums and intersections may be taken on a finite generator.
Then $T_L\subseteq Q_L$, both restrict to $L$, and all
subfunctors with restriction $L$ are exactly the inverse images
of arbitrary subfunctors of $Q_L/T_L$.
This is an equivalence of the complete subfunctor categories,
with literally the same lower maps and ordinary endomorphism
rings.  The restriction category embeds fully by $L\mapsto T_L$.
For contravariant functors the assertion holds with every upper
arrow reversed.  The residual functor kills all maps factoring
through $\mathcal A_0$.
\end{lemma}
\begin{proof}
Composition proves that $T_L,Q_L$ are subfunctors.  If
$\alpha:b\to a$ and $\beta:a\to c$ with $b,c\in\mathcal A_0$,
then $H_X(\beta\alpha)L(b)\subseteq L(c)$; hence $T_L\subseteq Q_L$.
The identities at objects of $\mathcal A_0$ give both
restriction equalities.  Any subfunctor $Z$ restricting to $L$
satisfies $T_L\subseteq Z\subseteq Q_L$, and the inverse-image
construction gives the converse.

Every actual lower map preserving $L$ preserves both sums and
intersections by naturality.  Its quotient map preserves
$Z/T_L$ if and only if it preserves $Z$: any ambiguity is in
the target $T_{L'}$, which is already contained in $Z'$.
This proves the equality of all morphism equations and their
compositions.  A lower map preserves $T_L$ if and only if its
restriction preserves $L$, proving fullness of the trace
embedding.  Evaluation of the residual at $\mathcal A_0$ is
zero, so every map factoring through that subcategory acts by
zero.  Reversing arrows proves the contravariant version.
The trace embedding preserves the fixed lower object, so it
transports $\NF$ to the restriction problem.  Once a finite
restriction generator has been chosen, a fixed new lower
multiplicity vector fixes an actual previous lower carrier with
its restriction marks.  The inverse-image construction then
transports $\NF$ to the residual problem: all previous evaluation
dimensions are bounded on that carrier and have only finitely
many possibilities.  The restriction category is required to be
finite only when it is used as the next coefficient category.
\end{proof}

\subsection{The ordered quadratic restriction and its complete flags}

For the remainder of the section suppose that the characteristic is
$2$ and that at least one unmatched object occurs.  Write $d=[D:k]$.
All capacity arguments use the inherited $\NF$ and the full ordinary morphisms.

\begin{lemma}\label{lem:mix:quadratic-order}
The unmatched objects admit an order $1,\ldots,m$ such that for
each $i<j$ exactly the direction $i\to j$ has nonzero image.
Every nonzero image is either a full $D$-linear rectangle or a
weak image of one of the following forms: the multiplication
copy of $F$ between two UP objects with the same field $F$, or
$\lambda L\subseteq D$, $\lambda\ne0$, between two DOWN
objects with the same field $L$.  A nonzero image between
different fields or different types is full.
\end{lemma}
\begin{proof}
For a fixed UP field $F=D(u)$, $u^2=c$, the bimodule
$\End_D(F)$ is a two-dimensional left $F$-space.  On it the
difference between right and left multiplication by $u$ is a
nonzero $F$-linear operator with square zero.  Indeed its square
is right multiplication by $c$ plus left multiplication by $c$,
and it is nonzero because not every $D$-linear map commutes with
$u$.  Its kernel is the one-dimensional multiplication copy of
$F$.  A bimodule subspace is invariant under this operator, so
its only nonzero proper possibility is this kernel.  This
proves the same-field assertion.

For different UP fields $F_1,F_2$, their quadratic polynomials
remain irreducible over each other: a root in the other field
would identify the two subfields in the purely inseparable
closure.  Thus $F_2\otimes_DF_1$ is their degree-four
compositum, a field.  Its action on $\Hom_D(F_1,F_2)$ makes
that space a one-dimensional module over the compositum.  A
nonzero subbimodule is therefore the whole rectangle.

For DOWN fields the image is a subspace of
$\Hom_D(D,D)=D$.  For the same $L$ it is an $L$-subspace of
the two-dimensional $L$-space $D$, hence either $\lambda L$
or all of $D$.  Distinct index-two subfields $L_1,L_2$ generate
$D$: the field $L_1L_2$ properly contains $L_1$, and
$[D:L_1]=2$.  Stability under the two field actions consequently
makes a nonzero image all of $D$.  In a mixed UP--DOWN image,
the UP-side action makes the full rectangle a one-dimensional
$F$-space, so again a nonzero image is full.

Both unmatched capacity values are $2$.
Lemma~\ref{lem:match:zero-cross} therefore excludes zero
images in both directions.  Equation~\eqref{eq:mix:span-kernel}
shows that a composable chain of nonzero images has nonzero
product space, and a return would be a nonzero radical product
in an own division corner.  Thus the relation is total, antisymmetric, and
transitive, giving the asserted order.
\end{proof}

Consider a finite $D$-space $U$.  At an UP point with field $F_i$
the marking is an $F_i$-subspace
$M_i\subseteq F_i\otimes_DU$.  Define its $D$-core and
$D$-support by
\[
 C_i=\max\{C\subseteq U:F_i\otimes_D C\subseteq M_i\},
 \qquad
 S_i=\min\{S\subseteq U:M_i\subseteq F_i\otimes_D S\}.
\]
At a DOWN point with field $L_i$ the marking is an
$L_i$-subspace $M_i\subseteq U$; set
\[
 C_i=\max\{C\subseteq M_i:C\text{ is a }D\text{-subspace}\},
 \qquad S_i=DM_i.
\]
The extrema exist by sums and intersections; in the UP case
$S_i$ is the span of the $D$-coefficients of vectors in $M_i$.
A full cross $i\to j$ imposes exactly
\begin{equation}\label{eq:mix:strong-condition}
 S_i\subseteq C_j.
\end{equation}
For UP--UP all $D$-functionals on the source first factor and
all vectors in the target first factor are available; their
rank-one products generate $F_j\otimes_DS_i$.  For UP--DOWN
the functionals generate $S_i$, which, being $D$-stable, must
lie in $C_j$.  For DOWN--UP multiplication and $D$-span
generate $F_j\otimes_DS_i$.  For DOWN--DOWN they generate
$S_i$.  These four calculations prove both implications in
\eqref{eq:mix:strong-condition}.  A weak image imposes ordinary
inclusion after its nonzero scalar has been normalized.

We next prove the two elementary flag decompositions used twice
in the quadratic argument.

\begin{lemma}[Quadratic flag projectors]\label{lem:mix:projectors}
The following are classifications by actual simultaneous
flag-preserving idempotents.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $F=D(u)$, $u^2=c\in D$, $[F:D]=2$, and let $E$
be an $F$-space with a finite $D$-flag.  It is a direct sum
of $F$-lines, each having flag values zero, possibly a single
proper $D$-line, and the whole $F$-line.  The entire own
endomorphism field of a line is $F$ for a direct full jump
and $D$ when a proper $D$-line occurs.
\item Let $D=L(u)$, $u^2=c\in L$, $[D:L]=2$, and let $E$
be an $L$-space with a $D$-flag in $D\otimes_LE$.  It is a
direct sum of $L$-rank-one objects, with a single full
$D$-line jump, and $L$-rank-two objects, with a generic
$D$-line followed at a strictly later stage by the full
$D$-plane.  The entire own fields are respectively $L$ and
$D$.
\end{enumerate}
\end{lemma}
\begin{proof}
Append zero and the full ambient space as end stages, allowing
repetitions.  For (i), write the flag as $Z_t$, choose
$v\ne0$ in its first nonzero stage $Z_i$, and let $j$ be the
first stage containing $uv$.  The vectors $v,uv$ are
$D$-independent.  Choose a $D$-functional $\psi$ such that
\begin{equation}\label{eq:mix:psi}
 \psi(Z_{j-1})=0,\qquad \psi(uv)=1,\qquad\psi(v)=0.
\end{equation}
If $j>i$, the last condition follows from the first.  If
$j=i$, then $Z_{j-1}=0$, so the two independent vectors can
be prescribed separately.  Thus the three conditions are
consistent in both cases.  Put
\[
 \phi(x)=\psi(ux)+u\psi(x),\qquad p(x)=v\phi(x).
\]
The identities $u^2=c$ and $2=0$ give
$\phi(ux)=u\phi(x)$, and \eqref{eq:mix:psi} gives
$\phi(v)=1$.  Therefore $p$ is an $F$-linear idempotent onto
$Fv$.  Before stage $i$ the flag is zero.  For $i\leq t<j$,
$\psi(Z_t)=0$, so $p(Z_t)\subseteq Dv\subseteq Z_t$.
For $t\geq j$, the stage contains $Fv$.  Thus every stage
splits into its intersection with $Fv$ and its intersection
with $\ker p$.  Induct on $\dim_F E$.  A proper nonzero
intersection with $Fv$ is a single $D$-line; two independent
$D$-vectors would span $Fv$.  Multiplication by an $F$-scalar
normalizes that line.  Its full stabilizer in $F$ is $D$;
with no proper line the stabilizer is all of $F$.

For (ii), write the flag as $Q_t$ and choose its first nonzero
stage $Q_i$.  If it contains a nonzero $L$-vector $v\in E$,
an $L$-linear projection $E\to Lv$ has $D$-extension
preserving every stage: its image $Dv$ lies in $Q_i$ and all
later stages.  This splits a rank-one object.
Otherwise choose $q=x+uy\ne0$ in $Q_i$, with $x,y\in E$.
They are $L$-independent, since a dependence would make $Dq$
contain an $L$-vector.  Put $P=D\{x,y\}$ and let $j$ be
the first stage containing $P$.  Since $Q_i\cap E=0$,
$j>i$.  For every $i\leq t<j$ the intersection $Q_t\cap P$
is precisely $Dq$, being a nonzero proper subspace of a
$D$-plane.  Choose a $D$-functional $\ell$ on $D\otimes_LE$
with
\[
 \ell(Q_{j-1})=0,\qquad\ell(x)=u,\qquad\ell(y)=1.
\]
The prescriptions agree on $Q_{j-1}\cap P=Dq$, since
$\ell(q)=u+u=0$.  Write $\ell|_E=a+ub$ with $L$-linear
$a,b:E\to L$, and define
\[
 p(v)=b(v)x+a(v)y.
\]
It fixes $x,y$ and is an $L$-idempotent onto $Lx\oplus Ly$.
For $z\in Q_{j-1}$ its extended coefficient maps satisfy
$a_D(z)=u b_D(z)$, so
$p_D(z)=b_D(z)(x+uy)\in Dq$.  Later stages contain the
image plane and earlier stages are zero.  This again splits
the whole flag and permits induction on $\dim_LE$.
In the rank-two basis the proper line is $D(1,u)$. For $r,s,t,w\in L$,
write $M(r,s)=\bigl(\begin{smallmatrix}r&s\\cs&r\end{smallmatrix}\bigr)$.
Its entire $L$-linear stabilizer is
\begin{equation}\label{eq:mix:regular-quadratic}
 \{M(r,s):r,s\in L\}\cong D,
 \qquad
 M(r,s)M(t,w)=M(rt+csw,rw+st).
\end{equation}
The two entry stages are strictly different by the construction.
The list is finite for any fixed number of flag stages, and
the projectors prove exhaustion of all objects.
\end{proof}

A full cross $i\to j$ with $j>i+1$ is called a full skip.
A homogeneous segment is a maximal consecutive interval of unmatched
points whose adjacent cross images are weak. Its points have one type
and one field by Lemma~\ref{lem:mix:quadratic-order}. In each DOWN
segment, successive $D$-scalar coordinate changes make every adjacent
weak image equal to $L$.

\begin{lemma}[The full quadratic flag category]
\label{lem:mix:flag-category}
Let $\mathcal G$ be the category of all systems of markings on
the ordered unmatched points, with the cross conditions just
described and all preserving $D$-linear maps.  It is finite.
Its indecomposables are the following actual objects:
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $1\leq t\leq m+1$, the cut $Y_t$, with underlying
space $D$, zero marks before $t$, and full marks from $t$
onwards.  Its whole endomorphism ring is $D$.
\item In a homogeneous UP segment with field $F=D(u)$, the
objects $Z_{ab}$, $1\leq a<b\leq m+1$, with underlying
space $D^2$ and marks zero before $a$, $F(1,u)$ for
$a\leq i<b$, and full afterwards.  Their whole own field
is $F$.
\item In a homogeneous DOWN segment with field $L$, the
objects $Z_{ab}$ with underlying space $D$ and marks zero
before $a$, $L$ for $a\leq i<b$, and full afterwards.
Their whole own field is $L$.
\end{enumerate}
The generic interval $[a,b)$ must lie in one homogeneous
segment and must not contain both endpoints of any full skip.
This admissibility condition removes precisely the forbidden
objects and changes none of the Hom spaces between surviving
ones.

In either case let $r_{ab}$
be its underlying $D$-dimension, equal to $2$ in UP and $1$ in
DOWN.  The whole Hom table is
\begin{equation}\label{eq:mix:flag-hom}
\begin{array}{c|c|c}
\text{source and target}&\text{condition}&\text{whole Hom}\\\hline
Y_t\to Y_s&t\geq s&D\\
Y_t\to Z_{ab}&t\geq b&D^{r_{ab}}\text{ (all columns)}\\
Z_{ab}\to Y_t&a\geq t&(D^{r_{ab}})^*\text{ (all rows)}\\
Z_{ab}\to Z_{ce}&c\leq a<e\leq b&
                F\text{ in UP, or }L\text{ in DOWN}\\
Z_{ab}\to Z_{ce}&a\geq e&\Mat_{r_{ce}\times r_{ab}}(D).
\end{array}
\end{equation}
In the last row $c<e\leq a<b$ makes the other endpoint
inequalities automatic.  All omitted spaces are zero.  The
overlap row occurs only in the same homogeneous segment.
At arbitrary multiplicities every entry of the displayed
rectangle is independent, and all compositions are ordinary
$D$-matrix products.  A disjoint rectangle factors, as a sum
of rank-one products, through cuts; an overlap field map
does not factor through any cut.
\end{lemma}
\begin{proof}
Cores and supports are increasing along weak inclusions and
full crosses.  At a full adjacent cross $i\to i+1$, choose
\[
 U=S_i\oplus E\oplus T,\qquad S_i\oplus E=C_{i+1}.
\]
Every earlier mark is supported on $S_i$, and every later
mark contains the full scalar extension, or the full
$D$-space, $C_{i+1}$.  Therefore the restriction is the direct
sum of its left part on $S_i$, a cut on $E$, and its right
part on $T$.  This is a decomposition of the present
restriction; the exterior matched values are retained.
Repeating at all full adjacent crosses leaves the homogeneous
segments. In the chosen DOWN coordinates, a weak skip contains
the composed $L$-line and equals it.  UP weak lines already are the
multiplication field.  Full skips remain full.

For an all-weak UP segment apply part (ii) of
Lemma~\ref{lem:mix:projectors} with smaller field $D$ and
larger field $F$.  It gives exactly the $D$-cuts and the
$D$-rank-two generic objects in the statement.  For an
all-weak DOWN segment apply part (i) with smaller field $L$
and larger field $D$.  Each $D$-line has marks zero,
optionally $L$, and then $D$, giving the cut and generic
objects listed above.  Both are simultaneous ordinary
decompositions.  A generic proper mark has $D$-core zero
and full $D$-support.  Hence a full skip violates
\eqref{eq:mix:strong-condition} exactly when both endpoints
lie in its generic interval.  Every cut obeys the condition.
Since it is closed under direct summands, it selects precisely
the admissible generic atoms.  Morphisms between them are
still all preserving $D$-maps.

To prove \eqref{eq:mix:flag-hom}, test such a map at every
zero, generic, and full stage.  A nonzero map from a generic
source to a generic target requires $a\geq c$: otherwise
it must kill a mark of full $D$-support.  It also requires
$b\geq e$: otherwise a full source value maps into a target
with zero $D$-core.  Under these inequalities an overlap
requires preservation of the common generic marking. In UP write
$F=D(u)$ with $u^2=\gamma\in D$. The equation
\[
 M\binom{I}{uI}=\binom{I}{uI}Z
\]
with $D$-blocks gives
$M=\left(\begin{smallmatrix}P&Q\\\gamma Q&P\end{smallmatrix}\right)$
and $Z=P+uQ$, the entire regular $F$-rectangle.  In DOWN
it says exactly that all entries lie in $L$.  In the disjoint
case every nonzero source stage lands in a full target
stage, so every $D$-matrix is allowed.  A $D$-column in
$F(1,u)$ is zero, and a $D$-row annihilating $F(1,u)$ is
zero; the corresponding DOWN assertions say that a nonzero
$D$-line cannot lie in $L$ and that $L$ spans $D$.  These
facts give all cut-to-generic and generic-to-cut zeros and
full spaces.  The cut-to-cut test is just $t\geq s$.

These equations are entrywise at all multiplicities.  They
are equations for actual $D$-maps, so compositions are their
actual products.  If $a\geq e$, choose any cut index
$e\leq t\leq a$.  Every rectangle is a sum of a column
times a row through $Y_t$.  Factoring an overlap through a
cut would require these same incompatible inequalities
$e\leq t\leq a<e$.  This proves the last assertion.
The zero marking $Y_{m+1}$ is included: it may have
nonzero exterior values later.
\end{proof}

\subsection{The first transpose, exceptional grades, and actual windows}

For an original raw frame $u:U\to V(X)$, Yoneda gives
\begin{equation}\label{eq:mix:first-transpose}
 \Hom_{\mathcal C}(X,-)\longrightarrow
 H_U(-)=\Hom_D(U,V(-))\cong V(-)\otimes_DU^*.
\end{equation}
If $(s,f)$ is a frame morphism, precomposition gives the
commutative square from the primed representable to the
unprimed representable and from $H_{U'}$ to $H_U$.
Thus taking the image reverses morphisms.  In the new lower
variable $U^*$ the functor is covariant, and in the old
upper category $\mathcal C$ it is covariant.  Lemma~\ref{lem:mix:image} applies to all representables, including
their actual summands.  It gives the full image comparison with its
pure-target kernel and the fixed-shape transport.  Explicitly, at
fixed $U$ every image subfunctor is presented on the single carrier
$C_0^{\ell_OH_U(C_0)}$, where $C_0$ is a finite generator of
$\mathcal C$.  The corresponding pure targets are kept as their
separate finite list.

Restrict this covariant functor to all unmatched objects.
The restriction category is precisely $\mathcal G$ in
Lemma~\ref{lem:mix:flag-category}.  Apply
Lemma~\ref{lem:mix:restriction} to this whole subcategory.
The remaining finite bifunctor is
\begin{equation}\label{eq:mix:R-bifunctor}
 R:\mathcal G\times\mathcal B\longrightarrow\modu D,
 \qquad R_g(b)=(Q_g/T_g)(b),
\end{equation}
covariant in both actual variables.  We retain the actual
category $\mathcal B$, including maps which now act by zero.

Call a matched grade exceptional to an unmatched point when
the two mixed coefficient directions both vanish.

\begin{lemma}\label{lem:mix:exceptional}
Relative to a quadratic unmatched point, a matched coefficient
object has at most one exceptional grade, and a matched triple has
none.
\end{lemma}
\begin{proof}
Let $A$ be the unmatched primitive, with own field $L$, and put
$l=[L:k]$, $f=\dim_kV(A)$ and $d=[D:k]$.  Suppose two grades of a
matched primitive $B$ are exceptional.  On $A^a\oplus B^b$, put
arbitrary raw frames in the unmatched row and these two grades,
with every other row zero.  The two mixed coefficients on the
selected grades vanish in both directions.  Every actual lower
isomorphism consequently acts there through the necessary group
\[
 \GL_a(L)\times
 \left\{\begin{pmatrix}P&0\\Q&P\end{pmatrix}:
                    P\in\GL_b(D),\ Q\in\Mat_b(D)\right\}.
\]
The matched diagonal heads agree; allowing all $Q$ only enlarges
the actual action.  Together with the source group $\GL_c(D)$,
the group dimension minus the parameter dimension is
\[
 la^2+2db^2+dc^2-c(fa+2db).
\]
The common $k^\times$ acts trivially.  In UP, $(l,f)=(2d,2d)$ and
$(a,b,c)=(1,1,2)$ make this expression zero.  In DOWN,
$(l,f)=(d/2,d)$ and $(a,b,c)=(2,1,2)$ do the same.  The output
conditions at omitted rows only restrict isomorphisms further.
Lemma~\ref{lem:orbit-dimension} contradicts $\NF$ in both cases.

Suppose now that any grade $q\in\{1,2,3\}$ of a matched triple is
exceptional.  Choose $a,b$ with $b=fa/d$ even and identify
$W=V(A^a)$ with $D^b$.  For the other two grades $h\ne q$, choose
independently $b/2$-dimensional $D$-subspaces $M_h\subseteq W$.
Use the actual subspace
\[
 U(M)=\{(x;z_1,z_2,z_3)\in W\oplus W^3:
             z_q=x,\ z_h\in M_h\ (h\ne q)\}.
\]
It has constant dimension $2b$ and gives monic frames of a fixed
shape.  In the order of the radical grades a full lower
isomorphism has the necessary form
\begin{equation}\label{eq:mix:exceptional-full-matrix}
 \begin{pmatrix}
 A_0&V_1&V_2&V_3\\
 W_1&P&0&0\\
 W_2&B_{21}&P&0\\
 W_3&B_{31}&B_{32}&P
 \end{pmatrix},\qquad V_q=W_q=0,
\end{equation}
where $A_0\in\GL_a(L)$ in its $D$-realization and
$P\in\GL_b(D)$.  All strict own blocks and all remaining mixed
blocks have been retained.

If this map sends $U(M)$ to $U(M')$, apply it first to the vector
whose unmatched and $q$-coordinates are $x$ and whose other
coordinates are zero.  Its two graph coordinates are $A_0x$ and
$Px$, so the target graph equation forces $P=A_0$.  Next apply it
to a vector with its only nonzero coordinate $m\in M_h$ in a
marker grade $h$.  Its output at that same grade is exactly $Pm$.
The target condition forces $P(M_h)\subseteq M'_h$, hence equality
by dimensions.  This proof works for each of the three choices of
$q$.  Other output equations may restrict $V_h,B_{qh}$, but cannot
change these necessary equations.  Since the frames are monic,
subspace preservation is equivalent to the existence of an ordinary
source isomorphism.

The product of the two Grassmann big cells has dimension
$db^2/2$.  In UP, $b=2a$, so this equals $2da^2=\dim_k\GL_a(F)$.
In DOWN, $b=a$, so it equals $da^2/2=\dim_k\GL_a(L)$.
The necessary common-head group has precisely this dimension and
its common $k^\times$ acts trivially.  Density of the native points
of the big cells and Lemma~\ref{lem:orbit-dimension} contradict
$\NF$.  No grade of a matched triple is exceptional.
\end{proof}

For a matched grade $q$, the unmatched points mapping to it
form an initial segment, and those receiving a map from it
form a final segment.  Indeed composing an unmatched image
with the independent mixed rectangle and using
\eqref{eq:mix:span-kernel} gives a nonzero coefficient at
the required endpoint.  They are disjoint: if both directions occurred at one site,
the two independent mixed rectangles would compose to a nonzero
radical map in its unmatched own division corner, exactly as in
the cubic threshold argument.  Define
\begin{equation}\label{eq:mix:window-endpoints}
 l_q=\max(\{i:i\to q\}\cup\{0\}),\qquad
 r_q=\min(\{i:q\to i\}\cup\{m+1\}).
\end{equation}
The exceptional indices are exactly $l_q<i<r_q$.

\begin{lemma}[The actual windows]\label{lem:mix:windows}
At a matched grade $q$ the bifunctor \eqref{eq:mix:R-bifunctor}
has values
\begin{align}
 R(Y_t)(q)&=D\quad\Longleftrightarrow\quad l_q<t\leq r_q,
                                  \label{eq:mix:cut-window}\\
 R(Z_{ab})(q)&=D^{r_{ab}}\quad\Longleftrightarrow\quad
                      l_q<a<b\leq r_q,\label{eq:mix:generic-window}
\end{align}
and zero otherwise.  The identifications intertwine every
actual morphism in both variables.  Each generic value has
at most one live grade in any matched coefficient object,
none in a triple, and the whole matched own radical acts
by zero on it.  Every admissible generic interval that is
active anywhere has length at most two.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:mix:rectangles} gives all independent
$D$-functionals and columns at every comparable pair.
Therefore the trace at $q$ is the $D$-support of its
incoming marks and the cotrace is the $D$-core required by
all outgoing marks.  For $Y_t$ the trace is zero precisely
when $l_q<t$, and the cotrace is full precisely when
$t\leq r_q$.  For a generic marking the core is zero and
the support is the entire underlying $D$-space.  Its trace
is zero precisely when $l_q<a$, and its cotrace is full
precisely when $b\leq r_q$.
If the trace were full and the cotrace zero, then
$a\leq l_q<r_q<b$. By Lemma~\ref{lem:mix:rectangles}, the
actual rows $l_q\to q$ and columns $q\to r_q$ can be chosen
independently. Their composites give all rank-one $D$-maps,
and hence the full cross $l_q\to r_q$. Both endpoints lie
in $[a,b)$, contrary to $S_{l_q}\subseteq C_{r_q}$ in
\eqref{eq:mix:strong-condition}. This proves both formulas
as trace/cotrace equalities.
Every retained coordinate is the original coordinate,
and every map is its induced scalar, row, column, or
matrix action.  Sums, intersections, and quotients are
natural, proving the all-morphism assertion.

An active generic makes $q$ exceptional to every point
of its nonempty interval.  Lemma~\ref{lem:mix:exceptional}
therefore gives at most one active grade per matched
object and excludes triples.  All entries of its own
radical go strictly between different grades.  Since all
but at most one grade have vanished, this entire radical
acts by zero; the remaining own action is scalar $D$.

Suppose an admissible $[a,b)$ with $b-a\geq3$ is active
at $q$.  Its strict subinterval $[a+1,b-1)$ is nonempty,
admissible, and active there by the same window formula.
The complete Hom table gives zero in both directions
between these two generic objects.  Restrict to them
as lower types and evaluate the residual functor on the
matched object containing $q$.  Its entire own action
on these values is scalar $D$, by the preceding paragraph.
Taking the upper trace of an arbitrary $D$-subspace
therefore recovers exactly that subspace at this object.
It embeds the complete two-type subspace category with
the same ordinary endomorphism rings and the same lower
shape.  Both types have capacity value $2$ relative to
$D$, contradicting Lemma~\ref{lem:match:zero-cross}.
Thus the long generic is inactive everywhere.
\end{proof}

\subsection{The second transpose and the full reflected duality}

For a subfunctor $Q\subseteq R_g$ on $\mathcal B$, compose its
minimal projective cover with its inclusion:
\[
 \Hom_{\mathcal B}(b,-)\twoheadrightarrow Q\hookrightarrow R_g.
\]
Yoneda identifies this composite with an element
$z\in R(g,b)$.  If $\alpha:g\to g'$ and $\beta:b'\to b$,
the complete element equation is
\begin{equation}\label{eq:mix:second-element-square}
 R(\alpha,1_b)z=R(1_{g'},\beta)z'.
\end{equation}
Transpose on the other variable by taking the image of
\[
 \Hom_{\mathcal G}(g,-)\longrightarrow R(-,b).
\]
Equation~\eqref{eq:mix:second-element-square} reverses its
morphisms: the lower map is now $\beta:b'\to b$.
Lemma~\ref{lem:mix:image} gives the full comparison with
lower category the actual $\mathcal B$ and upper functor
\begin{equation}\label{eq:mix:second-covariance}
 H_b(g)=R(g,b),\qquad H_b\text{ is covariant on }\mathcal G.
\end{equation}
The first comparison kills the $\mathcal B$-pure objects
$(0,b,0)$, and the second kills the $\mathcal G$-pure objects
$(g,0,0)$.  Both lists are kept separately.  In particular the latter
are not added to the matched lower category $\mathcal B$.
Lemma~\ref{lem:mix:image}, with the single padded carrier
\eqref{eq:mix:cover-shape}, transfers $\NF$ through these full
comparisons.  The first transpose and the present transpose each
reverse arrows; their reversals cancel in the final return.

For fixed $b$, put $V_t=H_b(Y_t)$. With the present cut labels,
covariance gives $V_{m+1}\to\cdots\to V_1$.
We now reverse the flag category by duality.

\begin{lemma}[Reflected annihilator duality]
\label{lem:mix:reflection}
Reflect unmatched points by $i\mapsto m+1-i$, carrying their
fields and polarities with them.  If $\mathcal P$ is the set of full
skips, use the reflected data
\[
 \mathcal P_{\rm ref}=
 \{(m+1-j,m+1-i):(i,j)\in\mathcal P\}.
\]
Let $\mathcal G_{\rm ref}$ be the full flag category for these data.
On cuts
and generic intervals set
\begin{equation}\label{eq:mix:reflected-indices}
 t\longmapsto m+2-t,\qquad
 [a,b)\longmapsto[m+2-b,m+2-a).
\end{equation}
Taking the underlying $D$-dual and the annihilators
specified below gives an additive anti-equivalence between
the full original flag category and the full reflected
one.  It includes every weak map, every full rectangle,
all admissibility conditions, and every composition.
Precomposing \eqref{eq:mix:second-covariance} with this
anti-equivalence makes $H$ contravariant on the reflected
category.  It leaves the actual lower category $\mathcal B$
and its residue fields unchanged.
\end{lemma}
\begin{proof}
At an UP point write $F=D(u)$ with $u^2=\gamma\in D$.
Take the annihilator of
$M\subseteq F\otimes_DU$ in $F\otimes_DU^*$ under the
ordinary $F$-bilinear evaluation pairing.  Double
annihilators recover $M$.  For every actual $D$-map $f$,
$f_FM\subseteq M'$ if and only if
$f_F^*(M'^\perp)\subseteq M^\perp$.  The generic line
$F(1,u)$ has annihilator $F(u,1)$; exchanging the two
$D$-coordinates gives its displayed normal form.  For
the preceding stabilizer matrix and the exchange matrix,
\[
 M=\begin{pmatrix}a&b\\\gamma b&a\end{pmatrix},\qquad
 B=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 M^tB=BM.
\]
Thus the entire transposed regular field action is identified
with the original one.

At a DOWN point $D=L(u)$ choose the $L$-functional
$\tau:D\to L$ with $\tau(1)=0$, $\tau(u)=1$.
The pairing $\tau(xy)$ is nondegenerate, since for $x\ne0$
one can take $y=x^{-1}u$.  For $M\subseteq U$ define
\[
 M^\perp=\{\phi\in U^*:\tau(\phi(m))=0
                                  \text{ for every }m\in M\}.
\]
The map $U^*\to\Hom_L(U,L)$, $\phi\mapsto\tau\phi$,
is an isomorphism by nondegeneracy, so this operation has
the double-annihilator property.  Consequently, for every
$D$-linear $f$,
\[
 fM\subseteq M'\quad\Longleftrightarrow\quad
 f^*(M'^\perp)\subseteq M^\perp.
\]
The generic line $L\subset D$ is its own annihilator.
Each different DOWN field may use its own functional
$\tau$; no inseparable field trace is used.

In both cases the exact core/support identities, using
$D$-annihilators, are
\begin{equation}\label{eq:mix:dual-core-support}
 C(M^\perp)=S(M)^{\perp_D},\qquad
 S(M^\perp)=C(M)^{\perp_D}.
\end{equation}
For UP, expansion in a $D$-basis of $F$ gives the first
identity, and double annihilators give the second.  For
DOWN a functional belongs to the $D$-core exactly when
every $D$-multiple of it annihilates $M$.  The equations
$\tau(a\phi(m))=0$ for all $a\in D$ are equivalent to
$\phi(m)=0$, by the nondegenerate pairing.  This is
precisely annihilation of $DM=S(M)$; again double
annihilators give the second identity.

It follows that the full-cross condition
$S_i\subseteq C_j$ becomes $S'_j\subseteq C'_i$.
Reflection makes it the forward full-cross condition
again.  Every full skip is therefore reflected with all
its object constraints.  Weak inclusions become the
reflected weak inclusions; an arbitrary complete rectangle
becomes its complete transpose.  Transpose reverses every
ordinary product, and the displayed equivalences hold
for every preserving map.  We obtain an actual
anti-equivalence
$\mathcal G_{\mathrm{ref}}^{\op}\simeq\mathcal G$.
Precomposition is an equivalence of the corresponding
upper functor categories and preserves every subfunctor
and every lower morphism.  It hence preserves whole
ordinary endomorphism rings.  The old window $(l,r]$
becomes
\begin{equation}\label{eq:mix:reflected-window}
 (m+1-r,m+1-l].
\end{equation}
The lower object is untouched.  In particular its
original residue is still the same $k$-field $D$.
\end{proof}

Write $\mathcal A=\mathcal G_{\rm ref}^{\op}$ and use its reflected
labels throughout the remaining argument.  Thus $H_X$ is covariant
on $\mathcal A$, and
\begin{equation}\label{eq:mix:increasing-cuts}
 V_t=H_X(Y_t),\qquad
 V_1\longrightarrow V_2\longrightarrow\cdots\longrightarrow V_{m+1}
\end{equation}
is the actual cut chain.  Write $p_{st}:V_s\to V_t$ for its maps,
$s\leq t$.  The windows have also been reflected by
\eqref{eq:mix:reflected-window}.  In one homogeneous segment put
\[
 \mathcal T(K)=
 \begin{cases}
 F\otimes_DK,&\text{UP, with field }S=F,\\
 \operatorname{Res}_{D/L}K,&\text{DOWN, with field }S=L.
 \end{cases}
\]
Both functors are exact.

\begin{lemma}[The natural window quotient]\label{lem:mix:window-natural}
For every admissible generic $Z_{ab}$ there is a natural surjection
\[
 \sigma_{ab}:\mathcal T(V_a)\longrightarrow H_X(Z_{ab}),
 \qquad \ker\sigma_{ab}=\mathcal T(\ker p_{ab}).
\]
It induces the natural isomorphism
\begin{equation}\label{eq:mix:window-image}
 H_X(Z_{ab})\cong\mathcal T(V_a/\ker p_{ab})
                 \cong\mathcal T(\im p_{ab}).
\end{equation}
The construction is natural for every ordinary lower morphism and
remains so after every subsequent cut restriction and actual
idempotent decomposition.
\end{lemma}
\begin{proof}
The complete boundary space
$\Hom_{\mathcal A}(Y_a,Z_{ab})$, with its left $S$-action and right
$D$-action, is ${}_FF_D$ in UP and ${}_LD_D$ in DOWN.  In the
standard generic carriers of Lemma~\ref{lem:mix:flag-category},
define $\sigma_{ab}$ by the actual evaluation
\[
 h\otimes x\longmapsto H_X(h)x.
\]
Here the tensor is over $D$; in DOWN its identification with
$\operatorname{Res}_{D/L}V_a$ sends $1\otimes x$ to $x$.
Thus $\sigma_{ab}$ is defined by the original upper action, and is
natural in the ordinary lower variable before any choice of window
coordinates.

For one old matched grade with window $(l,r]$, the complete list of
possibilities is
\[
\begin{array}{c|c|c|c}
 \text{condition}&V_a\xrightarrow{p_{ab}}V_b&H_X(Z_{ab})&\sigma_{ab}\\\hline
 a\notin(l,r]&\text{source }0&0&0\to0\\
 a\in(l,r],\ b\notin(l,r]&D\to0&0&\mathcal T(D)\to0\\
 a,b\in(l,r]&D\xrightarrow{1}D&\mathcal T(D)&1_{\mathcal T(D)}
\end{array}
\]
In the second row $b>a$ forces $b>r$.  The generic is active exactly
when $l<a<b\leq r$, by Lemma~\ref{lem:mix:windows}; the boundary
evaluation is the standard identity in that case.  This proves
surjectivity and the asserted equality of actual kernel subspaces
on every grade.  The cut representation of an old matched object is
the direct sum of its grade windows.  Additivity proves the equality
on all old objects and their sums, and restriction to the image of
an idempotent proves it on every summand.

For an arbitrary ordinary $f:X\to X'$, denote its cut and generic
components by $f_t$ and $f_Z$.  The two actual naturality squares are
\[
 f_Z\sigma_{ab}^{X}=\sigma_{ab}^{X'}\mathcal T(f_a),\qquad
 f_b p_{ab}^{X}=p_{ab}^{X'}f_a.
\]
The first equation and surjectivity uniquely determine $f_Z$; the
second shows that under \eqref{eq:mix:window-image} this is exactly
$\mathcal T(f_b|_{\im p_{ab}})$.  Hence the displayed identification
is one natural quotient, not a separately chosen identification on
each window.

After any sequence of cut prescriptions, each new lower object is
an actual old matched object $X\in\mathcal B$ with its prescribed
cut marks.  Its morphisms are precisely the old ordinary maps
preserving those marks.  The two naturality equations still hold
for all these maps.  When Theorem~\ref{thm:matched} splits the new
category, lift its idempotents to the actual cut category; the
evaluation and its kernel commute with them and therefore restrict
to the new primitives.  Successive trace/cotrace inverse images
retain exactly these same maps.  Finally full skips affect which
$Z_{ab}$ exist, but every cut and every boundary space used above
exists for an admissible $Z_{ab}$.  Thus this argument also applies
to every admissible object for an arbitrary reflected skip set.
\end{proof}

\subsection{Deleting the cuts with exact residue fields}

\begin{lemma}\label{lem:mix:cut-deletion}
All upper cuts may be prescribed successively using only
Theorem~\ref{thm:matched}.  The resulting lower category
$\mathcal C'$ is finite and every one of its
indecomposable objects has residue field exactly $D$ as a
$k$-field.  This includes all types whose value at
any particular cut is zero.  Its objects may be represented
by actual pairs $(X,\mathcal L)$, where $X\in\mathcal B$ and
$\mathcal L\subseteq V$ is a subrepresentation of the full chain
\eqref{eq:mix:increasing-cuts}; all ordinary lower maps
preserving this data are retained.
\end{lemma}
\begin{proof}
Initially every indecomposable of the actual lower category
$\mathcal B$ has residue $D$.  Each upper cut has entire
endomorphism ring $D$.  Removing other cuts by the
restriction interval does not change that ring: by
\eqref{eq:mix:flag-hom}, a different cut cannot both
receive a nonzero map from this cut and return one.
Thus the ideal of maps factoring through any already
removed cuts has zero diagonal corner here.

Evaluate the current functor at one cut.  Its values are
$D$-spaces, and its central $O$-action factors through
$k$ by $O$-linearity and the action of the upper
cut.  The trace embedding of
Lemma~\ref{lem:mix:restriction} preserves the underlying lower
object and transports $\NF$ to its whole subspace category.
A raw frame is its monic image frame plus its vector-space source
kernel, so this also gives raw $\NF$ at the cut.  Apply
Theorem~\ref{thm:matched}.  The category at this
evaluation is finite, and every primitive residue remains
the same $k$-field $D$ because \emph{all} old lower
types have that residue.  An old type of zero value is
retained as its pure lower object, with its original
residue $D$; it may be nonzero at a later evaluation.
If the raw-frame description is used, its pure source
also has residue $D$.

Now use the exact restriction interval.  It preserves
every endomorphism ring in the whole residual category,
retains all actual lower maps, and leaves a functor on the
upper quotient.  Its new lower category is finite and
still has residue field $D$ at every indecomposable. This verifies
the same hypotheses at the next cut.  Induction through
the finitely many cuts proves the claim.  At every step
the finite-type input is Theorem~\ref{thm:matched},
which preserves these residue fields.

Prescribing all cut values is exactly prescribing a
subrepresentation $\mathcal L$ of the actual cut chain.  The
successive trace/cotrace equivalences are the full
restriction equivalence for this entire chain, so the
resulting objects and maps have the stated description.
At a fixed new lower multiplicity vector, the finitely
many chosen normalized pairs have a fixed previous
underlying lower object.  Together with the fixed padded carriers
of Lemma~\ref{lem:mix:image}, this also
retains fixed-shape finiteness for the remaining problem.
\end{proof}

\begin{lemma}[The natural interval defect]
\label{lem:mix:defect}
For a pair $(V,\mathcal L)$ in Lemma~\ref{lem:mix:cut-deletion},
define the $D$-space
\begin{equation}\label{eq:mix:K-defect}
 K_{ab}(V,\mathcal L)=
 \frac{\mathcal L_b\cap\im(V_a\longrightarrow V_b)}
      {\im(\mathcal L_a\longrightarrow V_b)}.
\end{equation}
The residual value at every admissible generic interval
$[a,b)$ is naturally $\mathcal T(K_{ab})$.  For
$c\leq a<e\leq b$, the entire overlap field Hom acts
by its scalar times the $D$-map
\begin{equation}\label{eq:mix:K-map}
 K_{ce}\longrightarrow K_{ab}
\end{equation}
induced by $V_e\to V_b$.  Every disjoint full rectangle
acts by zero.  These formulas describe all morphisms and
their compositions, naturally on $\mathcal C'$.
\end{lemma}
\begin{proof}
Put $W_{ab}=\im p_{ab}$.  In the increasing category $\mathcal A$,
every cut-to-generic map has source label $t\leq a$ and factors
through $Y_a$ with a coefficient in its complete boundary space.
Since $\mathcal L$ is a cut subrepresentation, all cuts therefore give
exactly
\begin{equation}\label{eq:mix:exact-trace}
 T_{\mathcal L}(Z_{ab})=\mathcal T\bigl(p_{ab}(\mathcal L_a)\bigr).
\end{equation}
The boundary $Y_a$ gives the inclusion from right to left; earlier
cuts contribute no larger image because $p_{ta}(\mathcal L_t)\subseteq \mathcal L_a$.

Every generic-to-cut map has target label $t\geq b$ and factors
through $Y_b$.  In UP this space consists of all
$D$-linear coefficient functionals $F\to D$.  Choose nonzero
$\tau:F\to D$.  The pairing $\tau(xy)$ is nondegenerate, so
$\tau(\lambda-)$ for $\lambda\in F$ exhausts those functionals.
For $z=1\otimes x+u\otimes y\in F\otimes_D W_{ab}$, all their
values lie in $\mathcal L_b$ exactly when $x,y\in \mathcal L_b$; use the two dual
coefficient functionals for the reverse implication.  Thus the
complete boundary test is $z\in F\otimes_D(\mathcal L_b\cap W_{ab})$.
In DOWN the space consists of all $D$-multiplications, and because
$\mathcal L_b$ is a $D$-subspace their complete test is simply membership in
$\mathcal L_b\cap W_{ab}$.  The later cut tests follow from
$p_{bt}(\mathcal L_b)\subseteq \mathcal L_t$.  Hence the full cotrace is
\begin{equation}\label{eq:mix:exact-cotrace}
 Q_{\mathcal L}(Z_{ab})=\mathcal T(\mathcal L_b\cap W_{ab}).
\end{equation}
The subrepresentation condition gives
$p_{ab}(\mathcal L_a)\subseteq \mathcal L_b\cap W_{ab}$.  Exactness of $\mathcal T$
now proves \eqref{eq:mix:K-defect} and the residual formula.

Consider an overlap $c\leq a<e\leq b$.  The canonical upper map
acts on the window quotient through $p_{eb}$.  If
$x\in \mathcal L_e\cap\im p_{ce}$, write $x=p_{ce}(z)$.  Then
\[
 p_{eb}(x)=p_{ab}(p_{ca}(z))\in\im p_{ab},\qquad
 p_{eb}(x)\in \mathcal L_b.
\]
If $x=p_{ce}(l)$ with $l\in \mathcal L_c$, then $p_{ca}(l)\in \mathcal L_a$, so
$p_{eb}(x)\in p_{ab}(\mathcal L_a)$.  This proves the numerator and
denominator assertions needed for the well-defined map
\eqref{eq:mix:K-map}.  The complete overlap Hom space is the $S$-span
of this canonical map, by \eqref{eq:mix:flag-hom} and
reflected duality.  Every disjoint $D$-rectangle is a sum of
rank-one products through an actual cut.  All cuts still exist,
and have residual value zero, so the entire rectangle acts by zero.
This includes maps between different homogeneous segments.

Every ordinary lower map commutes with every $p_{st}$ and preserves
$\mathcal L$.  It therefore preserves the two displayed exact subspaces,
and the induced map of their quotient commutes with every overlap
map.  These are quotients of the original maps, so all compositions
are their actual compositions.  This proves the full naturality.
\end{proof}

Only the short intervals
\[
 S_i=Z_{i,i+1},\qquad T_i=Z_{i,i+2}
\]
can have nonzero values, by Lemma~\ref{lem:mix:windows}.  Remove the
cuts and all existing long generics by their object ideals; keep
any zero short value as a zero evaluation.  For one homogeneous
segment, the complete nonzero short Hom possibilities in
$\mathcal A$ are
\[
\begin{array}{c|c|c}
 \text{source}&\text{target condition}&\text{Hom before long factors}\\\hline
 S_i&S_j,\ j=i&S\\
 S_i&T_j,\ j=i&S\\
 T_i&S_j,\ j=i+1&S\\
 T_i&T_j,\ j=i\text{ or }j=i+1&S.
\end{array}
\]
All omitted cross Hom spaces are zero after cut factorizations.
The cross line $T_i\to T_{i+1}$ is the composite through
$S_{i+1}$.  Thus the nonidentity graph is
\begin{equation}\label{eq:mix:alternating-line}
 S_1\longrightarrow T_1\longrightarrow S_2
 \longrightarrow T_2\longrightarrow\cdots\longrightarrow S_m.
\end{equation}
Absent short objects in different segments are omitted.  By
\eqref{eq:mix:K-map}, the composite from $S_i$ through $T_i$ to
$S_{i+1}$ sends a representative from $\mathcal L_{i+1}$ into the denominator
$p_{i+1,i+2}(\mathcal L_{i+1})$.  In the upper category it also factors
through $Y_{i+1}$.  Consequently, if $J$ is the radical ideal of
this upper quotient,
\begin{equation}\label{eq:mix:cube-zero}
 S_i\longrightarrow T_i\longrightarrow S_{i+1}=0,
 \qquad J^3=0.
\end{equation}
Every length-three path contains one of the displayed length-two
paths.  The other length-two path
$T_i\to S_{i+1}\to T_{i+1}$ can be nonzero.

Here is the exhaustive factorization test for deleted long
objects.  Work in $\mathcal G_{\rm ref}$, reversing the arrows
of $\mathcal A$.  A factor $[c,e)$ between
$[i,i+2)\to[i,i+1)$ must have $c=i$ and $e\leq i+2$.
A factor between $[i+1,i+2)\to[i,i+2)$ must have
$e=i+2$ and $c\geq i$.  In either case its length is at most two.
Thus a long object cannot kill a short edge.  A factor between
$[i+1,i+3)\to[i,i+2)$ must satisfy
\[
 c\in\{i,i+1\},\qquad e\in\{i+2,i+3\}.
\]
The unique long possibility is $[i,i+3)$.  If that atom exists,
its value is zero and the factorization adds the relation
$T_i\to S_{i+1}\to T_{i+1}=0$.  If a full skip removes it from
$\mathcal G_{\rm ref}$, this factorization and this added relation
are absent.  An own identity cannot factor through different
primitive atoms: such a factorization would split its primitive
from their sum.  This proves all the short Hom spaces and all
additional long-factor relations, for every full-skip pattern.
Different homogeneous segments have no remaining cross action,
since every such rectangle factors through cuts.

\subsection{The entire effective category of short intervals}

For each homogeneous segment the zero-one matrices in
\eqref{eq:mix:alternating-line} and
\eqref{eq:mix:cube-zero} define a $D$-representation
$K(X)$ for $X\in\mathcal C'$.  The actual residual
functor is its extension to $F$ in UP or its
restriction to $L$ in DOWN, with the induced action of
every original lower map.

\begin{lemma}\label{lem:mix:thin-intervals}
For every lower indecomposable $x\in\mathcal C'$
and every coordinate, $\dim_DK_i(x)\leq1$.
The whole own radical acts by zero on every
coordinate, and each nonzero coordinate has the
same residue-$D$ action.  An active $x$ has just
one nonzero thin identity interval, in just one
homogeneous segment.  Its length is at most three.

After splitting whole-zero types and taking the
whole joint action, the entire effective lower
category has own field $D$ and the following full
description.  Its interval endpoints are
coordinatewise ordered.  Between distinct
intervals every allowable canonical interval Hom
is present in full, and no other Hom is present.
Distinct types with identical intervals form a
one-way ordered chain of copies.  All products
are the actual interval products.
\end{lemma}
\begin{proof}
At a nonzero coordinate put $r=\dim_DK_i(x)$ and let $E$ be
the whole effective image of $\End(x)$ on this $D$-space.  It is a
finite local $k$-algebra commuting with the external $D$-action.
The kernel is proper in the old local ring and hence radical, so
its residue is exactly $D$ by Lemma~\ref{lem:mix:cut-deletion}.

There is a complete $D$-flag on which every element of $E$ has
its residue scalar on all diagonal positions.  Indeed
$\ann_{K_i(x)}J(E)\ne0$.  On this subspace $E/J(E)=D$ acts by
$D$-linear operators $\rho(z)$.  For finite purely inseparable
generators $z$ of $D/k$, the commuting operators $\rho(z)-zI$ are
nilpotent, since a suitable $p$-power of each $z$ belongs to $k$.
Their common kernel is nonzero: successively restrict to the
kernel of each commuting nilpotent operator.  Any $D$-line there
is stable and carries the standard residue action.  Apply the
same argument to the quotient and induct.  This constructs the
flag without a coefficient-field section of $E$.  Consequently
\[
 \dim_k E\leq d\left(1+\frac{r(r-1)}2\right).
\]

The full trace at this upper vertex embeds its whole evaluation
subspace category in the current residual category.  Its upper
own ring is still $S$: an identity cannot factor through a
different primitive interval or a cut.  Thus its $\NF$ is
inherited.  In UP the balanced Grassmann big cell in $F^r$ has
dimension $2d\lfloor r^2/4\rfloor$.  In DOWN the cell
$\operatorname{Gr}_L(r,D^r)$ has dimension $dr^2/2$.  For every
$r\geq2$ each respective dimension is at least the bound for
$\dim_k E$.  All actual isomorphisms act through $E^\times$,
whose common $k^\times$ acts trivially.  Lemma~\ref{lem:orbit-dimension}
therefore contradicts $\NF$ on the affine big cell.  Hence $r=1$.

The action on a one-dimensional $D$-space kills
the own radical.  Its residue map is a
$k$-embedding $D\to D$, hence the identity
by pure inseparability.  This is the same
diagonal action at every nonzero coordinate.
The $D$-representation $K(x)$ therefore has at
most one dimension at each vertex.  Split it
where a connecting scalar is zero and normalize
every nonzero scalar to one along each resulting
component.  These are thin identity intervals.
The path relation $J^3=0$ makes each interval
have at most three vertices.

Suppose two components occur for the same $x$,
allowing different fields and either type.
On $x^n$, with $n$ even, choose a middle-dimensional
marking constant along the identity arrows of
each selected component, and zero on all others.
These are actual subrepresentations.  At an UP
component the cell
$\operatorname{Gr}_F(n/2,F^n)$ has
$k$-dimension $dn^2/2$.  At a DOWN
component the cell
$\operatorname{Gr}_L(n,\operatorname{Res}_{D/L}D^n)$
has the same dimension.  Every actual lower
isomorphism acts on both components by the
single residue matrix in $\operatorname{GL}_n(D)$.
The product of the two cells has dimension
$dn^2$, equal to that group's dimension, and
the common $k^\times$ fixes both markings.
Fixed-shape finiteness excludes this.

Between two thin intervals the canonical
Hom of line representations has dimension at
most one over $D$.  Its exact test, for
inclusive endpoints, is
\begin{equation}\label{eq:mix:interval-hom}
 \Hom_D(I[a,b],I[c,e])=D
 \quad\Longleftrightarrow\quad c\leq a\leq e\leq b.
\end{equation}
To derive it, the common scalar on the overlap
is forced by the identity arrows.  An incoming
source arrow at the left end of the target
forces that scalar to zero unless $c\leq a$;
an outgoing target arrow beyond the source
forces zero unless $e\leq b$.  A nonempty
overlap is $a\leq e$.  Under these three
conditions the scalar identity on the overlap
and zero elsewhere commutes with every arrow,
proving the converse and the dimension assertion.
The actual image is stable under the full
residue-$D$ actions of both endpoints, so it
is either zero or this whole canonical line.

If two supports overlap and both actual
cross directions are zero, trace at a common
coordinate gives a two-type subspace problem
with own fields $D$ and valuation $2+2$.
Lemma~\ref{lem:match:zero-cross} excludes it.
Strict nesting of both endpoints gives zero
canonical Hom in both directions by
\eqref{eq:mix:interval-hom}; hence it is
impossible.  The endpoints are consequently
coordinatewise ordered.  For different
intervals the unique allowable direction on
an overlap must therefore be present.

For equal intervals two nonzero directions
between different lower primitive types would
compose to a nonzero scalar action.  But a
composition through a different primitive is
in the original own radical, whose action has
just been proved zero.  Thus only one
direction exists.  At least one exists by
the same common-coordinate capacity argument.
Nonzero compositions make these directions
transitive, giving the asserted chain of copies.

Order the different endpoint pairs
coordinatewise and insert each chain of
copies at its pair.  If the outer intervals
overlap, every intervening interval contains
their common coordinates, and the canonical
maps compose to the canonical nonzero map.
If the outer intervals are disjoint, their
composite is zero.  Thus the description
determines the complete effective Hom and
composition, including maps factoring
through intervening types.

Finally, the joint action kernel on active
types is contained in the finite categorical
radical, and one fixed power kills it on
every multiplicity matrix.  It has no
primitive identity in its kernel.  The
whole-zero types must first be separated
as actual pure objects; they are finite.
The full nilpotent comparison then gives
the stated effective category.  Since each
active primitive belongs to one segment,
projections onto the segments preserve every
residual subrepresentation.  They give
actual objectwise decompositions even
before taking the quotient; all invisible
cross maps remain in the original category.
\end{proof}

\begin{lemma}[Capacity for ordered copies]
\label{lem:mix:clones}
An interval with two vertices has at most two ordered primitive
copies, and an interval with three vertices has only one, in the
effective category of Lemma~\ref{lem:mix:thin-intervals}.
These bounds concern primitive types; each type has arbitrary
multiplicity.
\end{lemma}
\begin{proof}
Suppose an interval with $\ell$ vertices
has $h$ ordered primitive copies.  On
multiplicities $a_1,\ldots,a_h$, with
$N=\sum_i a_i$, their complete lower
group is the $D$-parabolic preserving
the copy flag.  Its dimension is
\[
 \frac d2\left(N^2+\sum_i a_i^2\right).
\]
The markings along the interval form an
$\ell$-stage flag, since all arrows are
identities.  Choose $N$ divisible by
$h(\ell+1)$ and $a_i=N/h$.
For UP choose the $\ell+1$ successive
$F$-dimensions all equal to $N/(\ell+1)$.
The flag cell has dimension
\[
 \frac{[F:k]}2
 \left(N^2-(\ell+1)\left(\frac N{\ell+1}\right)^2\right)
 =dN^2\left(1-\frac1{\ell+1}\right).
\]
For DOWN the total $L$-dimension is $2N$;
choose successive dimensions $2N/(\ell+1)$.
Since $[L:k]=d/2$, the flag cell
has exactly the same dimension.  The
group dimension minus the cell dimension
is therefore
\begin{equation}\label{eq:mix:clone-capacity}
 \frac{dN^2}{2}
       \left(\frac1h+\frac2{\ell+1}-1\right).
\end{equation}
Common $k^\times$-scalars fix the
flags.  Fixed-shape finiteness forces
the parenthesis to be strictly positive.
For $\ell=3$ this gives $h=1$.
For $\ell=2$ it gives $h\leq2$.
Unused coefficient types have
multiplicity zero and give no additional
automorphism parameters; their
factor-through maps are already in
the complete canonical Hom spaces.
\end{proof}

\subsection{Odd normalization and its complete two-boundary maps}

Work in one homogeneous segment after the joint action quotient
of Lemma~\ref{lem:mix:thin-intervals}.
In UP write $F=D(u)$ with $u^2=\gamma\in D$;
in DOWN write $D=L(u)$. Relabel
$O_i=S_i$ and $E_i=T_{i-1}$, adjoining zero even end
vertices if necessary.  The line and relations are
\begin{equation}\label{eq:mix:even-odd-line}
 E_1\longrightarrow O_1\longrightarrow E_2
 \longrightarrow O_2\longrightarrow\cdots
 \longrightarrow E_{m+1},\qquad
 O_i\longrightarrow E_{i+1}\longrightarrow O_{i+1}=0.
\end{equation}
Every lower primitive is a thin interval with at most three
vertices.  A three-vertex interval is necessarily
$[E_i,O_i,E_{i+1}]$, and it has one primitive copy by
Lemma~\ref{lem:mix:clones}.  The whole Hom category is
the actual ordered interval category just proved.
We classify all $S$-subrepresentations of
$\mathcal T(K(X))$, retaining its complete lower morphisms.

Every old interval meets at most one odd vertex.
At a fixed odd vertex, all intervals containing it
have nonzero canonical maps exactly in their endpoint
order, including the one-way copy orders.  Their
values at this vertex determine those maps uniquely.
Thus their full additive category is the category of
$D$-spaces with a flag
\begin{equation}\label{eq:mix:odd-flag}
 0=F_0V\subseteq F_1V\subseteq\cdots
                         \subseteq F_NV=V,
\end{equation}
where a map from grade $p$ to grade $q$ is arbitrary
when $q\leq p$ and is zero when $q>p$.
These are the entire rectangular Hom spaces.

Let $H$ be the image from the left even vertex
and $K$ the kernel of the map to the right even
vertex.  If the through type is present, its
unique flag grade is $t$ and
\begin{equation}\label{eq:mix:HK-through}
 H=F_tV,\qquad K=F_{t-1}V.
\end{equation}
Indeed the left halves precede the through type
and the right halves follow it.  An odd stalk
cannot coexist with the through interval because
its endpoints would be strictly nested.  If the
through type is absent, the actual stages instead
satisfy $H\subseteq K$.

For an odd marking $U\subseteq\mathcal T(V)$
the two residual values are exactly
\begin{equation}\label{eq:mix:odd-residuals}
 W_{\mathrm{left}}=U\cap\mathcal T(H),\qquad
 W_{\mathrm{right}}=
       \mathcal T(V)/(U+\mathcal T(K)).
\end{equation}
These are functors on all actual flag-preserving
maps which preserve $U$.

To check that these are the full remaining
equations, write $b_{j-1}:O_{j-1}\to E_j$
and $a_j:E_j\to O_j$ for the representation
maps.  Once all odd markings are fixed, set
\begin{equation}\label{eq:mix:even-trace-cotrace}
 T_j=b_{j-1}(U_{O_{j-1}}),\qquad
 Q_j=a_j^{-1}(U_{O_j}).
\end{equation}
The zero relation $a_jb_{j-1}=0$ gives
$T_j\subseteq Q_j$.  Every possible even
marking is uniquely the inverse image of an
arbitrary $S$-subspace of $Q_j/T_j$.
On the group at $O_{j-1}$ the quotient is
its right value in \eqref{eq:mix:odd-residuals};
on the group at $O_j$ it is its left value;
even stalks contribute their whole value.
Consequently
\begin{equation}\label{eq:mix:even-residual-sum}
 Q_j/T_j=
 W_{\mathrm{right}}(O_{j-1})\oplus
 \mathcal T(\text{even stalks at }E_j)\oplus
 W_{\mathrm{left}}(O_j).
\end{equation}
Every lower map preserving the odd markings
preserves \eqref{eq:mix:even-trace-cotrace}.
It preserves the original even marking if
and only if its induced quotient map
preserves the selected subspace of
\eqref{eq:mix:even-residual-sum}.  This
includes maps invisible in the quotient.
Every cross map between different even vertices factors through an
already fixed odd marking, so its preservation condition follows.
The own $S$-actions preserve the selected $S$-subspaces automatically.

\begin{lemma}[All odd atoms and the unique bridge]
\label{lem:mix:odd-atoms}
The category obtained by prescribing all odd
markings is finite.  In its effective full
ordinary category every primitive own ring
is $D$ or the field $S$.
Each primitive has either zero even residual
support, one even residual support, or the
following unique type with two neighbouring
residual supports:
\[
 \begin{array}{c|c|c|c}
 &\text{number of through copies}&\text{odd marking}
                          &\text{whole own ring}\\\hline
 \mathrm{UP}&2&F(1,u)&F=S\\
 \mathrm{DOWN}&1&L&L=S.
 \end{array}
\]
The copies are of the old through coefficient type at this odd vertex.
Both residuals of
this object are $S$-lines with the same
entire $S$-matrix action at all
multiplicities.  We call this object the
bridge at the vertex.
\end{lemma}
\begin{proof}
Projections onto the old odd groups and
the even stalk groups preserve all odd
markings, because only the one odd group
has a value at its vertex.  They give
actual object decompositions; cross maps
between groups are still retained.
It suffices first to normalize one odd
marking together with its flag
\eqref{eq:mix:odd-flag}.

The marking has the following intrinsic data.  In UP identify
$F\otimes_DV$ with $V\oplus uV$ and set
\[
 C_U=U\cap V,\qquad S_U=\operatorname{pr}_uU.
\]
Both coefficients of a vector $x+uy\in U$ belong to $S_U$, since
$u(x+uy)=\gamma y+ux\in U$.  Modulo $C_U$, the rule
$T_U(\bar y)=\bar x$ is well-defined and $D$-linear.  Multiplying
by $u$ gives $T_U^2=\gamma I$, so it makes $S_U/C_U$ an
$F$-space.  Conversely the exact reconstruction is
\[
 U=\{x+uy:x,y\in S_U,\quad \bar x=T_U\bar y\}.
\]
Indeed a lift with a prescribed $y$ exists by the definition of
$S_U$, and its ambiguity is exactly $C_U$.  A $D$-map preserves
$U$ if and only if it preserves $C_U\subseteq S_U$ and its
induced map on $S_U/C_U$ is $F$-linear.

In DOWN write $D=L(u)$ and put
\[
 C_U=U\cap uU,\qquad S_U=U+uU.
\]
These are $D$-spaces.  The image $U/C_U$ is an $L$-form in
$S_U/C_U$: multiplication gives the isomorphism
\[
 D\otimes_L(U/C_U)\xrightarrow{\sim}S_U/C_U.
\]
For injectivity, if $x+uy\in C_U$ with $x,y\in U$, then
$uy\in U$ and hence $y\in U\cap uU=C_U$; subsequently $x\in C_U$.
Surjectivity is the definition of $S_U$.  A $D$-map preserves $U$
exactly when it preserves $C_U,S_U$ and their middle $L$-form.

Choose complements with $V=A\oplus B\oplus C_U$ and
$S_U=B\oplus C_U$.  In DOWN one may take $B$ to be the $D$-span
of lifts in $U$ of an $L$-basis of $U/C_U$; in UP the displayed
reconstruction gives the induced middle marking on any such
complement.  The $A$-mark is zero, the $C_U$-mark is full, and
the middle is a sum of the standard field or form blocks.  Thus
the complete unflagged one-point types are
\begin{equation}\label{eq:mix:ABC}
\begin{array}{c|ccc}
 &A&B&C\\\hline
\mathrm{UP}&(D,0)&(D^2,F(1,u))&(D,F)\\
\mathrm{DOWN}&(D,0)&(D,L)&(D,D).
\end{array}
\end{equation}
These include the zero and full markings.
For UP, at a $B$-multiplicity $b$, put
\begin{equation}\label{eq:mix:iota-q}
 \iota_b=\binom{I_b}{uI_b},\qquad
 q_b=(uI_b,I_b),\qquad
 R(P,Q)=\begin{pmatrix}P&Q\\\gamma Q&P\end{pmatrix}.
\end{equation}
At arbitrary rectangular multiplicities,
$M\iota_b=\iota_{b'}Z$ is equivalent to
$M=R(P,Q)$ and $Z=P+uQ$: comparing the
coefficients of $1,u$ gives
$M_{21}=\gamma M_{12}$ and $M_{22}=M_{11}$.
Thus the whole $B$-to-$B$ Hom is the
regular $F$-rectangle.  In DOWN it is
the entire $L$-rectangle, since a
$D$-matrix preserves the form $L^b$
exactly when every entry lies in $L$.
In both types all forward Hom spaces
$A\to B$, $A\to C$, $B\to C$ are
full $D$-rectangles, and all reverse
spaces are zero.  The reverse zeros
follow respectively from the full
$D$-support and zero $D$-core of the
proper generic mark.  In UP the whole
preserving matrix is therefore
\[
 \begin{pmatrix}
 D_{AA}&0&0\\D_{BA}&R(P,Q)&0\\D_{CA}&D_{CB}&D_{CC}
 \end{pmatrix},
\]
and in DOWN its middle diagonal block
is an arbitrary $L$-matrix.  Every
other displayed block is unrestricted
over $D$.

Normalize the marking by the actual
projectors of Lemma~\ref{lem:mix:projectors}
and transport the flag.  All forward
rectangles just computed allow the
transported flag to be split
simultaneously across $A,B,C$.
Here is the needed simultaneous
construction.  For a flag $Z_s$ in
$V_1\oplus V_2$, choose a basis adapted
to the flag $\operatorname{pr}_1Z_s$.
Lift each basis vector to $Z_s$ at
its first entry stage.  These lifts
give one $D$-map $h:V_1\to V_2$,
after extension outside the last
projection, such that for every $s$
\[
 Z_s=\operatorname{graph}
       (h|_{\operatorname{pr}_1Z_s})
                \oplus(Z_s\cap V_2).
\]
The unit $(v,w)\mapsto(v,w-hv)$
splits every stage.  Use it first
from $A$ to $B\oplus C$ and then
from $B$ to $C$.  These are all
allowed full rectangles, hence
ordinary units preserving the
normalized marking.  We are working
in the equivalent category with
the transported arbitrary flag;
the final projectors transport
back to actual projectors of the
original flagged object.

On $A$ and $C$, split the resulting
$D$-flag into one-dimensional
grades.  On the UP $B$-part its
ordinary maps are $F$-linear, so
part (i) of
Lemma~\ref{lem:mix:projectors}
applies to the $D$-flag in this
$F$-space.  Its atoms are an
unrefined $F$-line whose underlying
$D$-plane enters at one grade,
with whole own field $F$, or an
$F$-line whose $D$-plane enters
at two distinct grades through
an intermediate $D$-line, with
whole own field $D$.  On the DOWN
$B$-part apply part (ii): its
atoms are an $L$-rank-one form
with one entry grade and own
field $L$, or an $L$-rank-two
form with a generic $D$-line
followed at a distinct grade by
the full $D$-plane and own field
$D$.  Together with the $A,C$
grades, this is a finite list
and exhausts all objects.

For UP the generic line satisfies,
for every proper $D$-line
$P\subset D^2$,
\[
 F(1,u)\cap(F\otimes_DP)=0,
 \qquad F(1,u)+(F\otimes_DP)=F^2.
\]
The first follows because a
$D$-defined nonzero line cannot
contain $(1,u)$ up to an
$F$-scalar; the second follows
by dimension.  Thus a $B$-atom
has nonzero left residual only
if its whole underlying plane
is in $H$, and nonzero right
residual only if $K$ is zero
on it.  For the DOWN rank-two
atom, with $Q=D(1,u)$, one has
\[
 L^2\cap Q=0,\qquad L^2+Q=D^2.
\]
These give the same conditions
on its two residuals.  A
rank-one DOWN $B$-atom obeys
them as well.

Both residuals can therefore
be nonzero only when every
entry grade of the atom lies
in $H/K$.  This is impossible
when $H\subseteq K$.  When a
through type is present,
\eqref{eq:mix:HK-through}
gives just one flag grade in
$H/K$.  A refined UP atom and
a rank-two DOWN atom have
two strictly different entry
grades and cannot fit there.
The sole possibilities are
the unrefined UP $B$-atom
and the rank-one DOWN
$B$-atom in the statement.
$A$ has no left residual
and $C$ has no right
residual.  All remaining
atoms thus have at most
one residual support; those
with no support are retained.

Finally the complete UP
rectangle satisfies
\begin{equation}\label{eq:mix:bridge-action}
 q_b\iota_b=0,\qquad
 R(P,Q)\iota_b=\iota_{b'}(P+uQ),\qquad
 q_{b'}R(P,Q)=(P+uQ)q_b.
\end{equation}
For the regular operator
$T_b=\left(\begin{smallmatrix}0&I_b\\\gamma I_b&0\end{smallmatrix}\right)$,
one also has
\[
 N_b=\iota_bq_b=uI-T_b,\qquad
 \im N_b=\ker N_b=\im\iota_b.
\]
Thus $N_b$ identifies the quotient port with the subspace port;
the identity $N_{b'}R(P,Q)=R(P,Q)N_b$ makes this identification
natural at every rectangular multiplicity.  These equations
identify both bridge ports with the same entire $F$-matrix action.
In DOWN
the coefficient functional
$\tau(1)=0$, $\tau(u)=1$
identifies $D/L$ with $L$;
every $L$-matrix acts the
same way on the marked
$L$-form and this quotient.
Evaluation at the odd vertex
was faithful on its whole
group, so the own fields
computed here are the entire
effective ordinary own rings.
The original own rings map onto these fields through the
previously established nilpotent action comparisons.
\end{proof}

\begin{lemma}[Every required rectangular lift]
\label{lem:mix:bridge-rectangles}
At an even vertex $E_j$, let $R_j$ be any
multiplicity of the bridge at $O_j$, let
$L_j$ be any multiplicity of the bridge
at $O_{j-1}$, and let $P_j$ be any sum
of all odd atoms and even stalks whose
sole residual support is $E_j$.  Write
$W_j$ for the residual functor at $E_j$.
Absent groups are omitted.  The whole
ordinary maps induce surjections
\begin{align}
 \Hom(R_j,P_j)&\twoheadrightarrow
       \Hom_S(W_jR_j,W_jP_j),\label{eq:mix:RP}\\
 \Hom(P_j,L_j)&\twoheadrightarrow
       \Hom_S(W_jP_j,W_jL_j),\label{eq:mix:PL}\\
 \Hom(R_j,L_j)&\twoheadrightarrow
       \Hom_S(W_jR_j,W_jL_j).\label{eq:mix:RL}
\end{align}
These assertions include every rectangular
size and every local atom in
Lemma~\ref{lem:mix:odd-atoms}, including
the DOWN rank-two atoms.  Every lift
in any of these Hom spaces has zero
induced action on $W_k$ for $k\ne j$.
\end{lemma}
\begin{proof}
The coefficient isomorphisms underlying the lifts are, for every
$D$-space $W$,
\[
\begin{aligned}
 \Hom_D(D^2,W)&\xrightarrow{\sim}
       \Hom_F(F\iota,F\otimes_DW),&f&\longmapsto f_F|_{F\iota},\\
 \Hom_D(W,D^2)&\xrightarrow{\sim}
       \Hom_F(F\otimes_DW,F),&f&\longmapsto qf_F
\end{aligned}
\]
in UP, and
\[
 \Hom_D(D,W)\xrightarrow{\sim}\Hom_L(L,W),\quad f\longmapsto f|_L,
 \qquad
 \Hom_D(W,D)\xrightarrow{\sim}\Hom_L(W,L),\quad f\longmapsto\tau f
\]
in DOWN.  The UP identities are the unique expansion of each
coefficient as $a+ub$.  In DOWN the first is determined on the
standard basis, and the second follows from the nondegenerate
pairing $\tau(xy)$; its coefficient matrix in the basis $1,u$ is
$\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$.
All these identities apply entrywise to arbitrary rectangular
multiplicities.  We now verify that the required maps satisfy all
remaining flag and odd-mark equations.

First consider maps in the same odd
group, and let $t$ be its unique
through grade.  A left-active local
$B$-atom has all its entry grades
at or before $t$, as does a
left-active $C$-atom.  Thus every
unflagged map from the bridge at
grade $t$ to it preserves the flag.
Likewise all entry grades of a
right-active $A$- or $B$-atom are
at or after $t$, so its entire
unflagged Hom to the bridge
preserves the flag.  The following
calculations consequently concern
the complete allowed rectangles.

In UP, from a bridge to a
left-active $B$-atom, the action
on the marking is $P+uQ$ in
\eqref{eq:mix:bridge-action},
giving every $F$-matrix.  From
a bridge to a $C$-atom an
arbitrary row block gives
\begin{equation}\label{eq:mix:up-row-column}
 (A,B)\iota_b=A+uB.
\end{equation}
Every coefficient of $F$ has a
unique such expression.  In the
reverse boundary direction,
from a right-active $B$-atom to
the bridge, the quotient action
is again every $P+uQ$.  From an
$A$-atom an arbitrary column
block gives
\[
 q_b\binom AB=uA+B,
\]
again every $F$-rectangle.  All
sizes of $A,B,P,Q$ are the
required source-to-target sizes;
no equality of multiplicities
is imposed.

In DOWN, $B$-to-$B$ maps are
all $L$-matrices, including
those to or from a rank-two
atom.  They give every
$L$-linear rectangle on the
marked forms and on the
coordinatewise quotients
$(D/L)^r$.  A bridge-to-$C$
map is an arbitrary $D$-matrix.
Its values on the standard
$L$-basis of the bridge form
can be prescribed arbitrarily
in the whole $D$-valued target,
so it gives every $L$-linear
rectangle, including targets
of $L$-dimension two per
underlying $D$-coordinate.
For an $A$-to-bridge map,
write the arbitrary $D$-matrix
as $A+uB$ with $L$-entries.
For an input $x_0+ux_1$,
\begin{equation}\label{eq:mix:down-coefficients}
 \tau\bigl((A+uB)(x_0+ux_1)\bigr)
       =Bx_0+Ax_1.
\end{equation}
The independent matrices
$A,B$ give every $L$-linear
map from this ambient
$D$-space to the bridge
quotient.  This proves all
same-odd assertions.

Now take two different odd
groups sharing $E_j$.  An
interval from the right
group starts at $E_j$ and
an interval from the left
group ends there.  By
\eqref{eq:mix:interval-hom}
their whole cross image is
an arbitrary $D$-matrix
supported only at $E_j$.
It is zero at both odd
vertices, and therefore
automatically preserves
their markings.  The same
calculation gives all maps
from a right group to an
even stalk and from that
stalk to a left group.

For UP, if the target is
a bridge, any such ambient
$D$-matrix $C$ gives
\begin{equation}\label{eq:mix:cross-up-target}
 q_bC=uC_{\mathrm{top}}+C_{\mathrm{bottom}}.
\end{equation}
This is every $F$-linear map
on the scalar extension of
the source ambient even
space.  A prescribed map
on the source residual
subspace extends to that
ambient $F$-space; its
coefficients in $1,u$ then
give the required actual
$D$-matrix.  If the source
is a bridge, write
$C=(C_{\mathrm{left}},C_{\mathrm{right}})$.
Then
\begin{equation}\label{eq:mix:cross-up-source}
 C\iota_a=C_{\mathrm{left}}+uC_{\mathrm{right}}.
\end{equation}
A desired map to the target
residual quotient has an
$F$-linear lift to its
ambient even space, and
this formula realizes that
lift.  In particular, for
two bridges an arbitrary
$\Xi=A+uB\in\Mat_{b\times a}(F)$
is realized by
\begin{equation}\label{eq:mix:cross-up-bridges}
 C=\begin{pmatrix}0&0\\A&B\end{pmatrix},
 \qquad q_bC\iota_a=\Xi.
\end{equation}

For DOWN, when the target
is a bridge, formula
\eqref{eq:mix:down-coefficients}
realizes every $L$-linear
map from the ambient
$D$-space to its quotient.
Extend a desired map from
the source residual
subspace $L$-linearly to
the ambient space, and
read off its independent
coefficient matrices
$A,B$.  When the source
is a bridge, prescribe
the images of its
standard $L$-basis to be
representatives of the
desired target quotient
classes.  These images
extend uniquely to a
$D$-linear map on its
ambient $D$-basis.  For
two bridges an arbitrary
$L$-matrix $\Xi$ is
realized simply by
\begin{equation}\label{eq:mix:cross-down-bridges}
 C=u\Xi,\qquad \tau(C|_{L^a})=\Xi.
\end{equation}
These calculations include
rectangles with different
source and target sizes.

For all local summands
together, choose these
blocks independently and
assemble them with the
actual biproduct
inclusions and projections.
Flag and odd-marking
preservation are blockwise,
so this proves the three
whole-group surjections
\eqref{eq:mix:RP}--\eqref{eq:mix:RL}.

Finally the residual
supports of the source
and target of each such
map intersect only at
$E_j$.  For $k\ne j$,
one of their $W_k$-values
is zero.  Hence
\begin{equation}\label{eq:mix:other-residual-zero}
 W_k(f)=0\qquad(k\ne j)
\end{equation}
for every lift $f$ in
the indicated ordinary
Hom. A
same-odd map can still
be nonzero at another
old even coordinate.
For example an UP
bridge-to-$C$ row may
act there, but the
target right residual
is zero because its
marking is full.
\end{proof}

\subsection{Simultaneous even decompositions and the return}

\begin{proposition}[The quadratic terminal]
\label{prop:mix:quadratic-terminal}
The complete subrepresentation category on
the effective short-interval data of
Lemma~\ref{lem:mix:thin-intervals} is finite.
Every one of its objects is an actual
direct sum of objects supported on a
single local even group, a single bridge,
or a zero-residual odd atom.
\end{proposition}
\begin{proof}
Normalize all odd markings using
Lemma~\ref{lem:mix:odd-atoms}.  Retain
all morphisms of this finite ordinary
category.  Decompose the fixed odd
object into the bridge groups, the
groups $P_j$ of atoms with sole
residual support $E_j$, and the
joint-zero group $Z$.  These are actual biproduct summands, even when two different
atoms use copies of the same earlier coefficient object.  Whenever
an earlier nilpotent action comparison is present, first lift this
complete orthogonal idempotent system.  Fullness then lifts every
required map between the chosen corners, so the following
calculations hold in the actual ordinary coefficient algebra.

At row $j$ the remaining datum
is an arbitrary $S$-subspace
\[
 U_j\subseteq W_jR_j\oplus W_jP_j\oplus W_jL_j.
\]
Use graph splitting first for
$W_jR_j$ against
$W_jP_j\oplus W_jL_j$.
Explicitly choose a linear
section of the projection of
$U_j$ to $W_jR_j$, extend its
other component to that whole
space, and subtract this map.
By \eqref{eq:mix:RP} and
\eqref{eq:mix:RL} the required
map lifts to an actual
ordinary morphism
$f:R_j\to P_j\oplus L_j$.
Inside the fixed odd object
put
\begin{equation}\label{eq:mix:true-corner}
 h=i_{P_j\oplus L_j}\,f\,p_{R_j}.
\end{equation}
The summands are disjoint,
so
\begin{equation}\label{eq:mix:true-square-zero}
 p_{R_j}i_{P_j\oplus L_j}=0,
 \qquad h^2=0,\qquad (1-h)^{-1}=1+h.
\end{equation}
Thus the desired graph
operation is an actual
ordinary unit. It splits
$U_j$ into its first
component and a subspace
of $W_jP_j\oplus W_jL_j$.
Use \eqref{eq:mix:PL}
and a second disjoint
summand corner to split
this remaining subspace.
These two operations
make $U_j$ a direct
sum across its three
groups, without requiring
any extra internal
automorphism of $P_j$.

By \eqref{eq:mix:other-residual-zero},
each unit acts as the
identity at all other
residual rows.  Process
every $j$.  A later
operation cannot change
an earlier splitting.

After these operations,
the fixed projections
onto each whole bridge,
each $P_j$, and $Z$
preserve every even
residual subspace.
They already preserve
all odd markings.
Equations
\eqref{eq:mix:even-trace-cotrace}--\eqref{eq:mix:even-residual-sum}
show that the original
even markings are
their full inverse
images, so these
projections preserve
the entire original
subrepresentation.
If $g$ is the product
of the row units, the
projections on the
initial object are
\[
 g^{-1}e_Gg.
\]
They are ordinary
idempotents, mutually
orthogonal, and sum
to the identity.
They give the claimed
actual decomposition.
All cross Hom spaces
between the summands
are retained.

On a single bridge
of multiplicity $n$,
the entire odd
endomorphism ring is
$\Mat_n(S)$ with
identical action on
its two ports by
\eqref{eq:mix:bridge-action}
and its DOWN version.
The remaining data
are two $S$-subspaces
$A,B\subseteq S^n$.
Choose complements of
$A\cap B$ in $A$
and $B$, and a
complement of $A+B$
in the whole space.
They give the four
line types belonging
to neither subspace,
only the first,
only the second,
or both.  The
$S$-linear projectors
are actual bridge
endomorphisms.  Thus
there are four
indecomposable bridge
types.

For a local group
$P_j$, every primitive
has whole own field
$D$ or $S$ by
Lemma~\ref{lem:mix:odd-atoms},
and has nonzero
$W_j$-value.  That
field acts faithfully.
Take the entire
$W_j$-action only
at this terminal
stage.  Its kernel
has zero primitive
diagonal corners and
lies in the finite
categorical radical,
with a multiplicity-
independent nilpotence
exponent.  All its
effective primitive
own corners remain
division rings.

The fixed-shape
hypothesis needed
for Proposition
\ref{prop:mix:schurian}
also holds here.
A fixed sum of the
finitely many odd
atoms has a fixed
earlier lower shape.
Inverse-image
reconstruction of
the even markings
retains that shape
and the fixed odd
markings.  Every
isomorphism between
two such reconstructed
objects preserves
those odd markings,
so it already is
an isomorphism in
the whole normalized
odd category.
The inherited
fixed-shape finiteness
therefore gives
fixed-shape finiteness
for the actual local
one-evaluation category.
Proposition
\ref{prop:mix:schurian}
makes that category
finite, with its
full nilpotent
return included.

There are finitely
many local groups,
bridges, and
zero-residual odd
types.  The actual
decomposition just
proved shows that
their finite lists
generate every
terminal object.
This proves the
proposition.
\end{proof}

To lift the final decomposition through an earlier full nilpotent
action quotient, lift its complete orthogonal family of idempotents.
Equivalently, lift the summands and then lift $f$ between the chosen
corners by fullness. The disjoint-summand identities in
\eqref{eq:mix:true-corner}--\eqref{eq:mix:true-square-zero}
then hold in the original ring. Distinct biproduct positions give
disjoint corners even when their atoms use the same coefficient
object. The original endomorphism rings retain the kernels of the
nilpotent action comparisons.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:subspaces}]
Start with $\NF$ for the original raw-frame category.  Separate
zero-fibre pure coefficient objects and use the full initial action
comparison, whose kernel is uniformly nilpotent on the fixed active
palette.  The native own-layer theorem gives the matched and
unmatched alternatives of Lemma~\ref{lem:mix:unmatched}.  If all
live objects are matched, Theorem~\ref{thm:matched} applies.  The
common characteristic otherwise selects exactly the quadratic or
the cubic case.  Proposition~\ref{prop:mix:cubic} treats the latter
by the threshold order and actual two-group splitting.

In characteristic two, Lemma~\ref{lem:mix:quadratic-order} orders
all unmatched objects, including all fields and both polarities.
The complete flag projectors and splittings at full adjacent crosses give
the finite restriction category of Lemma~\ref{lem:mix:flag-category},
with every cut and every admissible generic atom.  The first image
transpose and exact restriction interval leave the actual matched
upper palette $\mathcal B$, which the second transpose returns as the
lower palette.  The mixed rectangles and
Lemma~\ref{lem:mix:exceptional} give the actual grade windows and
exclude active long generics by Lemma~\ref{lem:mix:windows}.
The second image transpose, with equation
\eqref{eq:mix:second-element-square}, and the reflected annihilator
anti-equivalence carry the problem to the increasing cut category
$\mathcal G_{\rm ref}^{\op}$.  Both finite pure lists are recorded
separately.  Lemma~\ref{lem:mix:image} transports $\NF$ at fixed
shapes using one padded carrier at a time.

At each cut, Lemma~\ref{lem:mix:cut-deletion} uses the already
proved matched theorem and returns a finite actual lower generator.
Every primitive, including a zero evaluation, retains the original
residue $D$.  The natural quotient of
Lemma~\ref{lem:mix:window-natural} remains valid on these generators
and all their ordinary maps.  Full trace and cotrace give precisely
the defects of Lemma~\ref{lem:mix:defect}, with all the overlap maps,
short Hom spaces and long-factor relations described above.
Lemmas~\ref{lem:mix:thin-intervals} and \ref{lem:mix:clones}
then give the whole effective interval category: each primitive
belongs to a single interval in a single homogeneous segment, its whole
active own action is $D$, and the through type at each odd vertex
is unique with unrestricted multiplicity.

Normalize the odd markings by their actual projectors.  The full
port lifts of Lemma~\ref{lem:mix:bridge-rectangles} and the
orthogonal-corner shears of Proposition~\ref{prop:mix:quadratic-terminal}
split every object into local even groups, bridges and zero-residual
groups.  Bridge groups have the four two-subspace line types.  The
local groups have whole division own corners, so
Proposition~\ref{prop:mix:schurian}, including its full prinjective
return, gives a finite list for each.  All segments and all joint-zero
types therefore supply one finite terminal list.

This process terminates on fixed finite upper data.  The initial
unmatched flag category has finitely many atoms.  Each cut step
removes one of its finitely many $D$-cuts; the returned lower list
may grow but creates no new upper label.  Every existing inactive
long value stays zero under restrictions, quotients and summands.
Each odd group is normalized once and each even row is processed
once.  The local terminal classification is a use of
Proposition~\ref{prop:mix:schurian}, with no further subspace
recursion.  These finite counts complete the quadratic branch.

Return through each trace/cotrace interval by its full inverse
image, undo the reflected indexing, and lift through the two full
image comparisons and every whole action comparison.  On the
corresponding pure-free subcategories their uniformly nilpotent
kernels lift the decompositions and reflect isomorphisms.  Adjoining
the separately recorded finite pure lists gives finite generators
of the whole preceding categories.  The two arrow reversals cancel.
For each returned generator its ordinary endomorphism algebra is
the entire algebra of the original commuting-square equations,
including all cross Hom spaces and all maps in the comparison
kernels.  Later bifunctors, in particular $\Ext$, use these actual
generators and their whole endomorphism algebras.

Finally restore the original zero-fibre pure targets.  Any raw
frame $u:U\to V(X)$ splits, by a vector-space complement to
$\ker u$, as its monic image frame and the pure source
$(\ker u,0,0)$.  The latter has the single indecomposable type
$(D,0,0)$.  This proves finite representation type for every raw
frame, with nonmonic maps and pure objects included, and hence for
the full subspace category as asserted.
\end{proof}

% Source: parts/06_global.tex
\section{The global argument}\label{sec:global}

Throughout this section $O$ is a commutative local Artin ring with maximal ideal $\mathfrak m$ and separably closed residue field $k=O/\mathfrak m$, and $A$ is a finite $O$-algebra satisfying $\Nprop$. A brick is a nonzero module whose endomorphism ring is a division ring. A torsion class in $\modu A$ is a full subcategory closed under quotients, extensions and finite direct sums. For any class, use the orthogonals
\begin{align*}
 \mathcal U^\perp&=\{Y:\Hom_A(U,Y)=0\text{ for every }U\in\mathcal U\},\\
 {}^\perp\mathcal U&=\{X:\Hom_A(X,U)=0\text{ for every }U\in\mathcal U\}.
\end{align*}
A full subcategory is wide if it is closed under extensions and under the kernels and cokernels of its morphisms. For a class $\mathcal S$, $\Filt(\mathcal S)$ consists of the modules admitting a finite filtration with factors in $\mathcal S$.

\subsection{A minimal infinite quotient has finitely many bricks}

\begin{lemma}\label{lem:glob:rational-cone}
Let $K\subseteq\mathbb R^n$ be a closed rational polyhedral cone and $q$ a quadratic form with rational coefficients. If $q(v)>0$ for every nonzero $v\in K\cap\mathbb Z^n$, then there is $\epsilon>0$ such that
\[
 q(x)\geq\epsilon\|x\|^2\qquad(x\in K).
\]
\end{lemma}
\begin{proof}
If $K=\{0\}$, take $\epsilon=1$. Suppose $K\ne\{0\}$. Homogeneity gives positivity at every nonzero rational point of $K$, and rational approximation gives nonnegativity on $K$. Suppose $q(x)=0$ for some nonzero $x\in K$. Let $F$ be the smallest face of $K$ containing $x$ and $V$ its linear span. The point $x$ is in the relative interior of $F$. For each $y\in V$, both $x+ty$ and $x-ty$ belong to $F$ for all sufficiently small positive $t$. Writing $b$ for the symmetric polar form of $q$, nonnegativity of
\[
 q(x+ty)=2t b(x,y)+t^2q(y)
\]
for both signs of $t$ gives $b(x,y)=0$. The subspace
\[
 W=\{z\in V:b(z,V)=0\}
\]
is rational, because $V$ and $b$ are rational. Its rational points are dense. A nonzero rational point $z\in W$ sufficiently close to $x$ lies in the relative interior of $F$, and $q(z)=b(z,z)=0$. Clearing denominators contradicts the hypothesis. Thus $q$ is positive on $K\setminus\{0\}$. Its minimum on the compact set $K\cap\{\|x\|=1\}$ is positive, which proves the assertion.
\end{proof}

\begin{proposition}\label{prop:glob:bricks}
Suppose $A$ is representation-infinite and every proper quotient of $A$ is representation-finite. Then $A$ has only finitely many bricks up to isomorphism.
\end{proposition}
\begin{proof}
For a brick $M$, every element of $\mathfrak m$ acts as a nilpotent element of the division ring $\End_A M$, and hence acts as zero. If $\mathfrak mA\ne0$, all bricks are modules over the representation-finite proper quotient $A/\mathfrak mA$, proving the proposition in this case.

Suppose $\mathfrak mA=0$. Then $A$ is a finite-dimensional $k$-algebra. Its radical $J=J(A)$ is nonzero. Choose $s\geq1$ with $J^s\ne0$ and $J^{s+1}=0$, and set $I=J^s$, $B=A/I$. Then $JI=IJ=I^2=0$, so $I$ is naturally a $B$-bimodule. The algebra $B$ is representation-finite. Let $X_1,\ldots,X_t$ represent its indecomposables, and let $S_1,\ldots,S_r$ represent its simple modules. Set $D_i=\End_B S_i$.

For a module $M$, the exact sequence
\begin{equation}\label{eq:glob:canonical-I}
 0\longrightarrow IM\longrightarrow M\longrightarrow M/IM\longrightarrow0
\end{equation}
has a semisimple lower term and a $B$-module upper term. Write these terms as
\[
 X=\bigoplus_{j=1}^t X_j^{u_j},\qquad
 Y=\bigoplus_{i=1}^r S_i^{v_i}.
\]
For an extension $\xi:0\to Y\to M\to X\to0$, multiplication induces
\[
 \rho(\xi):I\otimes_B X\longrightarrow Y,
 \qquad a\otimes x\longmapsto a\widetilde x,
\]
where $\widetilde x$ is a lift of $x$. This is independent of the lift since $IY=0$. It is $B$-linear, and it depends linearly on $\xi$: pushouts, pullbacks and the fiber-product description of the Baer sum give addition and scalar multiplication of the displayed map. Its image is $IM$. Thus the extension has the canonical form \eqref{eq:glob:canonical-I} exactly when $\rho(\xi)$ is surjective.

Put
\[
 V_{ij}=\im\bigl[\Ext_A^1(X_j,S_i)
       \xrightarrow{\rho}\Hom_B(I\otimes_B X_j,S_i)\bigr],
 \qquad c_{ij}=\dim_{D_i}V_{ij}.
\]
These are left $D_i$-spaces by postcomposition. Since $JI=0$, the source $I\otimes_B X$ is semisimple. The $i$th row space of $\rho(\xi)$ is a direct sum of the spaces $V_{ij}^{u_j}$. A map to $S_i^{v_i}$ is onto exactly when its $v_i$ component rows are $D_i$-linearly independent. Each of these rows can be chosen independently and lifted to the corresponding extension class. Consequently the locus of canonical extensions is nonempty exactly when
\begin{equation}\label{eq:glob:feasible-cone}
 u_j,v_i\geq0,
 \qquad v_i\leq\sum_j c_{ij}u_j\quad(1\leq i\leq r).
\end{equation}
When nonempty, it is an open subset of the whole $k$-space $\Ext_A^1(X,Y)$, since surjectivity is a rank condition.

The middle terms for fixed $(u,v)$ have one fixed $k$-dimension. By $\Nprop$ they have finitely many isomorphism classes. Every isomorphism between these middle terms preserves $IM$, and therefore induces isomorphisms of both endpoints. Conversely, endpoint isomorphisms identifying extension classes lift to an isomorphism of the middle terms. Thus the canonical extension locus has finitely many orbits under $\Aut_B(X)\times\Aut_B(Y)$. The common central $k^\times$ stabilizes every class. Lemma~\ref{lem:orbit-dimension} gives
\begin{equation}\label{eq:glob:q}
 q(u,v)=\dim_k\End_B(X)+\dim_k\End_B(Y)
                  -\dim_k\Ext_A^1(X,Y)\geq1
\end{equation}
at every nonzero integral shape satisfying \eqref{eq:glob:feasible-cone}. Additivity of $\Hom$ and $\Ext^1$ makes $q$ an integral quadratic form. The inequalities \eqref{eq:glob:feasible-cone} define a rational polyhedral cone $K$. Lemma~\ref{lem:glob:rational-cone} yields $q(u,v)\geq\epsilon\|(u,v)\|^2$ on $K$.

For a canonical extension $\xi$, the kernel of
\[
 \End_B(X)\oplus\End_B(Y)\longrightarrow\Ext_A^1(X,Y),
 \qquad (a,b)\longmapsto b_*\xi-a^*\xi,
\]
is the space of endpoint pairs which lift to middle endomorphisms. This follows directly from the pullback-pushout description of equality of extension classes. Its dimension is at least $q(u,v)$, and $\End_A(M)$ maps onto it. Therefore
\[
 \epsilon\|(u,v)\|^2\leq q(u,v)\leq\dim_k\End_A(M).
\]
If $M$ is a brick and $0\ne m\in M$, evaluation $f\mapsto f(m)$ embeds $\End_A(M)$ into $M$: a nonzero $f$ is invertible and cannot kill $m$. The fixed finite endpoint lists give a constant $C$ with $\dim_k M\leq C\|(u,v)\|$. It follows that $\|(u,v)\|\leq C/\epsilon$ for every brick. Their dimensions are bounded, so $\Nprop$ gives finitely many bricks.
\end{proof}

\subsection{The wide category of a torsion cover}

For a torsion class $\mathcal U$ and a finite module $M$, its torsion submodule $t_{\mathcal U}M$ is the sum of the submodules of $M$ which belong to $\mathcal U$. This sum is finite and belongs to $\mathcal U$: sums are quotients of finite direct sums. Its quotient belongs to $\mathcal U^\perp$. Indeed, the inverse image of a nonzero image of a map $U\to M/t_{\mathcal U}M$ would be an extension of two objects of $\mathcal U$, contradicting maximality. Every module map preserves these torsion submodules.

\begin{lemma}\label{lem:glob:brick-filtration}
If $S$ is a brick, then $\Filt(S)$ is a full wide subcategory of $\modu A$.
\end{lemma}
\begin{proof}
First consider a nonzero map $a:S\to Z$ with $Z$ filtered by $S$. Choose a last step $0\to Z'\to Z\xrightarrow{p}S\to0$. If $pa\ne0$, it is invertible, so $a$ is a split monomorphism with cokernel isomorphic to $Z'$. If $pa=0$, apply induction to $S\to Z'$; it is monic and its cokernel is filtered. The cokernel of $a$ is then an extension of $S$ by that filtered cokernel. This proves that every such $a$ is monic with filtered cokernel.

Dually, a nonzero map $b:Z\to S$ is epic with filtered kernel. Explicitly, restrict it to the first $S$ in a filtration of $Z$. A nonzero restriction is invertible and splits off that factor. A zero restriction makes $b$ factor through the quotient; induction then expresses its kernel as an extension of the first $S$ by a filtered module.

Now let $f:X\to Y$ be a morphism between filtered modules, and choose a first factor $S\subseteq X$. If $f|_S=0$, pass to $X/S$. Induction gives filtered image and cokernel, and the kernel of $f$ is an extension of the kernel of the induced map by $S$. If $f|_S\ne0$, the first paragraph identifies $S$ with a submodule $f(S)$ whose quotient in $Y$ is filtered. Apply induction to $X/S\to Y/f(S)$. The snake lemma identifies its kernel and cokernel with those of $f$; the image of $f$ is an extension of the image of the induced map by $f(S)$. This proves closure under kernels, images and cokernels. Closure under extensions follows by concatenating filtrations.
\end{proof}

\begin{lemma}\label{lem:glob:torsion-cover}
If $A$ has finitely many bricks, its lattice of torsion classes is finite. For every cover $\mathcal U\lessdot\mathcal V$ in the lattice of torsion classes of $\modu A$, one has
\[
 \mathcal W=\mathcal V\cap\mathcal U^\perp=\Filt(S)
\]
for a brick $S$, and $\mathcal W$ is a full wide category with one simple object.
\end{lemma}
\begin{proof}
A torsion class is generated under extensions by the bricks it contains. To prove this, induct on module length. Decomposable objects reduce to their summands, which are quotients. If an indecomposable $M$ is not a brick, choose a nonzero nonunit $f\in\End M$. Its image and cokernel are nonzero proper quotients of $M$, and
\[
 0\longrightarrow\im f\longrightarrow M\longrightarrow\coker f\longrightarrow0
\]
completes the induction. A finite set of bricks has only finitely many subsets, so there are finitely many torsion classes.

For a cover, $\mathcal W$ contains a nonzero module: take the nonzero quotient $M/t_{\mathcal U}M$ of $M\in\mathcal V\setminus\mathcal U$. Choose $S\in\mathcal W$ of smallest positive ordinary length. An image of an endomorphism of $S$ is both a quotient of $S$, hence in $\mathcal V$, and a submodule of $S$, hence in $\mathcal U^\perp$. Minimality makes every nonzero endomorphism invertible. Thus $S$ is a brick. Every proper quotient of $S$ belongs to $\mathcal U$, since its nonzero $\mathcal U$-torsion-free quotient would contradict the choice of $S$.

The class $\mathcal V\cap{}^\perp S$ is a torsion class containing $\mathcal U$ and excluding $S$. The cover property makes it equal to $\mathcal U$. It follows that every nonzero object of $\mathcal W$ has a nonzero map to $S$. Also $\Filt(\mathcal U\cup\{S\})$ is quotient-closed: the image filtration of a quotient has factors which are quotients of objects of $\mathcal U$ or of $S$, and each such factor belongs to $\mathcal U\cup\{S\}$. This torsion class properly contains $\mathcal U$ and is contained in $\mathcal V$. Therefore
\begin{equation}\label{eq:glob:cover-filtration}
 \mathcal V=\Filt(\mathcal U\cup\{S\}).
\end{equation}

We prove $\mathcal W\subseteq\Filt(S)$ by induction on ordinary length. In a last step $0\to N\to M\to C\to0$ of \eqref{eq:glob:cover-filtration}, with $M\in\mathcal W$, the module $N$ belongs to $\mathcal W$ and is filtered by $S$ by induction. If $C=S$, the assertion follows. Suppose $C\in\mathcal U$. Choose a nonzero $a:M\to S$. Its restriction to $N$ is nonzero, since otherwise $a$ would factor through $C$ and $\Hom_A(C,S)=0$. Lemma~\ref{lem:glob:brick-filtration} makes $a|_N$ epic with filtered kernel $K$. Put $H=\ker a$. The snake lemma gives $0\to K\to H\to C\to0$, so $H\in\mathcal V$; as a submodule of $M$, it belongs to $\mathcal U^\perp$. Its shorter length gives $H\in\Filt(S)$ by induction, and $0\to H\to M\to S\to0$ finishes the proof. The reverse inclusion follows from extension closure. Lemma~\ref{lem:glob:brick-filtration} proves wideness, and an $S$-filtration shows that $S$ is its unique simple object.
\end{proof}

\subsection{A finite injective cogenerator}

\begin{lemma}\label{lem:glob:finite-cogenerator}
Let $\mathcal U\lessdot\mathcal V$ be a torsion cover with $\mathcal U$ finite, and put $\mathcal W=\mathcal V\cap\mathcal U^\perp$. Then $\mathcal W$ has a finite injective cogenerator and is equivalent, as an $O$-linear abelian category, to $\modu R$ for a local Artin $O$-algebra $R$.
\end{lemma}
\begin{proof}
Write $\mathcal U=\add M_0$. A finite list of $O$-generators of $\Hom_A(A,M_0)$ gives a left $\mathcal U$-approximation $A\to M_0^n$: every map from $A$ to an object of $\mathcal U$ factors through it. Choose a left-minimal such approximation $f:A\to P$. To obtain minimality, if $ef=f$ for a noninvertible endomorphism $e$ of the target, use its Fitting decomposition. The nilpotent summand of $e$ has zero component of $f$ and can be deleted. Length decreases at each deletion.

The module $P$ is Ext-projective in $\mathcal U$. For an extension $0\to T\to E\xrightarrow{v}P\to0$ with $T\in\mathcal U$, projectivity of $A$ lifts $f$ to $a:A\to E$. Since $E\in\mathcal U$, write $a=bf$ for $b:P\to E$. Then $vb f=f$, so $vb$ is invertible by left minimality and $b(vb)^{-1}$ splits $v$.

Take a minimal projective presentation
\[
 P_1\xrightarrow{d}P_0\xrightarrow{p}P\longrightarrow0,
 \qquad K=\ker d\subseteq J(A)P_1.
\]
For $T\in\mathcal U$ and $a:P_1\to T$, put $L=a(K)$. The induced map $P_1\to T/L$ kills $K$ and hence factors through $\im d$. Since $T/L\in\mathcal U$ and $\Ext_A^1(P,T/L)=0$, it extends to $P_0$. Lift this extension through $T\twoheadrightarrow T/L$ using projectivity of $P_0$, obtaining $h:P_0\to T$. For $b=a-hd$ one has
\[
 b(P_1)=L=b(K)\subseteq J(A)b(P_1)=J(A)L.
\]
Nakayama's lemma gives $L=0$ and $a=hd$. Thus $\Hom_A(P_0,T)\to\Hom_A(P_1,T)$ is onto for every $T\in\mathcal U$.

Choose $g:A\to P_0$ with $pg=f$. The map
\[
 \Hom_A(P_0,T)\longrightarrow
 \Hom_A(P_1,T)\oplus\Hom_A(A,T),
 \qquad h\longmapsto(hd,hg)
\]
is onto. Indeed, solve its first component by the preceding paragraph; the remaining map $A\to T$ factors through $f$, and adding a map $tp:P_0\to T$ corrects the second component without changing the first. Apply the duality \eqref{eq:nakayama-duality} and define
\begin{equation}\label{eq:glob:Q}
 Q=\ker\bigl[(\nu d,\nu g):\nu P_1\oplus\nu A\longrightarrow\nu P_0\bigr],
 \qquad q:Q\longrightarrow\nu A.
\end{equation}
Here $q$ is the restriction of the second projection. The surjectivity just proved makes
\[
 \Hom_A(T,\nu P_1\oplus\nu A)\longrightarrow\Hom_A(T,\nu P_0)
\]
injective. Therefore $Q\in\mathcal G:=\mathcal U^\perp$.

For $Y\in\mathcal G$, $\Hom_A(P,Y)=0$ implies that $\Hom_A(P_0,Y)\to\Hom_A(P_1,Y)$ is injective. Its dual is the surjection $\Hom_A(Y,\nu P_1)\to\Hom_A(Y,\nu P_0)$. Given $a:Y\to\nu A$, choose $b:Y\to\nu P_1$ with $(\nu d)b=-(\nu g)a$. The pair $(b,a)$ factors through $Q$ and lifts $a$ along $q$. Thus $q$ is a finite right $\mathcal G$-approximation of $\nu A$.

Delete Fitting summands on which $q$ vanishes to obtain a right-minimal approximation $q_0:Q_0\to\nu A$. The class $\mathcal G$ is closed under submodules and extensions. For $0\to Q_0\xrightarrow{i}E\to Y\to0$ with $Y\in\mathcal G$, injectivity of $\nu A$ extends $q_0$ to $a:E\to\nu A$. Write $a=q_0b$ by approximation. Then $q_0bi=q_0$, so $bi$ is invertible and the extension splits. Consequently $\Ext_A^1(\mathcal G,Q_0)=0$. Every $Y\in\mathcal G$ embeds into a finite sum of copies of $\nu A$. Factor its component maps through $q_0$; the resulting map $Y\to Q_0^n$ is still injective. Thus $Q_0$ is a finite relative injective cogenerator of $\mathcal G$.

Put $J_0=t_{\mathcal V}Q_0$. This is an object of $\mathcal W$, and $Q_0/J_0\in\mathcal V^\perp$. For $Y\in\mathcal W$, the exact sequence
\[
 \Hom_A(Y,Q_0/J_0)\longrightarrow\Ext_A^1(Y,J_0)
                         \longrightarrow\Ext_A^1(Y,Q_0)
\]
has both outer terms zero. Hence $J_0$ is injective in $\mathcal W$. Each component of an embedding $Y\hookrightarrow Q_0^n$ has image a quotient of $Y\in\mathcal V$, so it lands in $J_0$. This gives $Y\hookrightarrow J_0^n$; its cokernel lies in the wide category $\mathcal W$. Therefore $J_0$ is a finite injective cogenerator of $\mathcal W$.

The dual category $D_O\mathcal W$ has the finite projective generator $P_*=D_OJ_0$. Every object has a presentation by finite sums of $P_*$, since the kernels remain in this wide category. The functor $\Hom(P_*,-)$ is exact and faithful. A homomorphism of its values lifts on the finite free presentations and descends through the cokernels, proving fullness. Conversely, a finite presentation over $\End(P_*)^{\op}$ is realized by the cokernel of the corresponding map between sums of $P_*$. This proves essential surjectivity. Dualizing once more realizes $\mathcal W$ as the finite-module category of an Artin $O$-algebra. It has one simple object by Lemma~\ref{lem:glob:torsion-cover}; passing to its basic algebra makes that algebra local.
\end{proof}

\begin{lemma}\label{lem:glob:chain-ring}
Under the hypotheses of Lemma~\ref{lem:glob:finite-cogenerator}, the category $\mathcal W$ is finite.
\end{lemma}
\begin{proof}
Let $S$ be its simple object, $D=\End_A S$, and $E=\Ext_A^1(S,S)$. Since $\mathcal W$ is full and extension-closed, this is also its intrinsic extension space. Central elements of $\mathfrak m$ act as nilpotents in the division ring $D$ and hence kill $S$. Their endpoint action on $E$ is consequently zero. Thus $D$ and $E$ are finite $k$-spaces. Write $d=\dim_kD$ and $e=\dim_kE$.

A nonsplit $S$-by-$S$ extension has a unique simple subobject in $\mathcal W$. Two distinct simple subobjects would have zero intersection and their sum would be the whole object, splitting the extension. It follows that its middle term is indecomposable and every ordinary isomorphism of middle terms preserves this subobject. The nonzero classes in $E$, modulo $D^\times\times D^\times$, are therefore precisely the ordinary isomorphism classes of such middle terms. They all have $O$-length $2\ell_O(S)$, so $\Nprop$ gives finitely many orbits. The central subgroup $k^\times$ stabilizes each class. If $E\ne0$, Lemma~\ref{lem:orbit-dimension} gives
\[
 e\leq 2d-1.
\]
The dimensions of $E$ on either division-ring side are integers and $e$ is $d$ times either dimension. Hence each is at most one; this also holds if $E=0$.

Use the local Artin algebra $R$ of Lemma~\ref{lem:glob:finite-cogenerator}, and write $\mathfrak r=J(R)$, $\Delta=R/\mathfrak r$. Applying $\Hom_R(-,\Delta)$ to the projective cover $R\twoheadrightarrow\Delta$ gives
\[
 \Ext_R^1(\Delta,\Delta)
       \simeq\Hom_\Delta(\mathfrak r/\mathfrak r^2,\Delta).
\]
The restriction map from $\Hom_R(R,\Delta)$ is zero because $\mathfrak r$ kills $\Delta$. It follows that $\mathfrak r/\mathfrak r^2$ has left $\Delta$-dimension at most one. The nilpotent central ideal $\mathfrak mR$ lies in $\mathfrak r$, so $\mathfrak m$ annihilates $\mathfrak r/\mathfrak r^2$. Its right dimension is therefore the same, by taking dimensions over the common central field $k$. If it is zero, Nakayama gives $\mathfrak r=0$. Otherwise choose $x\in\mathfrak r\setminus\mathfrak r^2$. Nakayama on the two sides gives
\[
 \mathfrak r=Rx=xR,
 \qquad \mathfrak r^i=Rx^i=x^iR\quad(i\geq0).
\]
If $z\in\mathfrak r^i\setminus\mathfrak r^{i+1}$, write $z=ax^i=x^ib$. Both $a$ and $b$ are units, because a nonunit would put $z$ in $\mathfrak r^{i+1}$. Thus every element of valuation at least $i$ is a left and a right multiple of $z$. Choosing an element of least valuation in a nonzero one-sided ideal proves that the ideal equals $\mathfrak r^i$.

Every finite $R$-module has a finite presentation. Its matrix can be diagonalized by invertible row and column operations: choose a nonzero entry of least valuation, move it to the first diagonal position, clear its column by left divisibility, and clear its row by right divisibility. The second operation preserves the cleared column. Repeat on the remaining matrix. The cokernel is a direct sum of modules $R/\mathfrak r^i$, with the free module included by taking $i$ equal to the nilpotence index of $\mathfrak r$. These modules are uniserial because their submodules form a chain, and there are only finitely many of them. This proves that $\modu R$, and therefore $\mathcal W$, is finite.
\end{proof}

% Source: parts/06b_global_return.tex
\subsection{Extension images for a torsion cover}

Let $\mathcal C$ and $\mathcal B$ be finite additive $O$-linear categories. Here finite means that there are only finitely many isomorphism classes of indecomposable objects, and all morphism modules have finite $O$-length. Let
\[
 H:\mathcal C\times\mathcal B^{\op}\longrightarrow\modu O
\]
be an additive $O$-balanced bifunctor. Write $H_X=H(X,-)$. Define $\mathcal S_{\mathcal C}(H)$ to have objects $(X,Z)$, where $X\in\mathcal C$ and $Z$ is an additive subfunctor of $H_X$. A morphism $(X,Z)\to(X',Z')$ is a morphism $f:X\to X'$ such that $H(f,-)Z\subseteq Z'$. These are all the morphisms. The category is Hom-finite and idempotent complete: an idempotent on $X$ decomposes both $H_X$ and its invariant subfunctor $Z$ into its image and kernel.

\begin{lemma}\label{lem:glob:cover-image}
Let $\mathcal U\lessdot\mathcal V$ be a torsion cover in $\modu A$, and suppose that $\mathcal U$ and $\mathcal W=\mathcal V\cap\mathcal U^\perp$ are finite. Put $H(X,Y)=\Ext_A^1(Y,X)$ for $X\in\mathcal U$ and $Y\in\mathcal W$. There is a full dense functor
\[
 F:\mathcal V\longrightarrow\mathcal S_{\mathcal U}(H)
\]
whose kernel is the ideal of maps factoring through $\mathcal W$. If $A$ satisfies $\Nprop$, then $\mathcal S_{\mathcal U}(H)$ has only finitely many isomorphism classes over each fixed lower object $X$. If $\mathcal S_{\mathcal U}(H)$ is finite, then $\mathcal V$ is finite.
\end{lemma}
\begin{proof}
For $M\in\mathcal V$, its torsion sequence is
\begin{equation}\label{eq:glob:torsion-sequence}
 0\longrightarrow X=t_{\mathcal U}M\longrightarrow M
   \longrightarrow Y\longrightarrow0,
 \qquad X\in\mathcal U,\quad Y\in\mathcal W.
\end{equation}
Every morphism of middle terms preserves the submodules $t_{\mathcal U}M$ and hence induces maps on both endpoints. If $\xi\in\Ext_A^1(Y,X)$ is the class of this sequence, Yoneda gives a natural transformation
\[
 p_\xi:\mathcal W(-,Y)\longrightarrow H_X,
 \qquad a\longmapsto a^*\xi.
\]
Set $F(M)=(X,\im p_\xi)$ and let $F$ retain the induced lower map. The equality $f_*\xi=g^*\xi'$ for a morphism of extensions proves that this defines a functor.

Choose an additive generator $G$ of $\mathcal W$. Evaluation at $G$ identifies additive contravariant functors on $\mathcal W=\add G$ with modules over the finite ring $\End_A(G)$, with the side determined by precomposition. In particular, representable functors are projective and every finite functor is an epimorphic image of $\mathcal W(-,G^b)$ for some integer $b$. Suppose that $f:X\to X'$ carries $\im p_\xi$ into $\im p_{\xi'}$. The composite
\[
 \mathcal W(-,Y)\xrightarrow{p_\xi}\im p_\xi
  \xrightarrow{H(f,-)}\im p_{\xi'}
\]
lifts through the epimorphism $\mathcal W(-,Y')\to\im p_{\xi'}$. Yoneda identifies the lift with a map $g:Y\to Y'$. It says exactly that $f_*\xi=g^*\xi'$, so an ordinary morphism of the two short exact sequences exists. Thus $F$ is full. Conversely, for a finite subfunctor $Z\subseteq H_X$, choose an epimorphism $\mathcal W(-,Y)\to Z$. Its composite into $H_X$ is $p_\xi$ for some $\xi\in\Ext_A^1(Y,X)$. Its middle term belongs to $\mathcal V$, and its torsion submodule is exactly $X$: any map from an object of $\mathcal U$ into that middle term has zero composite into $Y$. This proves density.

If $F(h)=0$, then $h:M\to M'$ vanishes on $X$, so it factors through the actual quotient $Y\in\mathcal W$ in \eqref{eq:glob:torsion-sequence}. Conversely, a map factoring through $\mathcal W$ vanishes on $X$ because $\Hom_A(\mathcal U,\mathcal W)=0$. Hence $\ker F=[\mathcal W]$. Removing the direct summands in $\mathcal W$ does not change the image object. On the full subcategory of modules with no such summand, Lemma~\ref{lem:finite-object-ideal} makes this kernel nilpotent. Lemma~\ref{lem:nilpotent-comparison} then reflects isomorphisms and indecomposability. Since $\mathcal W$ itself is finite, finiteness of the target implies finiteness of $\mathcal V$.

For the assertion over a fixed $X$, let $b_X=\ell_O H_X(G)$. Every submodule $Z(G)\subseteq H_X(G)$ is generated by at most $b_X$ elements as an $O$-module, hence also as an $\End_A(G)$-module. Pad a generating list by zero elements to length $b_X$. It gives an epimorphism from the single representable functor $\mathcal W(-,G^{b_X})$ onto $Z$. Thus every image object over $X$ is represented by an ordinary extension whose middle term has the fixed length
\begin{equation}\label{eq:glob:padded-length}
             \ell_O X+b_X\ell_O G.
\end{equation}
Property $\Nprop$ implies that only finitely many modules have this length: an indecomposable summand has bounded length, and there are only finitely many multiplicity vectors with bounded total length. Isomorphic middle terms have isomorphic canonical torsion sequences and hence isomorphic image objects. This proves the assertion.
\end{proof}

\subsection{Successive upper cuts}

\begin{proposition}\label{prop:glob:outer-finiteness}
Let $\mathcal B$ be a finite wide subcategory of $\modu A$, let $\mathcal C$ be a finite additive $O$-linear category, and let $H:\mathcal C\times\mathcal B^{\op}\to\modu O$ be a finite $O$-balanced bifunctor. Suppose that $\mathcal S_{\mathcal C}(H)$ has only finitely many isomorphism classes over each fixed object of $\mathcal C$. Then $\mathcal S_{\mathcal C}(H)$ is finite.
\end{proposition}
\begin{proof}
List the indecomposable objects of $\mathcal B$ as $B_1,\ldots,B_t$ in nondecreasing order of their ordinary $A$-length. At step $r$, use the quotient
\[
 \mathcal B^{(r)}=\mathcal B/[B_1,\ldots,B_{r-1}]
\]
and remove the objects already killed. The ideal on the retained objects is contained in the categorical radical. Indeed, its diagonal entry could be a unit only if a retained indecomposable were a summand of a sum of previously removed indecomposables; this contradicts Krull--Schmidt. Every off-diagonal entry between distinct indecomposables is radical. This ideal is nilpotent, so the retained primitive idempotents and indecomposable labels are unchanged.

A nonunit endomorphism of $B_r$ factors through its proper image. Since $\mathcal B$ is wide, this image belongs to $\mathcal B$, and every indecomposable summand of the image has smaller length than $B_r$. It has therefore been removed. Consequently the entire endomorphism ring of $B_r$ in $\mathcal B^{(r)}$ is
\begin{equation}\label{eq:glob:division-upper}
 D_r=\End_A(B_r)/J(\End_A(B_r)).
\end{equation}
By Lemma~\ref{lem:division-fields}, $D_r$ is a finite purely inseparable field extension of $k=O/\mathfrak m$.

We construct finite lower categories $\mathcal C_r$ and finite bifunctors
\[
 H_r:\mathcal C_r\times(\mathcal B^{(r)})^{\op}
        \longrightarrow\modu O,
 \qquad (\mathcal C_1,H_1)=(\mathcal C,H),
\]
and equivalences between their subfunctor categories. Assume the construction has reached step $r$ and retains the asserted finiteness over each fixed lower object. Put $U=B_r$ and $V_r(X)=H_r(X,U)$. The right action of $D_r$ from the second variable makes $V_r(X)$ a finite-dimensional $D_r$-space; the central $O$-action factors through $k$, and every lower map acts $D_r$-linearly.

For a $D_r$-subspace $L\subseteq H_r(X,U)$ define
\begin{align}
 T_L(Y)&=\sum_{a:Y\to U}H_r(X,a)L,\label{eq:glob:trace}\\
 Q_L(Y)&=\bigcap_{b:U\to Y}H_r(X,b)^{-1}L.
       \label{eq:glob:cotrace}
\end{align}
The sums and intersections are taken inside the finite-length module $H_r(X,Y)$, so they define finite subfunctors. For $a:Y\to U$ and $b:U\to Y$, the composite of the two induced maps on $H_r(X,U)$ is the action of $ab\in D_r$. Since this action preserves $L$, one has $T_L\subseteq Q_L$. Evaluation at $U$, including the identity map, gives
\[
                  T_L(U)=L=Q_L(U).
\]

Let $\mathcal C_{r+1}$ be the category of all pairs $(X,L)$ with these $D_r$-subspaces, with every lower morphism preserving the subspace. The trace assignment $(X,L)\mapsto(X,T_L)$ is a full embedding into $\mathcal S_{\mathcal C_r}(H_r)$: preservation of $L$ preserves every summand in \eqref{eq:glob:trace}, and evaluation at $U$ proves the converse. Hence it has finitely many isomorphism classes over each fixed $X$. The corresponding raw map category also has finitely many classes for each fixed source dimension and lower object. To see this, split a map $D_r^n\to V_r(X)$ as its zero source kernel and a monomorphism onto its image. The kernel dimension has only $n+1$ possible values, and the nonzero part is classified by the subspace object. The finite subspace theorem, Theorem~\ref{thm:subspaces}, now shows that $\mathcal C_{r+1}$ is finite. The monomorphism category is closed under direct summands; idempotents split by taking their images on $X$ and on $L$.

Define
\[
 H_{r+1}((X,L),Y)=Q_L(Y)/T_L(Y).
\]
It remains to check both the equivalence and the orbit condition for this new problem. If $Z\subseteq H_r(X,-)$ and $L=Z(U)$, subfunctoriality gives $T_L\subseteq Z\subseteq Q_L$. Conversely, the inverse image of any subfunctor of $Q_L/T_L$ has value exactly $L$ at $U$. Quotient and inverse image are inverse constructions on objects:
\[
 (X,Z)\longleftrightarrow
           \bigl((X,L),Z/T_L\bigr),\qquad L=Z(U).
\]
They also preserve every morphism. If $f$ preserves $Z$, evaluation at $U$ shows that it preserves $L$, and it induces a map preserving $Z/T_L$. Conversely, suppose that $f$ preserves $L$ and the residual subfunctor. The first condition sends $T_L$ into $T_{L'}$ and $Q_L$ into $Q_{L'}$. The second says that the image of $Z$ is contained in $Z'+T_{L'}=Z'$. Thus the same actual lower map is a morphism in the old problem. The compositions in the two categories are identical.

For a fixed new lower object $(X,L)$, an old isomorphism between two corresponding subfunctors already carries $L$ onto $L$, by evaluation at $U$. Therefore restriction to $(X,L)$ does not split any old isomorphism class, and finiteness over each fixed new lower object follows. Finally $H_{r+1}((X,L),U)=0$. Every map factoring through $U$ acts as zero, so $H_{r+1}$ descends to $\mathcal B^{(r+1)}$. It remains finite and $O$-balanced. This completes the induction step.

There are exactly $t$ upper cuts. At the end the upper category is zero, so its subfunctor category is the finite lower category $\mathcal C_{t+1}$. The successive equivalences prove the proposition.
\end{proof}

\subsection{Proof of the finite-length criterion}

\begin{proof}[Proof of Theorem~\ref{thm:N-finite}]
Suppose that an algebra satisfying $\Nprop$ is representation-infinite. Among its representation-infinite quotients choose $B$ of least $O$-length. Inflation preserves all module homomorphisms, indecomposability and $O$-length, so $B$ satisfies $\Nprop$. Every proper quotient of $B$ is representation-finite. Proposition~\ref{prop:glob:bricks} shows that $B$ has finitely many bricks. Lemma~\ref{lem:glob:torsion-cover} then gives a finite torsion lattice. Choose a saturated chain from zero to $\modu B$ and let $\mathcal V$ be its first representation-infinite member. Its predecessor $\mathcal U$ is finite, and $\mathcal U\lessdot\mathcal V$. The category $\mathcal W=\mathcal V\cap\mathcal U^\perp$ is finite by Lemmas~\ref{lem:glob:finite-cogenerator} and~\ref{lem:glob:chain-ring}. Lemma~\ref{lem:glob:cover-image} gives finiteness over every fixed lower object for the extension-image problem associated with this cover. Proposition~\ref{prop:glob:outer-finiteness} makes that problem finite, and the last assertion of Lemma~\ref{lem:glob:cover-image} makes $\mathcal V$ finite. This is a contradiction.
\end{proof}

\section{Separable descent}
\label{sec:descent}

Throughout this section, $(O,\mathfrak m,k)$ is a commutative Artinian
local ring and $A$ is a nonzero finite $O$-algebra, with central
$O$-action. All finite modules are left modules. We write
\[
 \operatorname{endol}_A(M)=\ell_{\End_A(M)}(M),
\]
where the full endomorphism ring acts by evaluation. For a finite
$A$-module this length is finite: the scalar action of $O$ lies in
$\End_A(M)$, so a chain of endomorphism-invariant submodules is a chain
of $O$-submodules.

We say that $A$ satisfies $\mathrm{BF}$ if, for every integer $n$, there
are only finitely many isomorphism classes of finite indecomposable
$A$-modules of ordinary composition length at most $n$. We say that
$A$ satisfies $\mathrm{ED}$ if the corresponding assertion holds with
endolength at most $n$. In either definition, one may equivalently ask
for finiteness at each exact length. These conditions concern ordinary
module isomorphisms and the full ordinary endomorphism rings.

\subsection{Length and finite separable extensions}

Put $c=\ell_O(A)$. Every simple $A$-module is a quotient of $A$, and
therefore has $O$-length between $1$ and $c$. Applying additivity to an
$A$-composition series gives
\begin{equation}\label{eq:desc-length-comparison}
 \ell_A(M)\ \leq\ \ell_O(M)\ \leq\ c\,\ell_A(M)
 \qquad(M\in\modu A).
\end{equation}
Consequently $\mathrm{BF}$ is equivalent to finiteness of the
indecomposable isomorphism classes of each bounded $O$-length. By
Krull--Schmidt, it is also equivalent to finiteness of all module
isomorphism classes of each bounded $O$-length; see
\cite[Chapter~II, \S2, Theorem~2.2]{ARS1995}.

\begin{lemma}\label{lem:desc-corner}
Let $E$ be a ring, let $V$ be a left $E$-module of finite length, and
let $e\in E$ be an idempotent. Then
\[
 \ell_{eEe}(eV)\leq\ell_E(V).
\]
In particular, if $N$ is an ordinary direct summand of an $A$-module
$M$ of finite endolength, then
$\operatorname{endol}_A(N)\leq\operatorname{endol}_A(M)$.
\end{lemma}
\begin{proof}
The functor $V\mapsto eV$ from left $E$-modules to left $eEe$-modules
is exact. If $S$ is simple and $0\ne v\in eS$, then $Ev=S$ and
\[
 eS=eEv=eEev.
\]
Thus $eS$ is either zero or simple over $eEe$. Applying $e(-)$ to a
composition series of $V$ proves the inequality. For the last
assertion, take $E=\End_A(M)$ and let $e$ be the projection onto $N$.
Restriction gives $eEe\simeq\End_A(N)$, with its evaluation action on
$eM=N$. This applies to every ordinary summand, without any condition
that its projection commute with additional scalar actions.
\end{proof}

Choose a separable closure $k^{\mathrm{sep}}$ of $k$ and the associated
strict henselization $O^{\mathrm{sh}}$. Put
\[
 A^{\mathrm{sh}}=O^{\mathrm{sh}}\otimes_O A.
\]
We record the properties of this extension needed below.

\begin{lemma}\label{lem:desc-strict-henselization}
The ring $O^{\mathrm{sh}}$ is an Artinian local ring with maximal
ideal $\mathfrak mO^{\mathrm{sh}}$ and residue field
$k^{\mathrm{sep}}$. It is a filtered union of finite local \emph{\'etale}
$O$-algebras $O_i$, with residue fields the finite separable
extensions $k_i/k$ in $k^{\mathrm{sep}}$. Each $O_i$ is finite free
over $O$, has maximal ideal $\mathfrak mO_i$, and
$O_i\longrightarrow O^{\mathrm{sh}}$ is faithfully flat. For every
finite $O_i$-module $L$,
\begin{equation}\label{eq:desc-length-preservation}
 \ell_{O^{\mathrm{sh}}}
       (O^{\mathrm{sh}}\otimes_{O_i}L)=\ell_{O_i}(L).
\end{equation}
Moreover, every finite $A^{\mathrm{sh}}$-module descends to a finite
module over $A_i=O_i\otimes_O A$ for some $i$.
\end{lemma}
\begin{proof}
An Artinian local ring is henselian. The equivalence between finite
\'etale algebras over a henselian local ring and over its residue
field identifies the connected finite \'etale neighborhoods in the
strict henselization with the finite separable extensions
$k_i\subset k^{\mathrm{sep}}$. This gives the asserted filtered
system, maximal ideals, and residue fields. Its transition maps are
flat local maps. Finite \'etale $O$-algebras are finite projective,
hence free over the local ring $O$; the maps
$O_i\longrightarrow O^{\mathrm{sh}}$ are flat and local and therefore
faithfully flat. These are the standard henselization properties in
\cite[Tags 04GK, 0BSK and 07QL]{StacksProject}.

Choose $q$ with $\mathfrak m^q=0$. Flatness gives
\[
 \frac{\mathfrak m^jO^{\mathrm{sh}}}
      {\mathfrak m^{j+1}O^{\mathrm{sh}}}
 \simeq
 (\mathfrak m^j/\mathfrak m^{j+1})
       \otimes_k k^{\mathrm{sep}}
 \qquad(0\leq j<q).
\]
These are finite-dimensional vector spaces over the residue field.
Thus the displayed filtration makes $O^{\mathrm{sh}}$ a module of
finite length over itself, proving that it is Artinian. A composition
series of $L$ has factors $k_i$. Flat base change turns each factor
into the simple module $k^{\mathrm{sep}}$, proving
\eqref{eq:desc-length-preservation}. In particular,
\begin{equation}\label{eq:desc-algebra-length}
 \ell_{O^{\mathrm{sh}}}(A^{\mathrm{sh}})=\ell_O(A)=c.
\end{equation}

The algebra $A^{\mathrm{sh}}$ is finite over the Artinian ring
$O^{\mathrm{sh}}$, hence is left Noetherian. A finite module $X$
therefore has a presentation by finite free $A^{\mathrm{sh}}$-modules.
The finitely many entries of its presentation matrix lie in some
$A_i$, since $A^{\mathrm{sh}}=\varinjlim_i A_i$. Take $X_i$ to be
the cokernel of that matrix over $A_i$. It is finite over $A_i$ and
over $O_i$, and its base change to $O^{\mathrm{sh}}$ is $X$.
\end{proof}

\begin{proposition}\label{prop:desc-endolength-ascent}
If $A$ satisfies $\mathrm{ED}$, then $A^{\mathrm{sh}}$ satisfies
$\mathrm{BF}$.
\end{proposition}
\begin{proof}
Fix $n\geq1$ and put $D=cn$. Let $X$ be a finite indecomposable
$A^{\mathrm{sh}}$-module with $\ell_{A^{\mathrm{sh}}}(X)\leq n$.
By \eqref{eq:desc-length-comparison}, applied after base change, and
\eqref{eq:desc-algebra-length}, its $O^{\mathrm{sh}}$-length is at
most $D$. Descend it to $X_i\in\modu A_i$ as in
Lemma~\ref{lem:desc-strict-henselization}. Then
\[
 \ell_{O_i}(X_i)=\ell_{O^{\mathrm{sh}}}(X)\leq D.
\]
Let $R_i$ be $X_i$ regarded as an ordinary $A$-module. It is finite,
because $O_i$ is finite over $O$. The $O_i$-scalar action gives a
homomorphism
\[
 O_i\longrightarrow E_i=\End_A(R_i).
\]
Every $E_i$-submodule of $R_i$ is therefore an $O_i$-submodule, so
\begin{equation}\label{eq:desc-degree-independent-bound}
 \operatorname{endol}_A(R_i)
    \leq\ell_{O_i}(X_i)\leq D.
\end{equation}
The image of $O_i$ need not be central in $E_i$. Nevertheless,
Lemma~\ref{lem:desc-corner} applies to every ordinary indecomposable
$A$-summand of $R_i$ and bounds its endolength by $D$.

By $\mathrm{ED}$, choose representatives $N_1,\ldots,N_t$ of all
indecomposable $A$-modules of endolength at most $D$, and put
$N=\bigoplus_{j=1}^tN_j$. Krull--Schmidt gives $R_i\in\add_A N$.
This list depends only on $n$ and $A$, and not on the finite stage
chosen for $X$.

The finite \'etale extension $O_i/O$ is separable. Thus there is an
element
\[
 z=\sum_\nu u_\nu\otimes v_\nu\in O_i\otimes_O O_i,
 \qquad
 \sum_\nu u_\nu v_\nu=1,
 \qquad
 (a\otimes1)z=z(1\otimes a)\quad(a\in O_i).
\]
The counit
\[
 O_i\otimes_O R_i\longrightarrow X_i,
 \qquad b\otimes x\longmapsto bx,
\]
has the section
\[
 x\longmapsto\sum_\nu u_\nu\otimes v_\nu x.
\]
The relation on $z$ proves $O_i$-linearity, and centrality of the
$O_i$-action in the $A_i$-module structure proves $A$-linearity.
The displayed sum condition proves that it is a section. Hence
$X_i$ is an $A_i$-direct summand of $O_i\otimes_O R_i$, and base
change shows
\[
 X\in\add_{A^{\mathrm{sh}}}
       (O^{\mathrm{sh}}\otimes_O N).
\]
The module on the right is fixed and finite. Krull--Schmidt over
the Artin algebra $A^{\mathrm{sh}}$ gives only finitely many
indecomposable summand types of its finite direct sums. This proves
$\mathrm{BF}$ at the prescribed bound $n$. In particular, neither
the degree $[k_i:k]$ nor a common field of definition for the family
enters the bound \eqref{eq:desc-degree-independent-bound}.
\end{proof}

\subsection{Descent of finite representation type}

\begin{proposition}\label{prop:desc-finite-type}
If $A^{\mathrm{sh}}$ has finite representation type, then $A$ has
finite representation type.
\end{proposition}
\begin{proof}
Choose a finite additive generator $G$ for
$\modu A^{\mathrm{sh}}$, and descend it to a finite $A_i$-module
$G_i$ at one finite \'etale stage. Set $S=O^{\mathrm{sh}}$.
We first prove that every finite $A_i$-module $Y$ belongs to
$\add_{A_i}G_i$.

Consider the $O_i$-linear composition map
\[
 \Hom_{A_i}(G_i,Y)\otimes_{O_i}\Hom_{A_i}(Y,G_i)
       \longrightarrow\End_{A_i}(Y),
 \qquad b\otimes a\longmapsto ba,
\]
and denote its image by $I_Y$. These are finite $O_i$-modules.
The condition $Y\in\add_{A_i}G_i$ is equivalent to
$1_Y\in I_Y$: a finite expression $1_Y=\sum_{j=1}^r b_ja_j$
is precisely a splitting through $G_i^r$.

For finite $A_i$-modules $U,V$, finite presentation of $U$ and
flatness of $S$ give the natural isomorphism
\[
 S\otimes_{O_i}\Hom_{A_i}(U,V)
 \simeq
 \Hom_{A^{\mathrm{sh}}}
       (S\otimes_{O_i}U,S\otimes_{O_i}V).
\]
Indeed, a finite free presentation of $U$ expresses its Hom module
as a kernel, and flat base change preserves that kernel. These
isomorphisms respect composition. Flatness also preserves the
image defining $I_Y$ and the quotient $\End_{A_i}(Y)/I_Y$.
Since $S\otimes_{O_i}Y\in\add G$, the class of $1_Y$ in this
quotient becomes zero after base change. Faithful flatness implies
that the class was already zero. Thus $Y\in\add_{A_i}G_i$.

Now let $M$ be any finite $A$-module and take $Y=O_i\otimes_O M$.
Restricting the preceding direct-summand expression to $A$ gives
\[
 O_i\otimes_O M\in\add_A
       (G_i\text{ regarded as an }A\text{-module}).
\]
The unit map $M\longrightarrow O_i\otimes_O M$ splits $A$-linearly.
To see this, choose an $O$-basis of the finite free module $O_i$.
The coordinates of $1\in O_i$ cannot all lie in $\mathfrak m$,
since its image in $O_i/\mathfrak mO_i=k_i$ is nonzero. One coordinate
is a unit, so there is an $O$-linear map $\lambda:O_i\to O$ with
$\lambda(1)=1$. The map
\[
 O_i\otimes_O M\longrightarrow M,
 \qquad b\otimes m\longmapsto\lambda(b)m,
\]
is the required retraction. Let $G_i|_A$ denote restriction to $A$.
Consequently every $M$ belongs to $\add_A(G_i|_A)$. This finite
module is an additive generator, proving finite representation type.
\end{proof}

\subsection{Endolength and ordinary length}

We use Crawley--Boevey's characterization of generic existence.

\begin{theorem}[Crawley--Boevey]\label{thm:desc-CB}
Let $A$ be a finite algebra over a commutative Artinian local ring
$(O,\mathfrak m,k)$. The following conditions are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
 \item There are infinitely many pairwise nonisomorphic finite
 indecomposable $A$-modules of one fixed endolength.
 \item There is a generic $A$-module, that is, an indecomposable
 $A$-module of infinite ordinary length and finite endolength.
\end{enumerate}
If $k$ is infinite, these are also equivalent to the existence of
infinitely many pairwise nonisomorphic finite indecomposable
$A$-modules of one fixed $O$-length.
\end{theorem}

This is the indicated part of \cite[\S9.6, pp.~180--181]{CrawleyBoevey1992},
in the central Artinian local setting fixed on p.~170 of that paper.

\begin{corollary}\label{cor:desc-BF-ED}
If $k$ is infinite, then $A$ satisfies $\mathrm{BF}$ if and only if
it satisfies $\mathrm{ED}$.
\end{corollary}
\begin{proof}
Failure of $\mathrm{ED}$ is equivalent, by the finite pigeonhole
principle, to infinitude at one fixed endolength. Theorem~\ref{thm:desc-CB}
identifies this with infinitude at one fixed $O$-length.
By \eqref{eq:desc-length-comparison} and the same pigeonhole
principle, the latter is equivalent to failure of $\mathrm{BF}$.
\end{proof}

\begin{proof}[The equivalence of \textup{(i)} and \textup{(ii)} in Theorem~\ref{thm:ED-main}]
Finite representation type immediately implies $\mathrm{ED}$.
For the converse, first suppose $A$ is finite over a commutative
Artinian local ring and satisfies $\mathrm{ED}$. Proposition~
\ref{prop:desc-endolength-ascent} gives $\mathrm{BF}$ for
$A^{\mathrm{sh}}$. Lemma~\ref{lem:desc-strict-henselization} makes
$O^{\mathrm{sh}}$ an Artinian local base with separably closed
residue field. By \eqref{eq:desc-length-comparison}, the hypothesis
of Theorem~\ref{thm:N-finite} holds for $A^{\mathrm{sh}}$ over this
base. That theorem makes $A^{\mathrm{sh}}$ representation-finite,
and Proposition~\ref{prop:desc-finite-type} gives the same conclusion
for $A$.

For an arbitrary Artin algebra $A$, its centre $Z$ is a commutative
Artinian ring: it is a submodule of a finite module over any
commutative Artinian base for $A$. Write
$Z=\prod_{j=1}^r Z_j$ as the product of its Artinian local factors.
The corresponding central idempotents give
$A=\prod_{j=1}^r A_j$, with each $A_j$ finite over $Z_j$.
Every indecomposable $A$-module is supported on exactly one factor,
and its ordinary endomorphism ring is unchanged when it is viewed
as an $A_j$-module. Hence $\mathrm{ED}$ for $A$ implies
$\mathrm{ED}$ for every $A_j$. The local case proves that every
$A_j$ is representation-finite. The finite product $A$ is therefore
representation-finite as well.
\end{proof}

\section{Amplification of an infinite endolength layer}
\label{sec:endolength-amplification}

\begin{proposition}\label{prop:amplification}
Let $A$ be an Artin algebra. Suppose that, for some positive integer $d$,
there are infinitely many pairwise nonisomorphic finite-length
indecomposable $A$-modules of endolength $d$.
There exist constants $a,b>0$ such that, for every integer $n\geq1$,
there are infinitely many pairwise nonisomorphic finite-length
indecomposable $A$-modules $M$ satisfying
\begin{equation}\label{eq:amplification-interval}
  an\leq \operatorname{endol}_A(M)\leq bn.
\end{equation}
Consequently, there are strictly increasing positive integers
$d_1<d_2<\cdots$ such that each $d_i$ is the endolength of infinitely
many pairwise nonisomorphic finite-length indecomposable $A$-modules.
\end{proposition}

We prove the proposition using lift categories. We first specify the
classical reduction results and the length functions involved.

\subsection{Lift categories and their reduction}

Let $C$ be a commutative local Artinian ring, let $\mathfrak m$ be its
maximal ideal, and put $k=C/\mathfrak m$. All bimodules over
$C$-algebras below have the same central $C$-action on both sides.
A $C$-algebraic lift pair consists of a finite $C$-algebra $R$ and an
exact sequence of $R$-$R$-bimodules
\[
  \xi:\quad 0\longrightarrow M\longrightarrow E
  \xrightarrow{\pi}R\longrightarrow0
\]
with $E$ finite over $C$. Its lift category $\xi(R)$ has objects
$Z=(P,e)$, where $P$ is a projective left $R$-module and
$e:P\to E\otimes_RP$ is an $R$-linear section of $\pi\otimes1$.
A morphism $f:(P,e)\to(P',e')$ is an $R$-linear map satisfying
$(1\otimes f)e=e'f$. Write $J_R=\operatorname{rad}R$ and define
\[
  \lambda_C(Z)=\ell_C(P/J_RP),\qquad
  \operatorname{endol}_{\xi}(Z)
  =\ell_{\operatorname{End}_{\xi(R)}(Z)}(P/J_RP).
\]
An object is finite if $\lambda_C(Z)<\infty$, equivalently if $P$
is finitely generated. It is sincere if $P/J_RP$ contains every
isomorphism class of simple left $R$-modules as a direct summand.

We use the following reduction results of Crawley--Boevey
\cite[\S\S8.2--8.6 and 9.1--9.4]{CrawleyBoevey1992}.

\begin{enumerate}
\item Suppose that $R$ is semisimple and that $M$ is simple as an
$R$-$R$-bimodule, or $M=0$. Then $\xi(R)$ is equivalent to the module
category of either a finite-dimensional hereditary $k$-algebra or a
product of a semisimple algebra and a matrix algebra over a skew
tensor algebra. This equivalence preserves the underlying $R$-module
and its full endomorphism action.

Here a skew tensor algebra is an algebra
$T_D(V)/(\iota(1)-1)$ obtained from an exact sequence
$0\to D\xrightarrow{\iota}V\to W\to0$ of finite-dimensional
$D$-$D$-bimodules, where $D$ is a finite-dimensional division
$k$-algebra and $T_D(V)=\bigoplus_{r\geq0}V^{\otimes_Dr}$.
Its infinite-type cases, together with the infinite-type hereditary
algebras above, have one of the following two descriptions:
\begin{enumerate}
\item there is a finite field extension $K/k$ and a bimodule $T$, finite
projective as a right $K\langle x,y\rangle$-module, such that
$T\otimes_{K\langle x,y\rangle}-$ is fully faithful;
\item there is a fully faithful restriction functor from modules over
an algebra $B$ which is finite and torsion-free over a central affine
Dedekind $k$-domain $Z$ of dimension one. The restriction functor
preserves the underlying $k$-space.
\end{enumerate}
For a skew tensor algebra with $\dim_DW=1$, the algebra itself is a
skew polynomial ring finite over such a center. For an infinite-type
tame hereditary algebra, the second description is given by a
ring epimorphism to a classical hereditary order. A ring epimorphism
here means an epimorphism in the category of unital rings; its
restriction functor is fully faithful.

\item Suppose that $M\ne0$, and choose a maximal proper sub-bimodule
$N\subsetneq M$. Put $\overline E=E/N$. There are lift pairs
\[
\begin{split}
 \xi_N:&\quad0\longrightarrow M/N\longrightarrow\overline E
       \longrightarrow R\longrightarrow0,\\
 \xi_{NJ}:&\quad0\longrightarrow
 \frac{M/N}{(M/N)\cap(\overline EJ_R+J_R\overline E)}
 \longrightarrow\frac{\overline E}{\overline EJ_R+J_R\overline E}
 \longrightarrow R/J_R\longrightarrow0.
\end{split}
\]
The functors
\[
 \xi(R)\xrightarrow{\sigma_N}\xi_N(R)
 \xrightarrow{\rho_J}\xi_{NJ}(R/J_R)
\]
are dense, and $\rho_J$ is full and reflects isomorphisms.
The first functor keeps $P$ and reduces its section modulo $N$;
the second replaces $P$ by $P/J_RP$. The composite therefore keeps
the same underlying top $P/J_RP$. The first term of $\xi_{NJ}$ is
simple or zero, so the preceding terminal description applies.

\item Suppose that $\xi_{NJ}(R/J_R)$ has finite representation type.
Then $\xi_N(R)$ has finitely many isomorphism classes of
indecomposables, all finite, and every object is a direct sum of such
indecomposables. Let $X=(P_X,\overline e_X)$ be a finite direct sum of
pairwise nonisomorphic indecomposables in $\xi_N(R)$, and set
\[
 R_X=\operatorname{End}_{\xi_N(R)}(X)^{\mathrm{op}}.
\]
There is a $C$-algebraic lift pair $\xi_X$ over $R_X$ whose first term is
\[
 M_X=\operatorname{Hom}_R(P_X,N\otimes_RP_X),
\]
and a fully faithful functor
\[
 \tau_X:\xi_X(R_X)\longrightarrow\xi(R).
\]
Its image consists exactly of those objects $Z$ for which
$\sigma_NZ$ belongs to $\operatorname{Add}X$, the category of direct
summands of arbitrary direct sums of copies of $X$.
The underlying projective module of $\tau_X(Q,g)$ is
$P_X\otimes_{R_X}Q$.
For every finite $Y\in\xi_X(R_X)$,
\begin{equation}\label{eq:amp-reduction-bounds}
 \operatorname{endol}_{\xi_X}(Y)
 \leq\operatorname{endol}_{\xi}(\tau_XY)
 \leq\lambda_C(X)\operatorname{endol}_{\xi_X}(Y).
\end{equation}
If $Y$ is sincere, then either the first inequality is strict or
\begin{equation}\label{eq:amp-reduction-descent}
 \ell_C(M_X)<\ell_C(M).
\end{equation}
\end{enumerate}

The last two assertions are the lemma of
\cite[\S9.4, pp.~177--178]{CrawleyBoevey1992}.
The definition of $\xi_X$ is the pullback of the sequence
\[
0\longrightarrow\operatorname{Hom}_R(P_X,N\otimes_RP_X)
\longrightarrow\operatorname{Hom}_R(P_X,E\otimes_RP_X)
\longrightarrow\operatorname{Hom}_R(P_X,\overline E\otimes_RP_X)
\longrightarrow0
\]
along the natural $R_X$-$R_X$-bimodule map from $R_X$ to its last
term which sends $1$ to $\overline e_X$. This also specifies the
finite tensor coefficient $P_X$ used by $\tau_X$.

The inequalities and their equality case can be seen directly from
composition multiplicities. Let $J_X=\rad R_X$, and let
$S_1,\ldots,S_q$ be the simple right $R_X$-modules. Because $X$ is a
sum of pairwise nonisomorphic indecomposables, $R_X$ is basic and
\[
 (R_X/J_X)_{R_X}\cong\bigoplus_{i=1}^qS_i.
\]
Let $m_i$ be the multiplicity of $S_i$ in the right $R_X$-module
$P_X/J_RP_X$. Every $m_i$ is positive. Indeed, the evaluation action
makes $P_X$ faithful over $R_X$, so it contains every simple $R_X$-module
as a composition factor. Each radical layer
$J_R^jP_X/J_R^{j+1}P_X$ is a quotient of
\[
 (J_R^j/J_R^{j+1})\otimes_R(P_X/J_RP_X).
\]
Choosing finitely many right $R$-generators in the first factor shows
that this layer is a quotient of a finite direct sum of copies of
$P_X/J_RP_X$. Thus every simple factor already occurs in the top.
Moreover $m_i\leq\ell_C(P_X/J_RP_X)=\lambda_C(X)$.

Let $Y=(Q,g)$ be finite and put $F=\End_{\xi_X(R_X)}(Y)$. The left $R_X$-module
$Q$ is projective. Tensoring a composition series of $P_X/J_RP_X$
with $Q$ is therefore exact, and all its maps commute with the
$F$-action. Write
\[
 q_i=\ell_F(S_i\otimes_{R_X}Q).
\]
Full faithfulness of $\tau_X$ and the identities for the two tops give
\[
 \operatorname{endol}_{\xi_X}(Y)=\sum_iq_i,
 \qquad
 \operatorname{endol}_{\xi}(\tau_XY)=\sum_im_iq_i.
\]
The bounds $1\leq m_i\leq\lambda_C(X)$ prove
\eqref{eq:amp-reduction-bounds}.

If $Y$ is sincere, each $S_i\otimes_{R_X}Q$ is nonzero, so every $q_i>0$.
Equality in the first inequality forces $m_i=1$ for all $i$.
Consequently the endolength of $X$ in $\xi_N(R)$ is $q$.
Reduction by $J_R$ and the terminal equivalence preserve its top and
endomorphism action. In the finite-type terminal case, the resulting
category is the module category of a finite-dimensional hereditary
algebra, with the same underlying semisimple coefficient module.
The image of $X$ is a sum of $q$ distinct indecomposables.
Endolength is additive on such a sum: a complete set of primitive
idempotents in its basic endomorphism ring selects the separate
summands, and application to a composition series adds their lengths.
Each summand therefore has endolength one.

A finite indecomposable module $U$ of endolength one over a
finite-dimensional algebra is simple. To verify this, its local
endomorphism ring acts faithfully on $U$; since $U$ is simple for
that ring, its radical is zero. Write this division ring as $D$.
Then $U$ has dimension one over $D$, and the image of the original
algebra lies in the division ring $\End_D(U)$. That image is a
finite-dimensional algebra without zero divisors, hence a division
ring. The finite module $U$ is semisimple over it, and indecomposability
forces simplicity.

The simple modules in this terminal case restrict to distinct simple
modules over $R/J_R$. Indeed, its reduced first bimodule is simple or
zero. If nonzero and supported on the same simple coefficient factor
on both sides, it gives a nonzero skew tensor algebra, which has
infinite representation type by the terminal classification. The
finite-type branch therefore has either zero first bimodule or a
bimodule joining two different simple coefficient factors. In the
latter case the terminal algebra is triangular, with its off-diagonal
bimodule as radical and with semisimple quotient $R/J_R$; the other
coefficient factors are unchanged. The zero case is semisimple.
This proves the assertion about simple modules.
Hence $P_X/J_RP_X$ is a sum of
distinct simple $R$-modules and the projective module $P_X$ is a
summand of $R$. An idempotent $e\in R$ identifies $P_X$ with $Re$,
and then
\[
 M_X\cong\Hom_R(Re,N\otimes_RRe)\cong eNe.
\]
It follows that
\[
 \ell_C(M_X)\leq\ell_C(N)<\ell_C(M),
\]
which proves \eqref{eq:amp-reduction-descent}.

The preservation of the underlying module in the first reduction
result has the following description. Put
$E^\vee=\operatorname{Hom}_{R^{\mathrm{op}}}(E_R,R_R)$, with
$(afb)(u)=af(bu)$. A section $e:P\to E\otimes_RP$ gives the action
\[
 f\cdot p=(f\otimes1)e(p),\qquad f\in E^\vee.
\]
It extends to an action of $T_R(E^\vee)$, and the section condition
says that $\pi\in E^\vee$ acts as $1$. Conversely, a finite right
dual basis of $E_R$ reconstructs $e$ from this action. The morphism
condition is precisely the intertwining condition for this action.
Thus the equivalence with
$T_R(E^\vee)/(\pi-1)$ preserves $P$ and all endomorphisms.

\subsection{Families in the terminal categories}

\begin{lemma}\label{lem:amp-order}
Let $Z$ be an affine Dedekind domain of dimension one over a field $k$,
and let $B$ be a central $Z$-algebra which is finite and torsion-free
of rank $r>0$ over $Z$. For every integer $n\geq1$ there are infinitely
many pairwise nonisomorphic finite-dimensional indecomposable
$B$-modules $W$ with
\[
 n\leq\operatorname{endol}_B(W)\leq rn.
\]
If $k$ is infinite, these modules can also be chosen to satisfy
$\dim_kW\leq rqn$, where $q$ is a fixed positive integer.
\end{lemma}

\begin{proof}
For each maximal ideal $\mathfrak p$ of $Z$, choose a nonzero
indecomposable projective summand $W_{\mathfrak p,n}$ of the regular
left module of $B/\mathfrak p^nB$. This quotient is finite-dimensional
over $k$, so the summand exists. Its endomorphisms as a $B$-module
are exactly its endomorphisms as a module over that quotient.

The $Z$-module $B$ is finite projective. Since $Z/\mathfrak p^n$ is
local, $B/\mathfrak p^nB$ is free of rank $r$ over this ring.
Consequently its nonzero projective summand is free of some rank
$s$ with $1\leq s\leq r$:
\[
 W_{\mathfrak p,n}\cong(Z/\mathfrak p^n)^s
 \quad\text{as a $Z/\mathfrak p^n$-module}.
\]
The central action makes each term of the chain
\[
 W_{\mathfrak p,n}\supsetneq\mathfrak pW_{\mathfrak p,n}
 \supsetneq\cdots\supsetneq
 \mathfrak p^{n-1}W_{\mathfrak p,n}\supsetneq0
\]
stable under the full endomorphism ring. Every inclusion is strict
because $Z_{\mathfrak p}$ is a discrete valuation ring and the module
is nonzero free over $Z/\mathfrak p^n$. This proves the lower bound.
Central multiplication also gives
\[
 \operatorname{endol}_B(W_{\mathfrak p,n})
 \leq\ell_Z(W_{\mathfrak p,n})=sn\leq rn.
\]
Its central annihilator is exactly $\mathfrak p^n$. Thus modules
associated with different maximal ideals are nonisomorphic.

Choose a Noether normalization $k[t]\subseteq Z$ for which $Z$ is
finite over $k[t]$. It is torsion-free over the principal ideal
domain $k[t]$, hence free of some rank $q$. The lying-over theorem
and the infinitely many irreducible polynomials in $k[t]$ imply
that $Z$ has infinitely many maximal ideals. If $k$ is infinite,
choose for each $\lambda\in k$ a maximal ideal $\mathfrak p_\lambda$
above $(t-\lambda)$. These ideals are distinct. Their residue
fields are quotients of the $q$-dimensional $k$-space
$Z/(t-\lambda)Z$, and therefore
\[
 [Z/\mathfrak p_\lambda:k]\leq q.
\]
The filtration by the powers of $\mathfrak p_\lambda$ now gives
$\dim_kW_{\mathfrak p_\lambda,n}
=sn[Z/\mathfrak p_\lambda:k]\leq rqn$.
\end{proof}

\begin{lemma}\label{lem:amp-wild}
Let $H$ be a $k$-algebra admitting a fully faithful tensor functor
$T\otimes_{K\langle x,y\rangle}-$, where $K/k$ is finite and $T$
is finite projective as a right $K\langle x,y\rangle$-module.
There is a positive integer $u$ such that, for every $n\geq1$,
$H$ has infinitely many pairwise nonisomorphic finite-dimensional
indecomposable modules of endolength $un$. If $k$ is infinite,
these can be chosen to have $k$-dimension $u[K:k]n$.
\end{lemma}

\begin{proof}
Use the quotient homomorphism $K\langle x,y\rangle\to K[t]$ given
by $x\mapsto t$ and $y\mapsto0$. Restriction along it is fully
faithful. Put
\[
 T'=T\otimes_{K\langle x,y\rangle}K[t].
\]
This is a finite projective right $K[t]$-module, hence free of some
rank $u$. Its tensor functor is the composite of the two fully
faithful functors, so $u>0$.
For a monic irreducible polynomial $f\in K[t]$, put
$V_{f,n}=K[t]/(f^n)$. Full faithfulness identifies
\[
 \operatorname{End}_H(T'\otimes_{K[t]}V_{f,n})
 \cong\operatorname{End}_{K[t]}(V_{f,n})
 \cong K[t]/(f^n).
\]
Under this action $T'\otimes_{K[t]}V_{f,n}$ is isomorphic to
$V_{f,n}^{\oplus u}$, so its endolength is $un$.
The displayed endomorphism ring is local, which proves
indecomposability. Full faithfulness distinguishes the modules for
different $f$. There are infinitely many monic irreducibles in
$K[t]$. If $k$ is infinite, taking $f=t-\lambda$ for $\lambda\in k$
gives the asserted dimension.
\end{proof}

It follows that an infinite-type semisimple lift pair with simple
or zero first term admits constants $\alpha,\beta>0$ such that,
for every $n\geq1$, it has an infinite family of pairwise
nonisomorphic finite indecomposables $X_{n,j}$ satisfying
\begin{equation}\label{eq:amp-terminal-bounds}
 \alpha n\leq\operatorname{endol}(X_{n,j})\leq\beta n.
\end{equation}
If $k$ is infinite, the same families can be chosen with
\begin{equation}\label{eq:amp-terminal-length}
 \lambda_C(X_{n,j})\leq\gamma n
\end{equation}
for a fixed $\gamma>0$.
Indeed, the preceding two lemmas apply to the terminal descriptions.
Restriction along the hereditary-order epimorphism preserves the
underlying space and the complete endomorphism ring. For a matrix
algebra $M_m(B)$ the standard correspondence sends $W$ to $W^{\oplus m}$;
its endomorphism ring is $\operatorname{End}_B(W)$ and its endolength
is $m\operatorname{endol}_B(W)$. The same fixed factor multiplies
ordinary dimension. Finite product factors are handled by choosing
one infinite-type factor.

\subsection{Lifting the terminal families}

\begin{lemma}\label{lem:amp-terminal-lifting}
Let $(R,\xi)$ be a $C$-algebraic lift pair, let $M\ne0$, and choose
$N\subsetneq M$ maximal. If $\xi_{NJ}(R/J_R)$ has infinite
representation type, then $\xi(R)$ admits positive constants
$\alpha,b_0$ and, for every $n\geq1$, infinitely many pairwise
nonisomorphic finite indecomposable objects $Y_{n,j}$ with
\[
 \alpha n\leq\operatorname{endol}_{\xi}(Y_{n,j})\leq b_0n.
\]
\end{lemma}

\begin{proof}
Write $q=\rho_J\sigma_N$. Given a finite indecomposable terminal
object $X=(Q,g)$, density gives a lift $Y=(P,e)$ with $qY\cong X$.
Thus $P/J_RP\cong Q$ is finite, and $P$ is finitely generated.
If $Y=Y_1\oplus Y_2$, then one of $qY_1,qY_2$ is zero. Its
underlying projective module $P_i$ satisfies $P_i=J_RP_i$ and is
zero because $J_R$ is nilpotent. Hence $Y$ is indecomposable.
Lifts of nonisomorphic terminal objects are nonisomorphic, since
any isomorphism would remain an isomorphism after applying $q$.

All the relevant endomorphisms act on the same module $Q$.
The natural homomorphism $\operatorname{End}_{\xi(R)}(Y)
\to\operatorname{End}_{\xi_{NJ}(R/J_R)}(X)$ gives
\begin{equation}\label{eq:amp-lift-lower}
 \operatorname{endol}(X)\leq\operatorname{endol}_{\xi}(Y).
\end{equation}
If $k$ is infinite, central multiplication gives the other estimate
\[
 \operatorname{endol}_{\xi}(Y)\leq\ell_C(Q).
\]
Apply these inequalities to the terminal families
\eqref{eq:amp-terminal-bounds}--\eqref{eq:amp-terminal-length}.

Suppose that $k$ is finite. We give the objectwise construction from
\cite[\S9.3, pp.~173--175]{CrawleyBoevey1992}.
Let $F=\operatorname{End}(X)$ and let $D=F/\operatorname{rad}F$.
The finite-dimensional local $k$-algebra $F$ has a finite division
ring as residue ring; hence $D$ is a finite field extension of $k$.
Take the projective cover $\eta:P\to Q$ over $R$ and let $A_0$
be the subalgebra of $\operatorname{End}_R(P)$ consisting of the
endomorphisms which induce an element of $F$ on $Q=P/J_RP$.
Projectivity gives a surjection $A_0\to F$. Its kernel sends
$P$ into $J_RP$ and is nilpotent, so
$A_0/\operatorname{rad}A_0\cong D$.

Lemma~c of \cite[\S9.3]{CrawleyBoevey1992} gives a $C$-subalgebra
$S\subseteq A_0$ such that
\[
 S+\operatorname{rad}A_0=A_0,\qquad
 S\cap\operatorname{rad}A_0=\operatorname{rad}S=\mathfrak mS.
\]
In particular $S/\mathfrak mS\cong D$.
The construction takes a $C$-subalgebra of minimal $C$-length
with the first two properties. If its quotient by $\mathfrak mS$
were not semisimple, a Wedderburn--Malcev complement in that
finite-dimensional $k$-algebra would give a smaller such
$C$-subalgebra. This proves the last equality, using that the
finite field $k$ is perfect.

Regard $P$ as a module over $R\otimes_CS$ by its
commuting $R$- and $S$-actions. It is projective over this ring by
Lemma~a of \cite[\S9.3]{CrawleyBoevey1992}, since $P$ is projective
over $R$ and $S/\mathfrak mS=D$ is separable over $k$.
Consequently $g\eta$ lifts to an $R\otimes_CS$-linear map
$f:P\to E\otimes_RP$, and $\pi\otimes1$ has an $R\otimes_CS$-linear
section $e_0$. Then
\[
 e=f+e_0\bigl(1-(\pi\otimes1)f\bigr)
\]
is a section of $\pi\otimes1$ which induces $g$ on the terminal
quotient. Indeed, applying $\pi\otimes1$ gives $1$, while the
correction term vanishes after passing to that quotient, since
$g$ is already a section there. Thus $Y=(P,e)$ lifts $X$ and
$S\subseteq\operatorname{End}_{\xi(R)}(Y)$.

Since $\mathfrak mQ=0$, the $S$-action on $Q$ factors through $D$.
Every simple $F$-module is $D$, so
\[
 \ell_S(Q)=\frac{\dim_kQ}{[D:k]}=\ell_F(Q).
\]
Together with \eqref{eq:amp-lift-lower} and
$S\subseteq\operatorname{End}_{\xi(R)}(Y)$ this yields
\[
 \ell_F(Q)\leq
 \ell_{\operatorname{End}_{\xi(R)}(Y)}(Q)
 \leq\ell_S(Q)=\ell_F(Q).
\]
Hence this lift has exactly the endolength of $X$.
Apply the construction separately to every member of the terminal
families in \eqref{eq:amp-terminal-bounds}.
\end{proof}

\subsection{A finite reduction chain}

\begin{lemma}\label{lem:amp-lift-layer}
Let $(R,\xi)$ be a $C$-algebraic lift pair. If $\xi(R)$ has an
infinite family of pairwise nonisomorphic finite indecomposables
of one fixed positive endolength, then it has positive constants
$a_0,b_0$ and, for every $n\geq1$, an infinite such family with
endolength in $[a_0n,b_0n]$.
\end{lemma}

\begin{proof}
Let the initial endolength be $\delta$. We use induction on
$(\delta,\ell_C M)$ in the lexicographic order on
$\mathbb N_{>0}\times\mathbb N$. If $M=0$, the section is unique
and $\xi(R)$ is equivalent to the category of projective $R$-modules.
It has only finitely many finite indecomposables, a contradiction.
Thus $M\ne0$ and a maximal proper sub-bimodule $N$ can be chosen.
If the terminal pair $\xi_{NJ}(R/J_R)$ has infinite representation
type, Lemma~\ref{lem:amp-terminal-lifting} proves the assertion.

Otherwise let $T_1,\ldots,T_q$ represent the finite indecomposables
of $\xi_N(R)$. For each object $Z_i$ in the initial family, write
\[
 \sigma_NZ_i\cong\bigoplus_{j=1}^{q}T_j^{\oplus m_{ij}},
 \qquad m_{ij}\in\mathbb N.
\]
There are only finitely many nonempty supports
$\{j:m_{ij}>0\}$. Choose an infinite subfamily with one fixed
support $I$ and put $X=\bigoplus_{j\in I}T_j$.
The reduction functor $\tau_X$ gives objects $Y_i$ with
$\tau_XY_i\cong Z_i$. They are pairwise nonisomorphic and
indecomposable by full faithfulness. Their underlying projective
$R_X$-modules are
\[
 Q_i=\operatorname{Hom}_{\xi_N(R)}(X,\sigma_NZ_i).
\]
These are finite over $C$, being submodules of Hom modules between
finite $C$-modules, and are finitely generated projective over
$R_X$. The indecomposable projective multiplicities in $Q_i$
are the positive integers $m_{ij}$, $j\in I$. Thus every $Y_i$
is sincere over the new lift pair.

By \eqref{eq:amp-reduction-bounds},
\[
 1\leq\operatorname{endol}_{\xi_X}(Y_i)\leq\delta.
\]
Another infinite subfamily has one fixed endolength $\delta'$.
If $\delta'<\delta$, the first induction coordinate decreases.
If $\delta'=\delta$, sincerity and
\eqref{eq:amp-reduction-descent} give $\ell_C(M_X)<\ell_C(M)$.
The induction hypothesis therefore applies to $(R_X,\xi_X)$.
Returning its families through $\tau_X$ preserves finite length,
indecomposability and distinct isomorphism classes. The inequalities
\eqref{eq:amp-reduction-bounds} preserve the lower constant and
multiply the upper constant by $\lambda_C(X)$.

The induction is well-founded: in an infinite decreasing sequence
the positive first coordinate would eventually be constant,
forcing an infinite strictly decreasing sequence of nonnegative
second coordinates. Equivalently, the construction fixes a finite
chain of reduction functors before any amplification parameter
$n$ is chosen. Its constants are products of the finitely many
numbers $\lambda_C(X)$ and therefore apply simultaneously to all
$n$.
\end{proof}

\subsection{Return to ordinary modules}

\begin{proof}[Proof of Proposition~\ref{prop:amplification}]
Choose a commutative Artinian ring over which $A$ is finite.
Its finite decomposition into local factors decomposes $A$ and
every indecomposable module. An infinite subfamily lies in one
factor, so we may assume that this base ring is the local ring
$C$ used above. Set $L=\operatorname{rad}A$ and
$h=\ell(A_A)$, the length of the right regular module.

Consider the $C$-algebraic lift pair
\[
 R=\begin{pmatrix}A&0\\0&A\end{pmatrix},\qquad
 \xi:\quad0\longrightarrow
 \begin{pmatrix}0&L\\0&0\end{pmatrix}
 \longrightarrow\begin{pmatrix}A&L\\0&A\end{pmatrix}
 \longrightarrow\begin{pmatrix}A&0\\0&A\end{pmatrix}
 \longrightarrow0.
\]
Its finite objects identify with radical maps
$d:P_1\to P_0$ between finite projective $A$-modules, with
$\operatorname{im}d\subseteq LP_0$; their morphisms are ordinary
commutative squares. Under this identification the underlying
top is
\[
 Q=(P_1/LP_1)\oplus(P_0/LP_0).
\]
This is the presentation lift pair of
\cite[\S9.6]{CrawleyBoevey1992}.

We record the comparison with ordinary modules. Choose a minimal
projective presentation
\[
 P_1\xrightarrow dP_0\xrightarrow{\varepsilon}U\longrightarrow0,
 \qquad \operatorname{im}d\subseteq LP_0,
 \qquad\ker d\subseteq LP_1,
\]
and let $E$ be its complete endomorphism ring.
The cokernel functor is full on these presentations: given
$U\to U'$, projectivity first lifts the map to the projective
covers $P_0\to P'_0$, and then lifts the induced kernel map to
$P_1\to P'_1$. In particular
\[
 E\longrightarrow\operatorname{End}_A(U)
\]
is surjective.
Let $K=\ker\varepsilon$ and write $q:P_1\to K$ for its projective
cover. If an endomorphism pair $(a_1,a_0)$ acts as zero on $U$,
then $a_0(P_0)\subseteq K\subseteq LP_0$ and
\[
 a_0(K)\subseteq a_0(LP_0)=La_0(P_0)\subseteq LK.
\]
Since $q^{-1}(LK)=LP_1$, the identity
$qa_1=(a_0|_K)q$ gives $a_1(P_1)\subseteq LP_1$.
If $L^t=0$, the $t$-th power of this endomorphism kernel is zero.
It follows that minimal presentations preserve indecomposability.
They also reflect isomorphisms: lift an inverse cokernel map by
fullness; the two composites differ from identity by elements of
nilpotent endomorphism kernels, so both composites are invertible.
Conversely, if a cokernel splits nontrivially, take minimal
presentations of its two summands. Their direct sum is a minimal
presentation of the original cokernel. Fullness and the reflection
of isomorphisms identify it with the given presentation, which
therefore splits as well. Thus indecomposability is preserved in
both directions.

Put $Q_i=P_i/LP_i$. The right regular module $A_A$ has a
composition series of length $h$. Tensoring it with the projective
left module $P_0$ gives an $E$-stable filtration of $P_0$.
Every simple right $A$-module is a direct summand of $A/L$,
so every factor of this filtration is an $E$-module direct summand
of $Q_0$. Hence
\[
 \ell_E(P_0)\leq h\ell_E(Q_0).
\]
Minimality gives $E$-linear isomorphisms
$Q_0\cong U/LU$ and $Q_1\cong K/LK$.
The surjection of endomorphism rings gives
$\ell_E(U)=\operatorname{endol}_A(U)$. All the submodules and
quotients in the following chain are $E$-stable:
\[
 \ell_E(Q_1)=\ell_E(K/LK)\leq\ell_E(K)\leq\ell_E(P_0)
 \leq h\ell_E(Q_0)\leq h\ell_E(U).
\]
Together with $\ell_E(Q_0)\leq\ell_E(U)$, this gives
\[
\begin{split}
 \operatorname{endol}_{\xi}(P_1\to P_0)
 &=\ell_E(Q_1)+\ell_E(Q_0)\\
 &\leq(h+1)\operatorname{endol}_A(U),
\end{split}
\]
while $U$ is a quotient of $P_0$, so
\[
 \operatorname{endol}_A(U)
 \leq h\operatorname{endol}_{\xi}(P_1\to P_0).
\]
Combining these estimates yields
\begin{equation}\label{eq:amp-presentation-bounds}
 \frac{1}{h+1}\operatorname{endol}_{\xi}(P_1\to P_0)
 \leq\operatorname{endol}_A(U)
 \leq h\operatorname{endol}_{\xi}(P_1\to P_0).
\end{equation}

The hypothesized infinite endolength-$d$ family therefore gives
infinitely many pairwise nonisomorphic finite indecomposable lift
objects with endolength at most $(h+1)d$. One positive integer
occurs infinitely often. Apply Lemma~\ref{lem:amp-lift-layer} to
obtain fixed positive constants $a_0,b_0$ and an infinite lift
family for every $n$, with endolength between $a_0n$ and $b_0n$.

A radical map $P_1\to P_0$ splits as the direct
sum of a minimal presentation and a map $P'\to0$.
Indeed, choose the projective cover $Q_1\to\operatorname{im}d$.
Since $P_1$ is projective, its surjection onto $\operatorname{im}d$
factors through this cover. The factor map $P_1\to Q_1$ is
surjective by superfluity of the kernel of the cover, and splits
because $Q_1$ is projective. Its complementary summand maps to zero.
The quotient map $P_0\to\operatorname{coker}d$ is already a projective
cover because $\operatorname{im}d\subseteq LP_0$.
There are only finitely many indecomposable maps $P'\to0$, one for
each finite indecomposable projective $A$-module. Remove these
finitely many types from each infinite lift family.
The remaining objects are minimal presentations. Their cokernels
are finite indecomposable modules with distinct isomorphism classes.
By \eqref{eq:amp-presentation-bounds}, their endolengths lie in
\[
 \left[\frac{a_0}{h+1}n,\,hb_0n\right].
\]
This proves the required interval statement.

For each $n$ the interval contains only finitely many integers,
so one of them occurs for infinitely many modules in that family.
All such integers are at least $an$. Inductively choose $n$ large
enough that $an$ exceeds the preceding selected integer. This
produces the stated strictly increasing sequence of infinite
endolength layers. Inflation from the chosen central factor to
$A$ preserves the complete endomorphism rings and finishes the proof.
\end{proof}

\begin{corollary}\label{cor:amp-cardinality}
Let $C$ be a commutative local Artinian ring with infinite residue
field $k$, and let $A$ be a finite central $C$-algebra. Suppose that
$A$ has infinitely many pairwise nonisomorphic finite-length
indecomposables of one fixed endolength. Put $\kappa=|k|$.
There exist constants $a,K>0$ such that, for every $n\geq1$,
there are $\kappa$ pairwise nonisomorphic finite-length
indecomposable $A$-modules $M$ satisfying
\[
 an\leq\operatorname{endol}_A(M)\leq\ell_C(M)\leq Kn.
\]
Consequently, there are strictly increasing positive integer
sequences $(d_i)$ and $(l_i)$ such that, for every $i$, there are
$\kappa$ pairwise nonisomorphic finite-length indecomposable
$A$-modules $M$ with
\[
 \operatorname{endol}_A(M)=d_i,\qquad\ell_C(M)=l_i.
\]
The corresponding conclusion holds with $\ell_A(M)$ in place
of $\ell_C(M)$.
\end{corollary}

\begin{proof}
The reduction chain in Lemma~\ref{lem:amp-lift-layer} depends only
on the initial infinite layer. Fix this chain. In the order case
of Lemma~\ref{lem:amp-order}, choose one maximal ideal
$\mathfrak p_\lambda$ over $(t-\lambda)$ for every $\lambda\in k$.
For each $n$ the resulting family has cardinality $\kappa$, with
the same bound $\dim_kW\leq rqn$ for all its members. In the
case of Lemma~\ref{lem:amp-wild}, use $(t-\lambda)^n$ for all
$\lambda\in k$. That family also has cardinality $\kappa$ and
a uniform linear dimension bound.

Terminal equivalences and restriction along ring epimorphisms
preserve distinct isomorphism classes. Lifts of distinct terminal
objects remain distinct, and each reduction functor $\tau_X$ is
fully faithful. Therefore the cardinality stays $\kappa$ all
the way to the presentation category. Removing its finitely many
nonminimal indecomposable types leaves cardinality $\kappa$;
the cokernel functor on minimal presentations also preserves
distinct isomorphism classes.

We check that ordinary lengths remain uniformly linear in $n$.
For any one of the finitely many Artin $C$-algebras $R$ in the
fixed chain, choose representatives $P_1,\ldots,P_s$ of its finite
indecomposable projectives and set
\[
 c_R=\max_{1\leq i\leq s}
 \frac{\ell_C(P_i)}{\ell_C(P_i/\operatorname{rad}(R)P_i)}.
\]
Every finite projective $R$-module $P$ then satisfies
\[
 \ell_C(P)\leq c_R\ell_C(P/\operatorname{rad}(R)P).
\]
The terminal lift preserves its top, which has $C$-length at most
$\gamma n$. Hence its entire projective module has $C$-length
at most $c_R\gamma n$.
For a reduction step with tensor coefficient $P_X$, choose
$r_X$ right $R_X$-generators of $P_X$. The resulting surjection
$R_X^{\oplus r_X}\to P_X$ gives, after tensoring with $Q$, a
$C$-linear surjection
\[
 Q^{\oplus r_X}\longrightarrow P_X\otimes_{R_X}Q.
\]
Thus this step multiplies ordinary $C$-length by at most $r_X$.
Only finitely many steps occur. Finally, a cokernel has
$C$-length at most that of the degree-zero projective term.
This proves a bound $\ell_C(M)\leq Kn$ with $K$ independent of
both $n$ and the family member. The lower endolength bound is
the one already obtained in Proposition~\ref{prop:amplification},
and $\operatorname{endol}_A(M)\leq\ell_C(M)$ follows from the
central $C$-action.

For fixed $n$ there are only finitely many possible integer pairs
$(\operatorname{endol}_A(M),\ell_C(M))$. A finite partition of a
set of infinite cardinality $\kappa$ has a part of cardinality
$\kappa$. Both coordinates of the selected pair are at least
$an$. Choosing each subsequent $n$ large enough therefore gives
both sequences strictly increasing.

To use $A$-composition length, let $S_1,\ldots,S_t$ be the simple
left $A$-modules and put $c=\max_i\ell_C(S_i)$. Every finite
$A$-module satisfies
\[
 \ell_A(M)\leq\ell_C(M)\leq c\ell_A(M).
\]
Consequently the same families satisfy
$an/c\leq\ell_A(M)\leq Kn$. Partition them by the pairs
\[
 (\operatorname{endol}_A(M),\ell_A(M))
\]
and repeat the preceding selection.
\end{proof}

\section{Proofs of the main theorems}\label{sec:main-proofs}

\begin{proof}[Proof of Theorem~\ref{thm:EBTII-main}]
The implication from $e$-discreteness to finite representation type
proved in Section~\ref{sec:descent} shows that a representation-infinite
Artin algebra has infinitely many finite indecomposables of endolength
at most some positive integer $d$. One of the finitely many integers
$1,\ldots,d$ is the endolength of infinitely many of these modules.
Proposition~\ref{prop:amplification} now gives the asserted strictly
increasing sequence of infinite endolength layers.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:BTII-main}]
By the preceding argument there is an infinite layer of one fixed
endolength. Corollary~\ref{cor:amp-cardinality} gives strictly increasing
endolength and $O$-length sequences, each simultaneous layer containing
at least $\kappa=|k|$ distinct isomorphism classes. Its last assertion
gives the corresponding conclusion for $A$-composition length.

To obtain the upper bound, filter $O$ by powers of $\mathfrak m$.
There are finitely many layers, each a finite-dimensional $k$-space.
Since $k$ is infinite, their cardinalities are at most $\kappa$, whence
$|O|=\kappa$. A finite set of $O$-generators of $A$ gives $|A|\leq\kappa$.
Every finite $A$-module has a finite presentation: $A$ is left
Noetherian, so the kernel of a surjection from a finite free module is
finitely generated. There are at most $\kappa$ matrices of any fixed
finite size over $A$, and at most $\kappa$ such matrices over all
finite sizes. Thus there are at most $\kappa$ isomorphism classes of
finite $A$-modules. Each constructed layer has exactly $\kappa$ types.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:ED-main}]
Section~\ref{sec:descent} proves the equivalence of \textup{(i)} and
\textup{(ii)}. Finite representation type gives \textup{(iii)} by taking
a common upper bound for the endolengths of its finitely many
indecomposables.
Conversely, Theorem~\ref{thm:EBTII-main} makes these endolengths unbounded
when $A$ has infinite representation type.

For \textup{(iv)}, decompose a commutative Artinian central base into
its finitely many local factors. The corresponding central idempotents
decompose every module, so an indecomposable module is supported on one
factor. Inflation from that factor preserves both ordinary length and
the full endomorphism ring. Theorem~\ref{thm:desc-CB} applied to each
local factor therefore equates generic existence with an infinite
fixed-endolength layer. Negating this assertion and using finite
pigeonhole gives exactly \textup{(ii)}.
\end{proof}

\begin{example}\label{ex:finite-field}
Let $Q$ be the Kronecker quiver, with two arrows from its first vertex
to its second, and let $A=\mathbf F_qQ$. For a monic irreducible
$f\in\mathbf F_q[t]$ and an integer $n\geq1$, put
$V=\mathbf F_q[t]/(f^n)$. The representation
\[
 (V,V;1,\overline t)
\]
has endomorphisms precisely the pairs $(a,a)$ for which $a$ commutes
with multiplication by $\overline t$. Such an $a$ is multiplication
by its value at $1$, so the endomorphism ring is $\mathbf F_q[t]/(f^n)$.
It is local, and the representation is indecomposable. Its endolength
is $2n$, since its underlying module for this endomorphism ring is
$V\oplus V$ and $V$ has length $n$. Distinct $f$ give distinct
annihilators for the operator $\overline t$, hence nonisomorphic
representations. Infinitely many monic irreducibles give an infinite
family at every endolength $2n$. At each ordinary dimension there are
only finitely many representations, because the coefficient field
is finite.
\end{example}

\noindent
Zhili College, Tsinghua University, Beijing 100084, China\par
\noindent\href{mailto:tangqy24@mails.tsinghua.edu.cn}
  {\texttt{tangqy24@mails.tsinghua.edu.cn}}


\begin{thebibliography}{99}
\small
\setlength{\itemsep}{2pt}
\bibitem{Auslander1974}
M.~Auslander,
Representation theory of Artin algebras II,
\textit{Comm. Algebra} \textbf{1} (1974), 269--310.
\href{https://doi.org/10.1080/00927877409412807}{doi:10.1080/00927877409412807}.

\bibitem{ARS1995}
M.~Auslander, I.~Reiten and S.~O.~Smal\o,
\textit{Representation Theory of Artin Algebras},
Cambridge Studies in Advanced Mathematics \textbf{36}, Cambridge University Press, Cambridge, 1995.
\href{https://doi.org/10.1017/CBO9780511623608}{doi:10.1017/CBO9780511623608}.

\bibitem{Bautista1985}
R.~Bautista,
On algebras of strongly unbounded representation type,
\textit{Comment. Math. Helv.} \textbf{60} (1985), 392--399.
\href{https://doi.org/10.1007/BF02567422}{doi:10.1007/BF02567422}.

\bibitem{BPS2011}
R.~Bautista, E.~P\'erez and L.~Salmer\'on,
On restrictions of indecomposables of tame algebras,
\textit{Colloq. Math.} \textbf{124} (2011), 35--60.
\href{https://doi.org/10.4064/cm124-1-4}{doi:10.4064/cm124-1-4}.

\bibitem{BPS2025}
R.~Bautista, E.~P\'erez and L.~Salmer\'on,
A representation embedding for algebras of infinite type,
\textit{J. Pure Appl. Algebra} \textbf{229} (2025), no.~6, article 107955.
\href{https://doi.org/10.1016/j.jpaa.2025.107955}{doi:10.1016/j.jpaa.2025.107955}.

\bibitem{BSZ2009}
R.~Bautista, L.~Salmer\'on and R.~Zuazua,
\textit{Differential Tensor Algebras and their Module Categories},
London Mathematical Society Lecture Note Series \textbf{362},
Cambridge University Press, Cambridge, 2009.

\bibitem{Bongartz1985}
K.~Bongartz,
Indecomposables are standard,
\textit{Comment. Math. Helv.} \textbf{60} (1985), 400--410.

\bibitem{CDP2014}
A.~F.~Can Cabrera, J.~P.~De-Vicente Moo and J.~E.~P\'erez Terrazas,
Differential tensor algebras and endolength vectors,
\textit{Colloq. Math.} \textbf{136} (2014), 75--98.
\href{https://doi.org/10.4064/cm136-1-8}{doi:10.4064/cm136-1-8}.

\bibitem{CrawleyBoevey1992}
W.~W.~Crawley-Boevey,
Modules of finite length over their endomorphism rings,
in \textit{Representations of Algebras and Related Topics},
London Mathematical Society Lecture Note Series \textbf{168}, Cambridge University Press, Cambridge, 1992, 127--184.
\href{https://doi.org/10.1017/CBO9780511661853.005}{doi:10.1017/CBO9780511661853.005}.

\bibitem{Jans1957}
J.~P.~Jans,
On the indecomposable representations of algebras,
\textit{Ann. of Math.} (2) \textbf{66} (1957), 418--429.
\href{https://doi.org/10.2307/1969899}{doi:10.2307/1969899}.

\bibitem{KlempSimson1990}
B.~Klemp and D.~Simson,
Schurian sp-representation-finite right peak PI-rings and their indecomposable socle projective modules,
\textit{J. Algebra} \textbf{134} (1990), 390--468.
\href{https://doi.org/10.1016/0021-8693(90)90061-R}{doi:10.1016/0021-8693(90)90061-R}.

\bibitem{Ringel2009}
C.~M.~Ringel,
The relevance and the ubiquity of Pr\"ufer modules,
in \textit{Proceedings of the 4th International Conference on
Representation Theory}, Contemporary Mathematics \textbf{478},
American Mathematical Society, Providence, RI, 2009, 163--176.

\bibitem{Roiter1968}
A.~V.~Roiter,
Unbounded dimensionality of indecomposable representations of an
algebra with an infinite number of indecomposable representations,
\textit{Math. USSR-Izv.} \textbf{2} (1968), 1223--1230.
\href{https://doi.org/10.1070/IM1968v002n06ABEH000727}{doi:10.1070/IM1968v002n06ABEH000727}.

\bibitem{Smalo1980}
S.~O.~Smal\o,
The inductive step of the second Brauer--Thrall conjecture,
\textit{Canad. J. Math.} \textbf{32} (1980), 342--349.
\href{https://doi.org/10.4153/CJM-1980-026-0}{doi:10.4153/CJM-1980-026-0}.

\bibitem{StacksProject}
The Stacks Project Authors,
\textit{The Stacks Project}, 2026.
\url{https://stacks.math.columbia.edu}.


\end{thebibliography}
\end{document}